\PassOptionsToPackage{hyperfootnotes=false}{hyperref}
\IfFileExists{stix.sty}{}{\RequirePackage{fix-cm}}
\documentclass[a4paper,fleqn]{cas-sc}
\IfFileExists{stix.sty}{%
  \ifdefined\pdfmapfile\pdfmapfile{=stix.map}\fi
}{\usepackage{mathptmx}}
\IfFileExists{t1lmss.fd}{}{}
\IfFileExists{t1lmtt.fd}{\renewcommand{\ttdefault}{lmtt}}{\renewcommand{\ttdefault}{pcr}}
\usepackage[numbers,sort&compress]{natbib}
\usepackage{mathtools,amsthm}
\usepackage{microtype,needspace}
\usepackage[capitalize,noabbrev,nameinlink]{cleveref}
\usepackage{bookmark}
\hypersetup{bookmarksnumbered,bookmarksdepth=3,pdfdisplaydoctitle,pdflinkmargin=0pt,
    pdftitle={Finiteness and deformation rigidity of regular vertex operator algebras of CFT type III: Modular data, finiteness criteria and twisted modules},pdfauthor={Yang Shen},
    pdfsubject={Vertex operator algebras},pdfkeywords={Regular VOA, Conformal vector, Verlinde formula, Congruence level, Twisted module, Orbifold, Higher Zhu algebra}}
\ExplSyntaxOn
\keys_set:nn { stm / mktitle } { nologo = true }
\cs_set:Npn \__first_footerline: { \mbox{} }
\cs_set_eq:NN \JournalPrintOrcid \printorcid
\RenewDocumentCommand \printorcid { }
  { \seq_if_empty:NF \g_stm_orcid_seq { \JournalPrintOrcid } }
\RenewDocumentEnvironment { Abstract } { o }
  {
    \par\noindent
    \box_use:N \g_stm_key_box
    \hfill
    \begin{minipage}[t]{.65\textwidth}
    \noindent\IfNoValueTF{#1}{\abstractname}{#1}\par
    \vskip -4pt
    \noindent\rule{\linewidth}{.2pt}\par
    \footnotesize
    \setlength{\mathindent}{0pt}
    \setlength{\abovedisplayskip}{4pt}
    \setlength{\belowdisplayskip}{4pt}
    \setlength{\abovedisplayshortskip}{3pt}
    \setlength{\belowdisplayshortskip}{3pt}
    \setlength{\parindent}{1.5em}
    \ignorespaces
  }
  { \par\end{minipage}\par }
\ExplSyntaxOff
\AtBeginDocument{%
 \setlength{\bibsep}{3pt plus 1pt minus 1pt}}
\AtBeginEnvironment{thebibliography}{\interlinepenalty=10000}
\allowdisplaybreaks[1]
\numberwithin{equation}{section}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}

\newtheorem{example}[theorem]{Example}

\makeatletter
\newcommand{\reserveheading}[1]{%
  \BeforeBeginEnvironment{#1}{\if@nobreak\else\Needspace{5\baselineskip}\fi}}
\forcsvlist{\reserveheading}{theorem,proposition,lemma,corollary,definition,example,remark}
\makeatother
\newcommand{\C}{\mathbb C}
\newcommand{\Z}{\mathbb Z}
\newcommand{\Q}{\mathbb Q}
\newcommand{\HH}{\mathbb H}
\newcommand{\vac}{\mathbf 1}
\newcommand{\SL}{\mathrm{SL}_2(\Z)}
\newcommand{\sh}{\mathsf S}
\newcommand{\tht}{\mathsf T}

\newcommand{\id}{\mathrm{id}}
\newcommand{\wt}{\operatorname{wt}}
\newcommand{\tr}{\operatorname{tr}}
\newcommand{\Aut}{\operatorname{Aut}}
\newcommand{\End}{\operatorname{End}}
\newcommand{\Res}{\operatorname{Res}}

\newcommand{\ord}{\operatorname{ord}}

\newcommand{\arx}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}

\newcommand{\e}{\varepsilon}

\newcommand{\compref}[3]{\href{https://hexagonmath.org/pdf/2612.07761v2\#page=#2}{#3}}
\begin{document}

\shorttitle{III: Modular data, finiteness criteria and twisted modules}
\shortauthors{Y. Shen}
\title[mode=title]{Finiteness and deformation rigidity\texorpdfstring{\\}{ }%
of regular vertex operator algebras of CFT type}
\title[mode=sub,size=\Large,color=black]{III: Modular data, finiteness criteria and twisted modules}
\author[1]{Yang Shen}
\cormark[1]
\ead{2411837@tongji.edu.cn}
\affiliation[1]{organization={School of Mathematical Sciences, Tongji University},
  addressline={1239 Siping Road},city={Shanghai},postcode={200092},country={China}}
\cortext[cor1]{Corresponding author}

\begin{abstract}
We construct infinitely many pairwise nonisomorphic regular vertex operator algebras of CFT type with central charge six, four simple modules and the same modular matrices on the complete one-point functions. Write $M_h$ for the weight-$h$ space of a simple module $M$. For any nonempty family $\mathcal F$ of regular vertex operator algebras of CFT type we prove
\[
 \#(\mathcal F/{\cong})<\infty
 \quad\Longleftrightarrow\quad
 \sup_{V\in\mathcal F}
 \sum_{[M]\in\operatorname{Irr}(V)}
 \ \sum_{c(V)/24-1\le h<c(V)/24}\dim M_h<\infty .
\]
For these algebras we establish the Verlinde formula and the congruence property in the original conformal grading, without self-contragredience. For every automorphism $g$, all weak $g$-twisted modules are completely reducible, and the simple ones are counted by the simple untwisted classes fixed by $g$. For a finite group of automorphisms of exponent $e$, the congruence level of the fixed-point algebra divides $e^2 L(r)$ for an explicit integer $L(r)$ depending only on the number $r$ of simple untwisted modules. For $C_1$-cofinite vertex operator algebras of CFT type and finite-order twists we prove that every higher twisted Zhu algebra is left and right Noetherian and finitely presented.
\end{abstract}

\maketitle
\hypersetup{pdfauthor={Yang Shen},pdfsubject={Vertex operator algebras},
  pdftitle={Finiteness and deformation rigidity of regular vertex operator algebras of CFT type III: Modular data, finiteness criteria and twisted modules},pdfkeywords={Regular VOA, Conformal vector, Verlinde formula, Congruence level, Twisted module, Orbifold, Higher Zhu algebra}}

\bookmark[dest=Doc-Start,level=0]{Selected results}
\newcommand{\resultbookmark}[2]{%
  \bookmark[dest=\getrefbykeydefault{#1}{anchor}{Doc-Start},level=1]%
    {\getrefnumber{#1}\space #2}}
\resultbookmark{thm:regverlinde}{Verlinde formula in the original grading}
\resultbookmark{thm:conformal}{Conformal vectors on one vertex algebra}
\resultbookmark{thm:regshort}{Recognition in the original grading}
\resultbookmark{prop:interregular}{Regularity of intermediate subalgebras}
\resultbookmark{thm:intermediates}{Counting intermediate subalgebras}
\resultbookmark{thm:polar}{Finiteness from a single interval of exponents}
\resultbookmark{prop:partlevel}{Bounding the rank one level at a time}
\resultbookmark{prop:shiftfamily}{An infinite family with fixed modular matrices}
\resultbookmark{thm:twregular}{Weak twisted modules for arbitrary automorphisms}
\resultbookmark{thm:twistorder}{Denominators of twisted conformal weights}
\resultbookmark{thm:noethzhu}{Higher twisted Zhu algebras}
\resultbookmark{thm:qequiv}{Twisted modules from the root spaces}
\resultbookmark{cor:singletest}{A single semisimplicity test}
\bookmarksetup{startatroot}

\section{Introduction}

The central charge and the modular matrices on the complete one-point functions can stay fixed while the effective central charge tends to infinity. In \cref{prop:shiftfamily} we construct regular vertex operator algebras (VOAs) of CFT type with
\[
 c=6,\quad \operatorname{Irr}(V)\simeq\Z/4\Z,\quad
 c_{\rm eff}=24j+9\qquad(j\ge0).
\]
Here the middle identification uses fusion. The ordinary characters of labels $0$ and $2$ agree. Even the matrices on all one-point functions, which do distinguish the labels, are independent of $j$.

\subsection{A test using one interval}

All VOAs are over $\C$. CFT type means that $V$ is nonnegatively graded with $V_0=\C\vac$. Regularity means that every weak module is a direct sum of irreducible ordinary modules. For VOAs of CFT type it is equivalent to rationality and $C_2$-cofiniteness and implies simplicity \cite{ABD,SY}. A self-contragredient regular VOA of CFT type is strongly rational. Positive means that every nonvacuum simple module has strictly positive lowest weight. We write $r(V)=|\operatorname{Irr}(V)|$ for the rank, $h_M$ for the lowest weight of $M$ and $c_{\rm eff}=c-24\min_M h_M$. We put $h_i=h_{M^i}$ and $h_{\min}=\min_i h_i$ when the simple modules are indexed by $i$.

For strongly rational VOAs, upper bounds on $c$ and $r(V)$ suffice for finiteness. For regular VOAs of CFT type the corresponding criterion uses $c_{\rm eff}$ and $r(V)$ (\compref{thm:rankintro}{3}{Theorem~I.1.1} and \compref{thm:regular}{45}{Theorem~I.6.1}). The example above explains the change of parameter. We now ask whether one can dispense with both numerical inputs.

Let $\boldsymbol\chi_V$ have entries $\tr_M q^{L(0)-c/24}$, one per isomorphism class, with $q=e^{2\pi i\tau}$. Count the states contributing powers of $q$ in $[-1,0)$, including multiplicities and retaining separate terms for equal characters. By \cref{thm:polar}, boundedness of this count, boundedness of $\|\boldsymbol\chi_V(\mathrm i)\|_2^2$ and finiteness up to isomorphism are equivalent for every nonempty family of regular VOAs of CFT type. A rational upper bound on the count gives computable bounds on $c_{\rm eff}$, the rank and the congruence level. The resulting list of character truncations can contain unrealized candidates.

\subsection{Recovering the original grading}

Write $Y(v,z)=\sum_m v_m z^{-m-1}$, $o(v)=v_{\wt v-1}$ for homogeneous $v$, and $R_V=V/C_2(V)$ with $C_2(V)=\operatorname{span}\{u_{-2}v\}$. Write $L(n)=\omega_{n+1}$ for the modes of the conformal vector. We use $T$ for translation $L(-1)$ in the vertex algebra and for the modular matrix of $\tau\mapsto\tau+1$ when acting on traces.

The conformal shift of Sun and Yang \cite{SY} gives a strongly rational fixed-point subalgebra with a different grading. We compare its complete traces with those of $V$. This recovers the Verlinde formula in the original integral grading and gives a nondegenerate braided fusion category. It is important to distinguish the contragredient $X'$ from the fusion dual $X^\vee$. In general $X'\simeq V'\boxtimes X^\vee$ (\cref{cor:regcat}).

For the test using one interval, pass from \cref{thm:regverlinde} to \cref{sec:polar}. To count states we shift their weights by translation. To recover the number of labels we estimate at least one term per label, including labels with the same character. The separate estimates for the congruence levels in \cref{prop:partlevel} enter only the stronger growth bounds. For recognition by products of degree $-1$ in the original grading, the comparison of the two gradings in \cref{sec:regshort} is essential.

\subsection{Twists and truncations}

For any automorphism $g$ of a regular VOA $V$ of CFT type, \cref{thm:twregular} proves complete reducibility of all weak $g$-twisted modules. Their simple summands are grading-restricted generalized modules. The grading operator on a simple summand is semisimple exactly when $g$ is semisimple on $V$. If $g$ has finite order $n$, \cref{thm:twistorder} gives $n^2 L(r(V))t\in\Z$ for every twisted weight $t$, where $L$ is the explicit least common multiple in \compref{lem:twistlevel}{21}{Lemma~I.3.5}. For a finite group of exponent $e$ the congruence level of the fixed-point algebra divides $e^2 L(r(V))$.

A different question concerns the algebras acting on finite truncations. For a $C_1$-cofinite VOA of CFT type and a finite-order automorphism, every higher twisted Zhu algebra is left and right Noetherian and finitely presented (\cref{thm:noethzhu}). This settles the question following Theorem~E of Liu \cite{NoethZ}. If $A_g(V)$ is finite dimensional and $V$ is simple, one higher twisted Zhu algebra suffices to test $g$-rationality (\cref{cor:singletest}). For nontrivial twists we use a vacuum coefficient to locate a nonzero weight space in each required fractional residue class.

\emph{Relation to the preprint.}
This article develops the results on the original grading and twists in Sections~22--24 of \cite{Parent}, together with the graded embeddings and conformal extensions of results~26.1--26.2 and 26.15--26.20. We use the general reduction and finiteness theorems of article~I \cite{ShenI} and the trace estimates and low-product reconstruction of article~II \cite{ShenII}. A Roman prefix gives the article number in this series. The reference uses the statement and numbering of that article. In the standalone PDF the link locates the related argument in \cite{Parent}, where some bounds and hypotheses differ.

The count of intermediate algebras in \cref{thm:intermediates} uses a single chart for each dimension tuple and gives a smaller bound here. Estimating the translation phases separately in \cref{lem:lowangle} replaces $5+13A$ by $5+8A$ in the two shortest intervals of \eqref{eq:levelpairs}. In \cref{prop:partlevel} the contribution of each prime $p$ dividing a level drops from $4$ to $2p/(p-1)$ for $p>2$. The restriction to root spaces in \cref{thm:qequiv} and the twisted Zhu algebra test in \cref{cor:singletest}\textup{(3)} refine the truncation results of \cite{Parent}.

\section{Modular data and conformal vectors of regular VOAs}\label{sec:regdata}

We recall the reduction of \compref{prop:regreduction}{46}{Proposition~I.6.2}, including the data needed to change the insertion in a one-point function. On a regular VOA $V$ of CFT type with conformal vector $\omega$, choose $a\in V_1$ satisfying $2a_1x=L(1)x$ for all $x\in V_1$. Put
\[
 \begin{aligned}
 \Omega&=\omega+Ta, & H&=\Omega_1=L(0)-a_0,\\
 \sigma&=e^{2\pi i a_0}, & U&=V^\sigma .
 \end{aligned}
\]
Then $a_0$ is semisimple on $V$ with half-integral spectrum and $d=\ord\sigma\le2$. The $H$-weights are nonnegative with weight zero only on the vacuum line, and $\ker(H-1)=V_1\cap\ker a_0$. The VOA $(U,\Omega)$ is strongly rational, $c_{\rm eff}(U)=c_{\rm eff}(V)$ and $r(U)=d^2 r(V)$. Unless specified otherwise, weights on $V$ use $\omega$ and those on $U$ use $\Omega$. Write $a_1a=\kappa\vac$, so $c(V)=c(U)-12\kappa$. If $d=2$, then $V=U\oplus J$ for an order-two simple current $J$ of half-odd-integral weights. For a simple $U$-module $X$ let $\mu_X$ denote the scalar of double braiding on $J\boxtimes X$.

The comparison \eqref{eq:regP} leads in two directions. For reconstruction in the original grading, continue from \cref{thm:regverlinde} to \cref{sec:conformal,sec:regshort}. The possible conformal vectors up to conjugacy come from shifts by central elements of $U_1$. Their number of orbits is at most the number of simple currents with one-dimensional lowest space. For the examples at a single central charge see \cref{sec:shiftfamily}.

For finiteness when the rank is unknown, one can pass from \cref{thm:regverlinde} to \cref{sec:regspectrum,sec:lowlevel}. We first read the congruence level from low conformal weights. We then bound the rank using the leading coefficient of the diagonal partition function (\cref{prop:tied}). If we know only the number of states in an interval of length one, we use translation to bound the partition function at $i$ (\cref{lem:polarbound}), then count one term per label in \eqref{eq:firsttermrank}. We need the separate levels in \cref{prop:partlevel} only for the stronger growth estimate in \cref{thm:polar}. A different test uses the leading coefficient of a sum of characters under inversion (\cref{thm:onemin}).

\subsection{One-point functions, fusion and the congruence level}\label{sec:regmod}

The change of conformal vector also relates the modular transformations for the two VOAs. The induction theorem of Creutzig, Kanade and McRae \cite[Theorems 3.65 and 3.68]{CKM} computes the fusion rules in the auxiliary grading. In the half-integral case they give Verlinde formulas using local and twisted traces \cite[Sections 1.5.2 and 4.2.3]{CKM}. We explain why in the original integral grading the ordinary one-point functions alone give the following formula. Our $S$ is fixed by the transformations of the complete trace functions, even when some ordinary characters coincide. For a conformal vector $\omega$ the bracket fields and grading operator are
\[
  Y[v,x]=Y(e^{xL(0)}v,e^x-1)=\sum_m v[m]x^{-m-1},
  \qquad L[0]=\omega[1].
\]
Write $V_{[k]}=\ker(L[0]-k)$. We use $\sh,\tht\in\SL$ for the standard matrices of inversion and translation, with lower rows $(1,0)$ and $(0,1)$, respectively. Their actions on the traces are $S,T$. We call the order of $T$ the level, and write $\Gamma(n)$ for the principal congruence subgroup of level $n$.

\begin{theorem}\label{thm:regverlinde}
Let $V$ be a regular VOA of CFT type, $M^0=V,M^1,\ldots,M^{r-1}$ its simple modules, and $S,T$ the matrices of inversion and translation on the one-point functions
\[
                 Z_i(v,\tau)=\tr_{M^i} o(v)q^{L(0)-c/24}
\]
in Zhu's convention \compref{eq:bracketweight}{48}{(II.2.1)}. Then $S$ is symmetric and unitary, $S_{0l}\ne0$ for every $l$, and $S^2$ permutes the labels by contragredience. For the fusion matrices we use $(N_i)_{jk}=N_{ij}^k$. The dimensions $N_{ij}^k$ of the intertwining spaces satisfy
\begin{equation}\label{eq:regverlinde}
                N_{ij}^k=\sum_l
                   \frac{S_{il} S_{jl}(S^{-1})_{lk}}{S_{0l}} .
\end{equation}
Put $n=\ord T$. The representation $\rho$ on the complete one-point functions has kernel containing $\Gamma(n)$ and is defined over $\Q(e^{2\pi i/n})$ in the indicated basis. For every automorphism $\gamma$ of this field, $G_\gamma=\gamma(S)S^{-1}$ is a signed permutation matrix and
\[
                 \gamma^2(\rho(g))=G_\gamma\rho(g)G_\gamma^{-1}
                           \qquad(g\in\SL).
\]
\end{theorem}

\begin{proof}
Continue with \compref{eq:correction}{46}{(I.6.1)}. Put $d=\ord\sigma$, and let $\mathcal J=\{U\}$ for $d=1$ and $\mathcal J=\{U,J\}$ for $d=2$. Write products of simple currents and modules without the fusion symbol in this proof. By \compref{prop:regreduction}{46}{Proposition~I.6.2} choose a constituent $X_i$ in each restriction to $U$, with $X_0=U$. Thus the constituents are $B X_i$ for $B\in\mathcal J$. For $d=2$ the $X_i$ represent the orbits with $\mu_{X_i}=1$. The fusion coefficients for $U$ and $V$ are related by
\begin{equation}\label{eq:reginduce}
                N_{ij}^k=\sum_{B\in\mathcal J} N^{U,BX_k}_{X_i X_j}.
\end{equation}
Here $N^{U,Z}_{XY}$ denotes the multiplicity of $Z$ in $X\boxtimes_U Y$. For $d=2$ apply \cite[Theorems 3.65 and 3.68]{CKM} with all parities even. The base category is the vertex tensor category of the strongly rational $U$, the extension is the commutative algebra $U\oplus J$, and the $X_i$ induce to local modules. Induction of $X_i\boxtimes_U X_j$ gives the product of the induced modules. Each summand has trivial monodromy with $J$, and precisely the summands $B X_k$ induce to $M^k$. Changing from $\Omega$ to $\omega$ preserves the intertwining operators, since their lower truncation, Jacobi and derivative identities use the same fields and translation. Weight compatibility follows from the commutator with the respective grading operator. This last argument proves \eqref{eq:reginduce} also for $d=1$.

\emph{Changing the insertion.}
As in \compref{prop:regreduction}{46}{Proposition~I.6.2}, write $X^{(a)}$ for the module with fields $Y_X(\Delta(a,z)v,z)$, where
\[
 \Delta(a,z)=z^{a_0}\exp\!\left(\sum_{m\ge1}
                   \frac{(-1)^{m-1}}m a_m z^{-m}\right).
\] By \cite[Corollary 2.10, Theorem 2.12 and Proposition 2.14]{LiSC},
\[
                         K=U^{(a)}\ \text{is a simple current},\qquad
                         X^{(a)}\simeq KX .
\]
Indeed $a$ is primary of weight one with integral zero-mode spectrum on $U$ and rational $a_1a$ in vacuum coordinates. For the neutral subspace $U^0=\ker(a_0|_V)\subseteq U$ put
\[
 D=\Delta(-a,1)=\exp R,\qquad R=\sum_{m\ge1}(-1)^m a_m/m=-a[1].
\]
Positive modes lower the auxiliary weight, so the exponential terminates on each vector. For $v\in U^0$ we have
\begin{equation}\label{eq:regtrace}
                Z_i(v,\tau)=\sum_{B\in\mathcal J} Z^U_{KBX_i}(Dv,\tau).
\end{equation}
Indeed on a summand $X=BX_i$ the shifted $U$-trace uses $H+a_0+\kappa/2-c(U)/24=L(0)-c(V)/24$. For a neutral vector $v$ of weight $b$, write $\Delta(-a,z)v=\sum_{j\ge0}v_j z^{-j}$ with $v_j$ of weight $b-j$. Taking the coefficient of $z^{-b}$ in
\[
       Y_{X^{(a)}}(\Delta(-a,z)v,z)=Y_X(v,z)
\]
gives the asserted zero-mode insertion. This proves \eqref{eq:regtrace} on $U^0$. An insertion of nonzero $a_0$-charge has trace zero by the commutator with $a_0$. This applies to insertions from $V$ in the $V$-traces and from $U$ in the $U$-traces.

The map $D$ intertwines the two bracket gradings on $U^0$. In fact with $H[0]$ denoting the bracket grading for $\Omega$, \compref{eq:bracketweight}{48}{(II.2.1)} gives
\[
        L[0]=H[0]+a_0-R,\qquad [H[0],R]=-R .
\]
For the commutator, $a$ is primary of weight one and $a[1]=\Res_z\log(1+z)Y(a,z)$ for $\Omega$. Thus $D L[0]D^{-1}=H[0]+a_0$. In particular $D$ takes every neutral bracket weight space bijectively to the corresponding one for $\Omega$.

\emph{Restricting the modular representation.}
Let $P$ be the matrix with row $i$ the indicator of the $d$ labels $KBX_i$, $B\in\mathcal J$. The rows have disjoint supports and $PP^{\mathsf t}=d\,\id$. Write $\rho_U$ for the one-point representation for $U$. We have
\begin{equation}\label{eq:regP}
                  \rho(g)P=P\rho_U(g)\qquad (g\in\SL).
\end{equation}
Apply the one-point transformation law to \eqref{eq:regtrace} in the matching bracket weights, using \cite[Theorem 5.3.2]{Zhu} or \cite[Theorems 5.4 and 10.1]{DLM} with both automorphisms equal to the identity. For their applicability without self-contragredience see also \cite[Corollary 1.3]{WY}. The complete $U$-traces are linearly independent even on $U^0$. They vanish on the other eigenspaces, and independence on $U$ follows from \compref{lem:traceweight}{37}{Lemma~I.5.2}. This proves \eqref{eq:regP}. It gives symmetry and unitarity of $S=d^{-1} P S_U P^{\mathsf t}$ since $S_U$ has these properties and the row space is invariant.

\emph{Fusion from one column.}
For each $l$ take the column of \eqref{eq:regP} for inversion indexed by $KX_l$. The ratios $\xi_l(Y)=S^U_{Y,KX_l}/S^U_{U,KX_l}$ give a character of the fusion ring of $U$. Thus
\[
   S_{il}=\sum_{B\in\mathcal J} S^U_{BKX_i,KX_l}
         = S^U_{KX_i,KX_l}\sum_{B\in\mathcal J}\xi_l(B).
\]
The column is nonzero, so the group character $\xi_l|_{\mathcal J}$ must be trivial. Hence
\[
       S_{il}=d\,S^U_{KX_i,KX_l},\qquad
       S_{0l}\ne0,\qquad
       \frac{S_{il}}{S_{0l}}=\xi_l(X_i),
\]
since $\xi_l(K)\ne0$ for the invertible $K$. Now apply $\xi_l$ to $X_i\boxtimes_U X_j$. Its value is the same on all $B X_k$ for fixed $k$, so \eqref{eq:reginduce} gives
\[
            \frac{S_{il}S_{jl}}{S_{0l}^2}
                 =\sum_k N_{ij}^k\frac{S_{kl}}{S_{0l}} .
\]
Multiplication by $S_{0l}$ and inversion give \eqref{eq:regverlinde}.

\emph{Contragredients.}
We give the trace identity in a form that also works for lists for which closure under contragredience is not known in advance. For any ordinary module $M$ the zero-mode adjoint formula gives
\[
 Z_{M'}(v,\tau)=Z_M(D_{\rm ad}v,\tau),\qquad
 D_{\rm ad}=e^{L(1)}(-1)^{L(0)} .
\]
On $V_{[k]}$ the operator $D_{\rm ad}$ acts by $(-1)^k$. To see this, represent the nonnegative Virasoro modes by $L(m)\mapsto-z^{m+1}\partial_z$. In this Lie algebra \compref{eq:bracketweight}{48}{(II.2.1)} is $-p(z)\partial_z$ for $p(z)=(1+z)\log(1+z)$, and conjugation by $D_{\rm ad}$ is conjugation by substitution of $g(z)=-z/(1+z)$. Indeed $e^{-z^2\partial_z}$ substitutes $z/(1+z)$. Since $p(g(z))=g'(z)p(z)$, we have $[D_{\rm ad},L[0]]=0$. This computation is valid degree by degree, since the positive modes lower weight. On a vector of bracket weight $k$, the ordinary weight-$k$ component determines the vector by triangularity and acquires the sign $(-1)^k$, proving the assertion.

Applying inversion twice gives precisely this sign on such insertions. Hence the $i$th row of $S^2$ gives the complete trace of $(M^i)'$. Independence by \compref{lem:traceweight}{37}{Lemma~I.5.2} identifies $S^2$ with the contragredient permutation.

In particular \eqref{eq:regP} identifies $V'$ with the simple current induced from $K^{-2}$, since $S_U^2$ takes the orbit of $K$ to the orbit of $K^{-1}$. Thus contragredience need not fix the fusion unit.

\emph{The level and field.}
Put $N=\ord T_U$. By \cite[Theorems II and 3.10]{DLN} and \eqref{eq:regP}, $\rho$ factors through $\mathrm{SL}_2(\Z/N\Z)$ and is defined over $\Q(e^{2\pi i/N})$. Here $n\mid N$. We record the elementary reduction used again in \cref{sec:lowlevel}. For $G_b=\mathrm{SL}_2(\Z/b\Z)$ we have
\begin{equation}\label{eq:levelker}
        \ker(G_N\to G_n)
           =\text{the normal subgroup generated by }\tht^n .
\end{equation}
Write $U(x)$ and $L_-(x)$ for the upper and lower unipotent matrices with off-diagonal entry $x$. The normal subgroup lies in the kernel and contains $U(u)$ and $L_-(u)$ for every multiple $u$ of $n$, by conjugation. Conversely, factor an element of the kernel as in \compref{eq:fourunip}{22}{(I.3.21)} with $y$ a unit modulo $N$. Then
\[
                   L_-(z)U(y)L_-(x)\equiv U(-t)\pmod n .
\]
The diagonal entries give $yx\equiv zy\equiv0$, so $x,z$ vanish modulo $n$. The upper right entry gives $t+y\equiv0$. Thus in the quotient by the normal subgroup our element reduces to $U(t+y)=1$. This proves \eqref{eq:levelker}, hence $\Gamma(n)\subseteq\ker\rho$.

For an automorphism $\gamma$ of the larger cyclotomic field the signed permutation $G^U_\gamma=\gamma(S_U) S_U^{-1}$ preserves the row space of $P$ by \eqref{eq:regP} and its conjugate. Each row of $P G^U_\gamma$ has $d$ nonzero entries and is constant on each of the disjoint supports. Hence $G_\gamma=\gamma(S)S^{-1}$ is itself a signed permutation and the Galois identity follows by restriction. When $\gamma$ raises roots of unity to a unit power $u$ modulo $N$, \cite[Theorem II(iv)]{DLN} gives
\[
                  G_\gamma=T^u S T^{u^{-1}} S T^u S^{-1}.
\]
If $u\equiv1\bmod n$, this is the identity by the modular relation. Thus $S$ is defined over $\Q(e^{2\pi i/n})$, as is $T$. Every automorphism of this smaller field extends to the larger one, completing the proof.
\end{proof}

\begin{corollary}\label[corollary]{cor:regcat}
For a regular VOA $V$ of CFT type the module category is a nondegenerate braided fusion category. Writing $X^\vee$ for the fusion dual, one has
\[
             X'\simeq V'\boxtimes X^\vee .
\]
The twist $e^{2\pi iL(0)}$ is a ribbon twist if and only if $V$ is self-contragredient.
\end{corollary}

\begin{proof}
We give the argument since the distinction between the two dualities affects the interpretation of \eqref{eq:regverlinde}. For rigidity see also the proof of \cite[Theorem 5.12 and Main Theorem 6.22]{WY}.

In $\operatorname{Rep}(U,\Omega)$ the extension algebra $A=\bigoplus_{B\in\mathcal J}B$ is connected \'etale. Indeed, every component product $B\boxtimes C\to BC$ is an isomorphism. On each summand of $A$ take the sum of the inverses of the $d$ component products with that target, divided by $d$. This splits multiplication as a bimodule map by associativity, since left or right multiplication permutes the decompositions of a label into two factors. Thus the category of local modules is a nondegenerate braided fusion category by \cite[Corollary 3.30]{DMNO}.

The identification with the modules of $V$ in the proof of \cref{thm:regverlinde} preserves the braiding and associator. Here are the details concerning the two gradings. By \cite[Theorem 3.65 and Remark 3.67]{CKM} this holds for the auxiliary grading. In both gradings the objects are finite direct sums of the same simple modules. The actions of $L(0)$ and $H$ admit simultaneous eigenbases by the charge calculation on the $U$-summands in \compref{prop:regreduction}{46}{Proposition~I.6.2}. The restricted dual spaces agree, since the weight spaces are finite dimensional in both gradings. In a product or iterate on simultaneous eigenvectors the intermediate $a_0$-charge is the sum of the corresponding input charges, by the zero-mode commutator. Thus the sums over intermediate weights agree term by term after translation of the weight index. The associator, characterized by these products and iterates on the positive real axis, is unchanged. The skew maps use the same translation and the same branch. This proves the assertion for the vertex tensor category of the original grading \cite[Proposition 4.1 and Theorems 4.10--4.11]{HProj}.

By \eqref{eq:regP} and the formula for $S^2$, the contragredient of the module induced from $X_i$ is induced from $K^{-2}X_i^\vee$. This proves the duality formula by \eqref{eq:reginduce}. Finally the twist $\theta$ has the same scalar on contragredient labels and $\theta_{V'}=1$. If it is ribbon, the scalars on fusion duals agree as well. Thus $\theta_{V'\boxtimes X}=\id_{V'}\boxtimes\theta_X$ for every simple $X$. The balancing identity puts $V'$ in the symmetric center, so $V'\simeq V$ by nondegeneracy. The converse follows from the duality formula and equality of the scalars on contragredients.
\end{proof}

\subsection{Conformal vectors on the same vertex algebra}\label{sec:conformal}

Moriwaki \cite[Corollary 4.2 and Theorem 5.1]{Mori} reduced the classification of conformal vectors of CFT type to weight two and proved conjugacy in strong CFT type for a simple vertex algebra. We give the remaining orbits for a regular VOA of CFT type in terms of the center of a reductive Lie algebra. In particular the number of orbits is bounded by the number of simple currents. Throughout this subsection $\Aut_{\rm va} V$ preserves the vertex algebra structure alone.

Write $\mathfrak l=U_1^\Omega$, $\mathfrak z=Z(\mathfrak l)$, and
\[
           G=\{g\in\Aut_{\rm va} V\mid g\Omega=\Omega\}.
\]
Thus $G$ preserves $H$, $U$ and $\mathfrak z$. The Lie algebra $\mathfrak l$ is reductive and acts completely reducibly by zero modes on the $U$-module $V$ by \cite[Theorem 1]{DMRank}. For $z\in\mathfrak z$ put $\omega_z=\Omega-Tz$ and $z_1 z=\kappa_z\vac$. By \compref{eq:newone}{46}{(I.6.2)}, $a$ lies in $\mathfrak l$ and $a_0$ annihilates $\mathfrak l$. Thus $a\in\mathfrak z$ and $\omega_a=\omega$. Choose a finite strong generating set of simultaneous eigenvectors of $H$ and all $z_0$, of positive $H$-weights. For example lift a simultaneous eigenbasis of the positive part of $R_V$, using complete reducibility in each $H$-weight. For such a generator $x$ write $Hx=b_x x$ and $z_0x=\lambda_x(z)x$. Put
\begin{equation}\label{eq:admissible}
  \mathcal P=\{z\in\mathfrak z\mid b_x\pm\lambda_x(z)\in\Z_{>0}
                                    \text{ for every generator }x\}.
\end{equation}

\begin{theorem}\label{thm:conformal}
Let $V$ be a regular VOA of CFT type. With the preceding notation, the map $z\mapsto\omega_z$ induces a bijection
\[
      G\backslash\mathcal P\ \longrightarrow\
      \{\text{conformal vectors of CFT type on }V\}/\Aut_{\rm va} V .
\]
The pair $(V,\Omega)$ is determined up to isomorphism by the underlying vertex algebra. A self-contragredient structure of CFT type exists on it if and only if $\sigma=1$.

There is an injection $z\mapsto M_z$ of $\mathcal P$ into the simple currents of the original VOA with one-dimensional lowest space. It satisfies
\begin{equation}\label{eq:shiftchars}
        \chi_{(V,\omega_z)}=\chi_{M_z},\qquad
        c(V,\omega_z)=c(V,\omega)-24 h_{M_z}.
\end{equation}
In particular there are at most $r(V)$ orbits.
\end{theorem}

\begin{proof}
\emph{Conjugating the solutions of the weight-one equation.}
Let $\mathfrak n$ be the radical of the form $x_1 y$ on $V_1$ in vacuum coordinates. By \compref{eq:newone}{46}{(I.6.2)} we have the Lie algebra decomposition
\[
            V_1=\mathfrak l\ltimes\mathfrak n,\qquad
            \mathfrak n=\bigoplus_{t>0}\{x\in V_1\mid a_0x=-tx\}.
\]
Indeed $a_0$ has no positive eigenvalues there and its kernel is $\mathfrak l$. The form pairs only opposite eigenvalues, and on $\mathfrak l$ it is nondegenerate by the invariant form of $U$. The positive indices $t$ add under brackets, so $\mathfrak n$ is nilpotent. For $u\in\mathfrak n$, $u_0$ is nilpotent on each $V_j$ since it strictly lowers the $a_0$-eigenvalue. It kills $\omega$, as holds for every zero mode of a weight-one vector by skew symmetry, also when $L(1)u\in\C\vac$. Thus $\exp(u_0)$ is a VOA automorphism.

The solutions of $2z_1 x=L(1)x$ on $V_1$ form $a+\mathfrak n$ by definition of the radical. This is the orbit of $a$ under the group $N=\{\exp(u_0)\mid u\in\mathfrak n\}$, and the action is simply transitive. Indeed the component of $\exp(u_0)a-a$ at index $t$ is $t u_t$ plus a polynomial in the components $u_s$ for $s<t$, where $u_t$ denotes the component of $u$ at index $t$. Solve in increasing order. The group law is given by the finite Baker--Campbell--Hausdorff formula. This proves conjugacy of all choices in \compref{eq:correction}{46}{(I.6.1)} for the fixed VOA.

\emph{All conformal vectors of CFT type.}
For $z\in\mathfrak z$ the same Virasoro commutators as in \compref{prop:regreduction}{46}{Proposition~I.6.2} give grading $H+z_0$ and charge $c(U)-12\kappa_z$ for $\omega_z$. Condition \eqref{eq:admissible} is necessary and sufficient for CFT type. For necessity, $U$ and, if present, $J$ are self-contragredient for $\Omega$. Their perfect pairings at each $H$-weight pair opposite charges since $z$ is primary of weight one. This gives both signs. For sufficiency use the negative mode strings on the chosen generators. They have positive integral degrees except for the empty word, and only finitely many have any one degree. The functionals $\lambda_x$ span $\mathfrak z^*$ since the zero modes are derivations and \compref{lem:injectzero}{56}{Lemma~I.7.4} applies to $U$. Thus $\mathcal P$ is finite. For $z\in\mathcal P$ regularity follows from \cite[Proposition 2.14(2)]{SY}. Also $z$ solves the weight-one equation for $\omega_z$. In fact $\Omega_2$ takes the new weight-one space into the vacuum line since $[z_0,\Omega_2]=0$. Only $H$-weight one can contribute, and $\Omega_2$ kills $\mathfrak l$.

By \cite[Lemma 4.5 and Corollary 4.2]{Mori} every conformal vector of CFT type is conjugate to $\omega+Tb$ with $b\in V_1$. On $V_1$ the new grading is $1-b_0$. Hence $b_0$ is semisimple there with nonpositive eigenvalues, since $V_1$ contains no vector of new weight zero.

We can choose a solution of the weight-one equation commuting with $b$ simply by projecting $a$ onto the zero eigenspace of $b_0$. Indeed $a$ is central modulo $\mathfrak n$ and $\mathfrak n$ is an ideal, so
\[
                 a_*=\lim_{t\to+\infty}\exp(t b_0)a
                        \ \in\ (a+\mathfrak n)\cap\ker b_0 .
\]
Choose $g\in N$ with $ga_*=a$. Then $[gb,a]=0$, so $gb\in\mathfrak l$. On this reductive Lie algebra $\operatorname{ad}(gb)$ has trace zero, and is still semisimple with nonpositive eigenvalues. It is therefore zero, giving $gb\in\mathfrak z$. Since $g$ preserves $\omega$, the conjugated conformal vector is $\omega_{a-gb}$, proving surjectivity.

An isomorphism from $(V,\omega_z)$ to $(V,\omega_{z'})$ takes the solution $z$ to a solution for $\omega_{z'}$. By the first step, postcomposing by an automorphism of the target takes this solution to $z'$. The resulting map preserves $\Omega$ and hence belongs to $G$. This proves the bijection and the independence of $(V,\Omega)$. A self-contragredient grading of CFT type has zero as a solution, so in that case $H$ is integral. Conversely if $\sigma=1$ then $(V,\Omega)=(U,\Omega)$ is strongly rational.

\emph{Counting by simple currents.}
For $z\in\mathcal P$ let $K_z=U^{(z)}$ as in the proof of \cref{thm:regverlinde}. The eigenvalues of $z_0$ are integral on $U$ and half-odd-integral on $J$ when present, since $H+z_0$ is integral. The norm $\kappa_z$ is rational by the central charge formula. Thus $K_z$ is a simple current. Its lowest space is the original vacuum line, of weight $\kappa_z/2$, and the shifted action of $x_0$ there, for $x\in\mathfrak l$, is the scalar $x_1z$ in vacuum coordinates. In particular $K_z$ determines $z$.

As in \eqref{eq:regP}, the labels $B K_z$ for $B\in\mathcal J$ have equal twists and the corresponding characters sum to $\chi_{(V,\omega_z)}$. If $J$ occurs, the grading on $JK_z$ is the grading of $J$ for $\omega_z$ shifted by $\kappa_z/2$. Thus its lowest weight is strictly greater than that of $K_z$. Since $\theta_J=-1$ and $\theta_{JK_z}=\theta_{K_z}$, balancing gives $\mu_{K_z}=-1$. Hence $K_a^{-1}K_z$ is local in both cases. It induces a simple current $M_z$ for the original VOA by \eqref{eq:reginduce}. Its character is the indicated sum by \eqref{eq:regtrace}. The orbit $\{B K_z\}$ is recovered from the restriction of $M_z$ by multiplication by $K_a$. It has a unique member of least weight, giving injectivity. The leading term gives the dimension of the lowest space and the central charge identity in \eqref{eq:shiftchars}.
\end{proof}

\begin{corollary}\label[corollary]{cor:autreg}
For a regular VOA of CFT type the unipotent radical of $\Aut(V,\omega)$ is $N=\{\exp(u_0):u\in\mathfrak n\}$, where $\mathfrak n$ is the radical of the pairing $(x,y)\mapsto x_1 y$ on $V_1$. One has
\[
             \Aut(V,\omega)=N\rtimes\operatorname{Stab}_G(a).
\]
In particular $\Aut(V,\omega)$ is reductive if and only if $x_1y$ is nondegenerate on $V_1$.
\end{corollary}

\begin{proof}
The action on the solutions gives the decomposition since $\mathfrak n$ is intrinsic to $(V,\omega)$. The group $N$ is closed and unipotent. Indeed on the finite sum of graded pieces through a generating weight it acts by unipotent matrices with logarithms in the linear space of restrictions of $\{u_0\mid u\in\mathfrak n\}$. The exponential and logarithm are polynomial inverses there.
By \cite[Theorem 1.1]{Han} the automorphism group is algebraic with Lie algebra the zero modes of $V_1$. The stabilizer has Lie algebra the zero modes of $\mathfrak l$, acting completely reducibly on the same faithful finite-dimensional representation by \cite[Theorem 1]{DMRank}. Its unipotent radical is therefore trivial. Indeed a connected normal unipotent subgroup fixes a nonzero vector on each irreducible summand for the identity component, hence fixes the whole summand by normality.
\end{proof}

\subsection{Reconstruction in the original grading}\label{sec:regshort}

We now extend the linear cutoff of \compref{thm:barerecover}{110}{Theorem~II.7.1} to the grading in which a regular VOA is given. Two issues arise. Its weight-one form can be degenerate, and the mode of degree $-1$ changes when we correct the grading. We first recover the correcting current $a$. Translation then decreases a mode index, and the known mode $a_1$ increases it on every state of nonzero charge.

\begin{theorem}\label{thm:regshort}
Fix a real $C\ge0$ and an integer $r\ge1$. Among regular VOAs of CFT type with effective central charge at most $C$ and at most $r$ inequivalent simple modules, the graded space, vacuum and maps
\[
              V_i\times V_j\to V_{j-1},\qquad (x,y)\mapsto x_i y,
              \qquad 1\le i,j\le N,
\]
through $N=O_r(1+C)$ determine the VOA up to isomorphism. There is a $K_*\le N$ such that every isomorphism of these data restricts through original weight $K_*$ to a map extending uniquely to a VOA isomorphism. For rational $C$ both bounds are computable.
\end{theorem}

We use the sharper cutoffs of \compref{eq:barecut}{119}{(II.7.25)} at rank bound $4r$. We give the formulas since the linked preprint uses larger bounds. Write $H_1$ for the numerical cutoff called $H$ in article~II. Take an integer $R\ge2$ bounding the Frobenius--Perron dimensions of the strongly rational categories at this rank bound, as in \compref{prop:effchars}{23}{Proposition~I.3.7}. Set $A=C/24+(R-1)/2$. As in \compref{eq:wordlength}{116}{(II.7.15)} put $\rho=R-1$ and take $j_R$ least among positive integers with $(1-1/\rho)^{j_R}\le1/2$. Use
\[
\begin{aligned}
 J(m,t)&=(m-1)(t+m/12), & D_s&=\max\{2R,\lceil R^{s/2}\rceil\},\\
 n(R)&=4\lfloor\rho^{j_R/2}\rfloor,&
 u&=\lceil\log_2(2n(R))\rceil .
\end{aligned}
\]
For $s=3,5$ put
\[
  L_s(t)=(3sD_s+1)t+(s-2)\binom{D_s}{2},\qquad L=L_5 .
\]
If both corrected algebras $U$ have $h_i\notin\Z_{\le0}$ for every nonvacuum simple label, we may instead take $u=0$ as in \compref{thm:barerecover}{110}{Theorem~II.7.1}. If both are positive, we may also take $L=L_3$. Here $J(m,t)$ is a numerical function, whereas $J$ alone denotes the simple current. With superscripts $\circ j$ denoting iteration, take
\[
 \begin{aligned}
 H_0&=\left\lceil\max\{R,C/4+5(R-1)/2,A+J(R,A)\}\right\rceil,\\
 H_1&=L_3^{\circ u}(H_0),\qquad K=L^{\circ2}(H_1).
 \end{aligned}
\]
Thus $H_0$ bounds the absolute values of the lowest weights of all simple $U$-modules. For the desired range of original weights $j\le 2K$, the corrected weights will be at most $a_*=4K+5H_0$ by \eqref{eq:twogradings}. We first distinguish $J$, if present, from the other simple labels at its lowest weight. The subsequent calculation up to $a_*$ requires only the single label $J$. Accordingly we use the following cutoffs for $U$.
\[
 \begin{aligned}
 K'&=4(a_*+H_0),\qquad b'=L^{\circ2}(K'),\qquad P'=3L(b'),\\
 M&=\max\{P'+1,\lceil H_1+J(2R,H_1)+RP'/6\rceil\} .
 \end{aligned}
\]
In the original grading we may take
\begin{equation}\label{eq:origcut}
                         N=2M+2,\qquad K_*=2K .
\end{equation}
In the variant at the end of the proof of \compref{thm:barerecover}{110}{Theorem~II.7.1}, we keep $H_1$ fixed and require agreement of the corrected algebras through $K'$.

\begin{proof}[Proof of \cref{thm:regshort}]
Use \compref{eq:correction}{46}{(I.6.1)} on each side. For the moment write $s$ for a corrected weight, $j$ for an original weight and $\lambda$ for the $a_0$-eigenvalue, so $j=s+\lambda$. By \compref{prop:regreduction}{46}{Proposition~I.6.2} the strongly rational $U$ satisfies the bounds $C,4r$. We have
\begin{equation}\label{eq:twogradings}
                  j\le2s,\qquad s\le 2j+5H_0 .
\end{equation}
Indeed $s-\lambda\ge0$ by the opposite shift. The shift by $2a$ on the simple $U$-modules $U,J$ occurring in $V$ gives $s+2\lambda+2\kappa\ge-H_0$, by the same calculation with $\Delta$ as in \compref{prop:regreduction}{46}{Proposition~I.6.2}. Also $\kappa/2$ is the lowest weight of $U^{(a)}$, so $\kappa\le2H_0$. This proves \eqref{eq:twogradings}.

\emph{Finding the conformal vector.}
Identify the given data, treating the trivial VOA separately. The first translation argument in \compref{thm:onedegree}{73}{Theorem~II.4.7} uses only CFT type. Thus $T$ is common through input weight $N-2$, and $x_1=-[T,x_2]/2$ for $x\in V_2$ is known there. We claim that $x_1=L(0)$ on these weights characterizes $\omega$.

Indeed for $z=x-\omega$ skew symmetry gives $0=z_1\omega=2z-TL(1)z$. Thus $z=Tw$ for $w\in V_1$ with $w_0=0$ on these weights. In particular $w_0a=0$, so $a_0w=0$ and $w\in U_1^\Omega$ by \compref{eq:newone}{46}{(I.6.2)}. The automorphisms $\exp(t w_0)$ of $U$ act trivially through corrected weight $K$ by \eqref{eq:twogradings}. They are the identity by \compref{cor:barealgo}{123}{Corollary~II.7.8} with starting weight $H_1$. Now \compref{lem:injectzero}{56}{Lemma~I.7.4} gives $w=0$. This proves the claim.

It follows that the equation $2a_1x=L(1)x$ on $V_1$ is common. Take the same solution on the two sides, since all solutions produce conjugate corrected gradings by \cref{thm:conformal}. We know $a_0=-[T,a_1]$ and $\Omega=\omega+Ta$. By \eqref{eq:twogradings} this identifies all corrected spaces through weight $M$ and distinguishes the presence of $J$, since its lowest weight is at most $H_0$.

\emph{Changing the mode index.}
Suppose $x$ has original weight $j$ and nonzero charge $\lambda$. Starting at $x_j$, we can recover every $x_p$ with $p\ge j$ on the given truncation. Indeed
\begin{equation}\label{eq:indexshift}
              \lambda x_{p+1}=[a_1,x_p]-(a_1x)_p .
\end{equation}
This is the commutator formula and $a_0x=\lambda x$. Induct on $j$, then increase $p$ starting at $j$. The state $a_1x$ has the same charge since $[a_0,a_1]=0$, and has weight $j-1$, so its modes on the right are already known. For $j=1$ it vanishes since the vacuum has charge zero. All modes used lower the original weight.

For a simultaneous eigenvector $x\in U_s^\Omega$ with $1\le s\le M$ we need $x_s$ on corrected weights through $M$, including those of $J$. If $j=s+\lambda\le s$, the given mode and \eqref{eq:indexshift} suffice. If $j>s$, take an input of corrected weight $t\le M$ and original weight $i$. The result has corrected weight $t-1$ and original weight $i+\lambda-1$. It is zero whenever $i+\lambda>2t-1$ by \eqref{eq:twogradings}. Otherwise apply $[T,x_p]=-p x_{p-1}$ exactly $\lambda$ times. The terms are multiples of $T^{\lambda-m}x_j T^m$ with $0\le m\le\lambda$, and use original weights at most $i+\lambda\le2M-1$ on the input and output sides. This explains why translation through input weight $2M$ suffices.

The vacuum input causes no loss at the boundary since $x_p\vac=0$ for $p\ge0$. On $U$ this supplies the data of \compref{thm:barerecover}{110}{Theorem~II.7.1} through $M$. We obtain an isomorphism of the corrected VOAs $U$ agreeing through $K'$. It takes $a$ to $a$, so it respects the original conformal vectors as well.

\emph{The possible second summand.}
Use this isomorphism to identify the two copies of $U$. If $J$ occurs, one more commutator with $T$ gives its corrected zero modes $x_{s-1}$ for $s\le K'$ acting through corrected weight $a_*$, since $a_*+1\le M$. At its lowest weight these modes identify the label of $J$. Indeed \compref{prop:loopdensity}{114}{Theorem~II.7.4} at $H_1$ uses states of weight at most $L(H_1)\le K'$ and prescribes endomorphisms at this weight independently across the labels. To see this, project each action at $1$ to the block from that weight to itself. Only the zero mode contributes.

Once the label is known, apply \compref{lem:densitytwo}{112}{Lemma~II.7.3}\textup{(1)} with just this label. Since $J^\vee\boxtimes J=U$, its channel count is one and there is no nonvacuum summand to exclude. Thus a state cutoff of $4(a_*-h_{\min}(U))\le K'$ gives every endomorphism at each fixed weight through $a_*$. The given map there is a scalar multiple of the restriction of a fixed module isomorphism. These scalars agree, since $T$ is common and injective on $J$ by \compref{eq:vactrans}{55}{(I.7.1)} and $J\not\simeq U$. Rescale the module isomorphism by this scalar.

It remains to compare one vacuum coefficient. Let $h$ be the lowest weight of $J$. By the contragredient pairing choose lowest vectors $x,y$ of opposite charges $\lambda,-\lambda$ with $x_{2h-1}y\ne0$ on the first side. Indeed the pairing is perfect there and $a_0$ is skew-adjoint. The original weights $i=h+\lambda$, $j=h-\lambda$ are positive integers. Thus $\lambda\ne0$ since $h$ is half-odd-integral. As $a_1x=a_1y=0$, iteration of \eqref{eq:indexshift} gives
\begin{equation}\label{eq:chargevac}
       x_{2h-1}y=x_{i+j-1}y
                 =\lambda^{1-j} a_1^{\,j-1}(x_i y).
\end{equation}
Every operation on the right is in the given table, since $i,j\le2h\le2H_0$. The restriction of the vertex operator to $J\times J$ is an element of the one-dimensional space $\mathcal I_{JJ}^0$ of $U$-intertwining operators of type $\binom{U}{J\,J}$. The nonzero coefficient in \eqref{eq:chargevac} therefore determines this entire restriction. The mixed products agree by the module structure and skew symmetry.

The resulting isomorphism agrees through corrected weight $a_*$, hence through original weight $2K$ since \eqref{eq:twogradings} gives $s\le4K+5H_0=a_*$ there. Conversely, an automorphism fixing the latter truncation fixes $a$ and $\Omega$, and fixes $U$ through corrected weight $K$. It acts trivially on $U$ by \compref{cor:barealgo}{123}{Corollary~II.7.8} and fixes the lowest space of $J$ if present. Simplicity gives uniqueness.
\end{proof}

\begin{corollary}\label[corollary]{cor:regshort}
Under the hypotheses of \cref{thm:regshort}, the action of $\Aut(V)$ through weight $K_*$ is faithful. Its image is the restriction to this range of the group preserving the indicated data through $N$.
\end{corollary}

\begin{proof}
Restrict the maps in \cref{thm:regshort} to $V_{\le K_*}$. Existence of an extension gives the description of the image, and uniqueness gives faithfulness.
\end{proof}

\subsection{Weakly integral fusion rules and small ranks}\label{sec:ranksmall}

Call the fusion rules weakly integral if the sum of the squares of the Frobenius--Perron dimensions is an integer. For the following statements it suffices to use the fusion ring. By \eqref{eq:reginduce} this is the ring of the local labels of $U$ with each orbit identified, with involution induced by the fusion dual in $U$. Indeed the coefficient of the unit in a product is one precisely for the corresponding dual orbits and zero otherwise.

\begin{proposition}\label[proposition]{prop:weakreg}
For a regular VOA $V$ of CFT type with weakly integral fusion rules, $\sigma=1$ in \compref{eq:correction}{46}{(I.6.1)}. Hence $V$ is a conformal shift of a positive strongly rational VOA. If in addition every simple current has order at most two, then $V$ itself is strongly rational.

For a regular VOA $V$ of CFT type which is not self-contragredient, $r(V)\le4$ if and only if contragredience on the simple modules interchanges just one pair and fixes all other labels. In this case the fusion group is cyclic of order three or four, and the simple current $K=U^{(a)}$ generates it.
\end{proposition}

\begin{proof}
Let $f_i$ be the Frobenius--Perron dimension of $X_i$ in the notation of \cref{thm:regverlinde}. This gives the positive dimension character of the fusion rules of $V$ by \eqref{eq:reginduce}, since $J$ has Frobenius--Perron dimension one. All simple $U$-modules are the $B X_i$ and, if $J$ occurs, the $B K X_i$ for $B\in\mathcal J$. Indeed $K$ interchanges the two monodromy sectors. Thus the Frobenius--Perron dimension of $\operatorname{Rep}(U)$ is $d^2\sum_i f_i^2$, where $d=\ord\sigma$. Under weak integrality, \compref{prop:weakint}{128}{Proposition~II.5.7} gives positivity of $U$. If $J$ occurred, we would have $\mu_{KX_l}=\mu_K\mu_{X_l}=-1$ as in \cref{thm:conformal} with $z=a$. But the column calculation in \cref{thm:regverlinde} gives $\xi_l(J)=1$, so $\dim_{\rm cat} J=-1$. This contradicts \compref{lem:positive}{13}{Lemma~I.2.4}. Thus $d=1$. In this case $V'$ is the simple current $K^{-2}$, so the order condition implies self-contragredience.

Suppose from now on that $V$ is not self-contragredient. Write $D=V'$ and use \cref{cor:regcat}. Suppose first that only $V,D$ are interchanged. Since $S$ commutes with $S^2$, its rows for $V,D$ coincide outside those two columns. In the two exceptional columns the ratios of the $D$-row to the vacuum row are $z,z^{-1}$ with $z=S_{D0}/S_{00}\ne1$, since equality would give identical rows. By \cref{thm:regverlinde} these ratios and the remaining ones are the eigenvalues of the permutation of fusion by $D$. Hence its order $n$ is the order of $z$. Every cycle has length $n$, since $X\mapsto S_{X0}/S_{00}$ is a character of the fusion ring, nonzero on all simples. Counting eigenvalues different from one gives $r(V)(1-1/n)=2$. Thus $r(V)=3$ or $4$.

Conversely suppose $r(V)\le4$. We show that every label is invertible. If some are not, the group of invertibles has order two or three. The twist of $D$ is one. If $D$ fixes every noninvertible, its double braiding with each is trivial by balancing. It also centralizes itself, since $DX=X$ for one such $X$ and the double braiding scalars with $D$ multiply on fusion by the hexagon relations. This contradicts nondegeneracy. The only other possibility is a group of order two with $D$ interchanging two noninvertibles $X,DX$. Here $D$ again centralizes itself by balancing. Both noninvertibles must have nontrivial double braiding with $D$, since they give the same scalar. Thus $X\boxtimes X^\vee$ contains only invertibles. It contains the unit once and $D$ zero times by rigidity, also a contradiction.

By the first assertion, $V$ is a shift of a positive strongly rational VOA $U$ with the same fusion group. This group has an element $K=U^{(a)}$ of order greater than two, since $D=K^{-2}$. Thus it is cyclic of order three or four with generator $K$. In additive notation with $K=1$, contragredience is $i\mapsto-2-i$, giving exactly one pair.
\end{proof}

\begin{example}[Three simple modules]\label[example]{ex:three}
The cyclic group of order three occurs for a non-self-contragredient VOA of central charge six. We describe the lattice to check the uniqueness required by CFT type. Start with $A_3^8$ and identify its discriminant group with $(\Z/4\Z)^8$. Use the subgroup generated by the rows of $(I_4\mid B)$, where
\[
                  B=\begin{pmatrix}
                  2&1&1&1\\3&2&1&3\\3&3&2&1\\3&1&3&2
                  \end{pmatrix}.
\]
In one factor the minimum squared norms in order are $0,3/4,1,3/4$. Each row has minimum squared norm four and $I_4+BB^{\mathsf t}=0$ modulo four. The subgroup thus gives an even unimodular lattice $\Lambda$, since it has order $4^4$. Every nonzero word modulo two has weight at least four, as the binary matrix on the right has zeros on the diagonal and ones elsewhere. A word with an odd entry therefore gives squared norm at least three. A nonzero word with only even entries has at least four entries equal to two. Consequently the only roots are those of the original factors.

Take $A_2$ on the first three coordinates in the first $A_3=\{x\in\Z^4\mid\sum x_i=0\}$. Its orthogonal complement $L$ in $\Lambda$ has rank $22$ and determinant three, since $A_2$ is primitive by its square-free determinant. The root $e_1-e_4$ projects to
$\xi=(1/3,1/3,1/3,-1)$ on $L$, with squared norm $4/3$. This vector belongs to $L^*$ and generates its discriminant group modulo $L$. It is uniquely shortest in its class. Otherwise adding back the $A_2$ component would give another root with the same nonzero projection on $A_2$, impossible from the root list. For the conformal vector $\omega_L+T\xi$ the momentum $\lambda\in L$ starts at weight $(\|\lambda-\xi\|^2-\|\xi\|^2)/2$. Unique minimality gives CFT type. Regularity and the three simple labels $L^*/L$ follow from \cite[Theorems 3.1 and 4.1]{DMShift}. Since the shifted $L(1)$ sends $\xi$ to $-2(\xi,\xi)\vac$, the VOA is not self-contragredient. Its central charge is $22-12\cdot4/3=6$.
\end{example}

\begin{example}[A half-integral auxiliary grading]\label[example]{ex:half}
The case $\sigma\ne1$ occurs in the Bershadsky--Polyakov example of Creutzig, Kanade and McRae \cite[Section 4.4.3, (4.32)--(4.34)]{CKM}. With $(\beta,\beta)=6$ and $L=\Z\beta$, their simple extension with unsigned locality is
\[
 U=V_L\otimes\operatorname{Vir}(3,5),\qquad
 J=V_{\beta/2+L}\otimes W_{1,4},\qquad V=U\oplus J ,
\]
where $W_{1,4}$ has lowest weight $3/4$. Denote the tensor product Virasoro vector by $\Omega$. Put $a=\beta/6$ in the Heisenberg space and use $\omega=\Omega-Ta$. On momentum $t\beta$ the new weight before the Virasoro and oscillator contributions is $3t^2+t$. On $U$ this is nonnegative integral with equality only for $t=0$. For $t\in\tfrac12+\Z$ the sum $3t^2+t+3/4$ is integral and at least one. Thus $\omega$ gives CFT type. The fixed points of the sign on $J$ are regular with this conformal vector by \cite[Proposition 2.14(2)]{SY}, so $V$ is regular by \cite[Lemma 2.15(2)]{SY}. The operator $\Omega_2$ kills the new weight-one space as in the proof of \cref{thm:conformal}. Hence $a$ solves the weight-one equation and $\sigma$ is the indicated sign. Here $r(U)=24$, $r(V)=6$, and \cref{thm:conformal} precludes any self-contragredient conformal vector of CFT type on this vertex algebra.
\end{example}

\section{Graded embeddings and conformal extensions}\label{sec:embeddings}

First we identify the constraint that a grading puts on an embedding. We then consider conformal embeddings. Here the problem is to control all intermediate subalgebras without assuming their simplicity in advance.

\subsection{Zero modes with values in a module}

For an ordinary $U$-module $M$ put $T_M=L_M(-1)$ and recall the opposite field of \compref{sec:vacext}{54}{Section~I.7.3},
\[
     \sum_{j\in\Z}u^{\rm op}_j b\,z^{-j-1}
        =e^{zT_M}Y_M(b,-z)u\qquad(u\in M,\ b\in U).
\] For $u\in M_1$ the map $u^{\rm op}_0$ is a zero-mode derivation into $M$ in the terminology of Qi \cite[Definition 2.7]{Qi}. The following lemma gives equality in the dimension bound of \cite[Proposition 2.9]{Qi} for the conformal grading under rationality. For $M=U$ compare \cite[Lemma 5.1]{Han}.

\begin{lemma}\label[lemma]{lem:modulezero}
Let $U$ be regular of CFT type and $M$ an irreducible $U$-module. Then
\[
 \{u\in M_1\mid u^{\rm op}_0 U=0\}=T_M M_0 .
\]
\end{lemma}

\begin{proof}
By \compref{prop:vacext}{55}{Proposition~I.7.3} the quotient of the left side by $T_M M_0$ is $\operatorname{Ext}^1_{\rm weak}(U,M)$. This vanishes by regularity.
\end{proof}

\subsection{Embeddings of graded vertex algebras}

A graded vertex algebra embedding preserves the vacuum, the products and the grading. The conformal vectors can differ. For a vertex subalgebra $U\subset H$ put
\[
        \operatorname{Com}_H(U)=\{v\in H\mid a_j v=0,\ a\in U,\ j\ge0\}.
\]
Following \cite[Section 2]{CL}, an embedding of vertex algebras underlying VOAs is \emph{semi-conformal} if it intertwines $L(n)$ for every $n\ge0$. For a VOA $H$ of CFT type, the criterion in \cite[Theorem 3.11.12]{LL}, \cite[Section 2]{CL} asks that the image of $\omega_U$ be of weight two and killed by $L_H(1)$. We show that when $U$ is regular of CFT type the second condition follows from the grading.

\begin{proposition}\label[proposition]{prop:semiconf}
Let $U$ be regular of CFT type and $H$ a VOA of CFT type. Every graded vertex algebra embedding $U\to H$ is semi-conformal. Identify $U$ with its image, and put $e=\omega_U$ and $A=\operatorname{Com}_H(U)$. Then
\[
     \omega_H-e\in A,\qquad \ker e_0=A,\qquad
     \ker(T_H-e_0)=\operatorname{Com}_H(A).
\]
\end{proposition}

\begin{proof}
We show that $s=L_H(1)e$ vanishes. The difficulty in applying \cref{lem:modulezero} to $s$ is that skew symmetry in $H$ uses $T_H$, whereas the opposite field for $U$ uses $T_U=e_0$. Put
\[
         T'=T_H-T_U,\qquad R=H/T'H .
\]
Since the two translations agree on $U$, $T'$ commutes with all $U$-modes. Thus $R$ is a weak $U$-module graded by the original degrees of $H$. The two translations agree on $R$, although the original degree operator need not be $e_1$. Writing bars for classes in $R$, skew symmetry gives
\begin{equation}\label{eq:onetranslation}
   \overline{Y_H(v,z)b}=e^{zT_U}Y_R(b,-z)\bar v
                       =Y^{\rm op}(\bar v,z)b\qquad(v\in H,\ b\in U).
\end{equation}

There are two identities to check. First, $e_1s=s$. Indeed applying $L_H(1)$ to $e_1e=2e$ gives $2s=s_1e+e_1s$ since $e_2e=0$, and $s_1e=e_1s$ by skew symmetry and $T_H H_0=0$. Second, $s_0 U\subset T'H$. For $b\in U$, using $e_0 b=T_H b$ gives
\[
   2e_1 b+s_0 b=[L_H(1),e_0]b=2L_H(0)b+T'L_H(1)b .
\]
The grading agrees on $U$, so $s_0 b=T'L_H(1)b$.

By \eqref{eq:onetranslation}, $\bar s^{\rm op}_0 U=0$. The class $\bar s$ has $U$-weight one, so $\bar s\in T_U R$ by \cref{lem:modulezero}, applied to each simple summand of $R$ using regularity. Now take degree one in the original grading of $H$. We get
\[
                 s\in T_U H_0+T'H_0=0 ,
\]
since both translations kill the vacuum.

For every $a\in U$ we have $[T_U,a_{j+1}]=-(j+1)a_j$. On any vector killed by $T_U$ all $a_j$ with $j\ge0$ therefore vanish, by descending induction from truncation. The reverse inclusion follows by taking $a=e$, so $\ker T_U=A$. Now $e_0\omega_H=T_H e$ by skew symmetry and $s=0$, whence $\omega_H-e\in A$. By skew symmetry its nonnegative modes kill $U$, giving semi-conformality.

For $a\in A$ we have $[e_0,a_{j+1}]=(e_0a)_{j+1}=0$, so $[T',a_{j+1}]=-(j+1)a_j$. The same induction gives $\ker T'\subseteq\operatorname{Com}_H(A)$. For the reverse inclusion take $a=\omega_H-e$.
\end{proof}

\subsection{Simple conformal extensions and intermediate subalgebras}\label{sec:ext}

We fix a conformal inclusion $U\subseteq W$, so the conformal vector $\omega$ is the same. For strongly rational $U$, strong rationality of a simple extension of CFT type follows from \cite[Theorem 4.10]{CMSY}. For finite group fixed points, Sun and Yang \cite[Theorem 1.1]{SY} prove equivalence of regularity in the two directions. We use the fusion category in \cref{cor:regcat} to treat arbitrary conformal inclusions and to prove simplicity of every intermediate vertex subalgebra.

\begin{lemma}\label[lemma]{lem:separable}
Let $U$ be a regular VOA of CFT type contained conformally in a simple VOA $W$ of CFT type. Every intermediate vertex subalgebra $B$, including $W$, is simple and is a connected \'etale algebra in $\operatorname{Rep}(U)$. Its category of right modules in $\operatorname{Rep}(U)$ is semisimple.
\end{lemma}

\begin{proof}
Write
\begin{equation}\label{eq:multSpaces}
 W=\bigoplus_i E_i\otimes M^i,\qquad m_i=\dim E_i ,
\end{equation}
where $M^0=U$ and the $M^i$ run over the simple $U$-modules. Regularity gives this decomposition. Each multiplicity is finite by finiteness of the weight space at the lowest weight. Moreover $m_0=1$ and all other nonzero summands have positive integral lowest weights.

Every intermediate algebra $B$ belongs to $\operatorname{Rep}(U)$ by the same argument. Its product makes it a connected commutative algebra object by \cite[Theorem 3.2 and Remark 3.3]{HKL}. Here we use the vertex tensor category of \cref{cor:regcat}. Its multiplication cannot vanish on the tensor product of any two nonzero subobjects. Otherwise the corresponding restriction of the field would vanish by the universal property of the tensor product, whereas
\begin{equation}\label{eq:Winject}
             W\otimes W\longrightarrow W((z)),\qquad
                      x\otimes y\longmapsto Y_W(x,z)y
\end{equation}
is injective by \cite[Lemma 3.1]{DMG}. In particular there is no nonzero nilpotent ideal, since the last nonzero power of such an ideal would have square zero.

By \cite[Theorem 7.1]{CSZ} the algebra object is exact and a product of simple algebras. The tensor unit occurs once, so there is only one factor. Every VOA ideal of $B$ gives an ideal of this algebra object, by composing the restricted field with the quotient map. This proves simplicity of $B$. Exactness in a fusion category implies semisimplicity of the category of right modules by taking the unit as the projective object in the definition. Thus $B$ is separable by \cite[Proposition 2.7]{DMNO}.
\end{proof}

\begin{proposition}\label[proposition]{prop:interregular}
Let $U$ be a regular VOA of CFT type and $W$ a simple VOA of CFT type containing $U$ conformally. Every vertex subalgebra $B$ with $U\subseteq B\subseteq W$ is simple and regular, with $c_{\rm eff}(B)=c_{\rm eff}(U)$.
\end{proposition}

\begin{proof}
By \cref{lem:separable}, $B$ is simple and connected \'etale in $\operatorname{Rep}(U)$.

The grading-restricted generalized $B$-modules restrict to objects of $\operatorname{Rep}(U)$ since the conformal vector is common. Their category is the braided fusion category of local modules for the connected \'etale algebra $B$, by \cite[Theorem 3.65]{CKM} and \cite[Corollary 3.30]{DMNO}. Also $B$ is $C_2$-cofinite by \compref{lem:cn}{39}{Corollary~I.5.5} applied to each simple $U$-summand of $B$, since $x_p B\subseteq C_2(B)$ for $x\in U$ and $p\le-2$. Thus semisimplicity gives rationality by \cite[Proposition 4.16]{McOrb}, hence regularity. Since $\chi_B$ is a finite sum of simple $U$-characters with nonnegative multiplicities, their common positive leading growth in \compref{eq:effgrowth}{47}{(I.6.3)} gives $c_{\rm eff}(B)=c_{\rm eff}(U)$.
\end{proof}

For a regular VOA $U$ of CFT type write $f_i=\operatorname{FPdim}_U M^i$ for the positive dimension character of the fusion ring, extended additively to direct sums. Put
\[
                       F(U)=\sum_i f_i^2 .
\]
We use the index $\operatorname{FPdim}_U W$. If $U$ has a unique simple module of minimum conformal weight, the proof of \cref{thm:onemin} identifies this index with $\lim_{t\downarrow0}\chi_W(it)/\chi_U(it)$.

Dong, Jiao and Xu \cite[Remark 6.11]{DJX} asked about recognizing finite group fixed points by the degree of an extension. Gu and Jiang \cite[Theorem 1.2 and Corollary 4.11]{GJ} give a criterion in terms of the multiplicities and the degree for positive strongly rational $U$ and condensable extensions. For connected \'etale algebras in braided fusion categories, Greenough \cite[Lemma 3.1 and Theorem 3.3]{Gr} proves the multiplicity bound and the recognition criterion with Frobenius--Perron dimensions, without pseudo-unitarity. By \cref{cor:regcat} and the proof of \cref{prop:interregular} this applies here. We give a direct reconstruction of the group from the two-input vertex operators, including a formula for the coproduct on its group algebra.

\begin{theorem}\label{thm:index}
Let $U\subseteq W$ be a conformal inclusion of VOAs of CFT type with $U$ regular and $W$ simple. With \eqref{eq:multSpaces} put $G=\Aut_U(W)$, the group of automorphisms fixing $U$ pointwise. Then $m_i\le f_i$ for every $i$ and
\begin{equation}\label{eq:groupindex}
    |G|\ \le\ \dim\End_U W=\sum_i m_i^2\
      \le\ \operatorname{FPdim}_U W=\sum_i m_i f_i
      =\sqrt{F(U)/F(W)} .
\end{equation}
Equality in either inequality is equivalent to $U=W^G$. In this case $G$ is the unique finite group of automorphisms of $W$ with fixed points $U$.
\end{theorem}

\begin{proof}
\emph{Multiplicities and index.}
Restriction of the product to two summands gives a linear map
\begin{equation}\label{eq:twoinputs}
 Q_{ij}:E_i\otimes E_j\longrightarrow
                 \bigoplus_k E_k\otimes\mathcal I_{ij}^k ,
\end{equation}
where $\mathcal I_{ij}^k$ is the space of $U$-intertwining operators of type $\binom{M^k}{M^i\,M^j}$ and $N_{ij}^k=\dim\mathcal I_{ij}^k$. This uses the common translation operator. Evaluating on fixed nonzero vectors of $M^i,M^j$ and using \eqref{eq:Winject} gives injectivity. Thus
\[
               m_i m_j\le\sum_k N_{ij}^k m_k .
\]
Choose $j$ maximizing $m_j/f_j$. The right side is at most $(m_j/f_j)f_i f_j$, and $m_j>0$. This proves $m_i\le f_i$.

By \cref{lem:separable,prop:interregular}, $W$ is connected \'etale in the nondegenerate braided fusion category $\operatorname{Rep}(U)$ and the category of local modules is braided equivalent to $\operatorname{Rep}(W)$. Thus \cite[Corollary 3.32]{DMNO} gives $F(U)=F(W)(\operatorname{FPdim}_U W)^2$.

\emph{Automorphisms.}
The distinct elements of $G$ are linearly independent in $D=\End_U W$. Given a shortest nontrivial relation $\sum_g c_g g=0$, apply it to $Y_W(x,z)y$. By \eqref{eq:Winject} one gets $\sum_g c_g gx\otimes gy=0$ for all $x,y$. Apply any functional to the first factor. Minimality forces the values of this functional on all $gx$ in the relation to agree. This is impossible. Thus $|G|\le\dim D$, and equality implies $W^G=U$. Indeed if $D$ is spanned by $G$, the projection onto the complement of $U$ in \eqref{eq:multSpaces} is a combination with sum of coefficients zero, so kills $W^G$.

Conversely, suppose $U=W^H$ for some finite subgroup $H$. By \cite[Theorem 1]{DMC} the nonzero multiplicity spaces are precisely the irreducible representations of $H$, each once, so $|H|=\dim D$ and $H=G$. By \cite[Corollary 4.8]{McOrb} the corresponding simple $U$-modules form the tensor subcategory equivalent to $\operatorname{Rep}(H)$, with dual labels for the multiplicity spaces. This applies with trivial cocycle since $W$ is a VOA, using the vertex tensor category of $U$-modules from \cite[Proposition 4.1 and Theorems 4.10--4.11]{HProj}. Thus $m_i=f_i$ whenever $m_i>0$, by uniqueness of the positive dimension character on this subring.

\emph{Recovering the group from the multiplicities.}
It remains to prove that equality in the second inequality suffices. It implies $m_i=f_i$ on the support. For $m_i m_j>0$ we obtain
\[
      m_i m_j\le\sum_k N_{ij}^k m_k\le f_i f_j=m_i m_j .
\]
Thus all the maps \eqref{eq:twoinputs} with nonzero source are isomorphisms. Using
$D=\bigoplus_{m_i>0}\End(E_i)$, define $\Delta:D\to D\otimes D$ on each such block by
\[
 \Delta(b)_{ij}=Q_{ij}^{-1}
        \Big(\bigoplus_k b_k\otimes\id_{\mathcal I_{ij}^k}\Big)Q_{ij}.
\]
Equivalently, writing $\Delta(b)=\sum_\ell b'_\ell\otimes b''_\ell$,
\begin{equation}\label{eq:coact}
             b\,Y_W(x,z)y
                  =\sum_\ell Y_W(b'_\ell x,z)b''_\ell y .
\end{equation}
This determines $\Delta$ by \eqref{eq:Winject}. Setting either input equal to the vacuum gives a counit $\epsilon(b)$ defined by $b\vac=\epsilon(b)\vac$. Skew symmetry gives cocommutativity since $D$ commutes with translation.

For coassociativity, apply $b$ to weak associativity on $x,y,w$. Expanding \eqref{eq:coact} twice applies $(\Delta\otimes\id)\Delta(b)$ to the inputs on the iterate side and $(\id\otimes\Delta)\Delta(b)$ on the product side. Use weak associativity again on the finitely many resulting triples, taking one common clearing power of $z_0+z_2$. Cancelling this power gives equality under the map
\[
        x\otimes y\otimes w\longmapsto Y_W(Y_W(x,z_0)y,z_2)w .
\]
It is injective by \eqref{eq:Winject} applied first to the coefficient of each power of $z_0$ paired with the third input, and then to $x\otimes y\mapsto Y_W(x,z_0)y$. This proves coassociativity.

Now $D^*$ is a finite-dimensional commutative unital algebra. Its characters are the $b\in D$ with $\epsilon(b)=1$ and $\Delta(b)=b\otimes b$. By \eqref{eq:coact} and \eqref{eq:Winject} these are exactly $G$. In fact any such $b$ preserves the vacuum and products, fixes $U$ and is injective by simplicity, hence bijective weight by weight. There are no nonzero tangent vectors at the identity. Such a vector would be a derivation of $W$ vanishing on $U$, and its exponential on each finite-dimensional weight space gives a one-parameter subgroup in the finite group $G$. Composing with group elements gives the same vanishing at every character. A finite-dimensional commutative algebra over $\C$ with this property is reduced by Nakayama's lemma at each maximal ideal. Hence $\dim D=|G|$ as required.
\end{proof}

In particular $F(U)=|G|^2F(W)$ for $U=W^G$. For any proper conformal inclusion as in \cref{thm:index}, one has $\operatorname{FPdim}_U W\ge2$. Thus the number of strict inclusions in any chain between $U$ and $W$ is at most $\log_4(F(U)/F(W))$ by \cref{prop:interregular}. We next bound the total number of intermediate subalgebras. For the description of simple intermediate algebras in a holomorphic extension of a positive strongly rational VOA by fusion subcategories, see \cite[Section 7.2]{MRII}.

\begin{theorem}\label{thm:intermediates}
Let $U\subseteq W$ be a conformal inclusion of VOAs of CFT type with $U$ regular and $W$ simple. The scheme of intermediate vertex subalgebras, in the Grassmannians of the multiplicity spaces \eqref{eq:multSpaces}, is finite \'etale over $\C$. The number of these subalgebras, counted as subspaces of $W$, is at most
\begin{equation}\label{eq:intercount}
 \prod_{i\ne0} B_{\rm int}(m_i),\qquad
 B_{\rm int}(m)=\sum_{p=0}^m 3^{p(m-p)} .
\end{equation}
One may replace $m_i$ by $\lfloor f_i\rfloor$.
\end{theorem}

\begin{proof}
Every intermediate subalgebra has the form $\bigoplus_i P_i\otimes M^i$ with $P_i\subseteq E_i$ and $P_0=E_0$. For each tuple $p_i=\dim P_i$ impose the closed conditions
\[
       Q_{ij}(P_i\otimes P_j)
                \subseteq\bigoplus_k P_k\otimes\mathcal I_{ij}^k
\]
on $\prod_{i\ne0}\operatorname{Gr}(p_i,E_i)$. By linear independence of any bases of the intertwining spaces these are precisely the product conditions. Their disjoint union defines the scheme in the statement.

We show directly that every tangent vector vanishes. Work in $\operatorname{Rep}(U)$, suppressing associators. Put $X=W/B$ with the left and right $B$-actions $\ell,r$ induced by multiplication on $W$. In graph coordinates over $\C[\e]/(\e^2)$ a tangent vector is a $U$-map $\delta:B\to X$ vanishing on $U$. Taking the coefficient of $\e$ in the product conditions gives
\[
 \delta m=\ell(\id\boxtimes\delta)+r(\delta\boxtimes\id)
\]
for the multiplication $m$ of $B$. Indeed the two terms come from moving the inputs, and $\delta m$ from moving the output subspace.

By \cref{lem:separable} choose a $B$-bimodule section $s:B\to B\boxtimes B$ of $m$ and write $e=s\eta$ for the image of the unit. Then
\[
   s=(m\boxtimes\id)(\id\boxtimes e)
      =(\id\boxtimes m)(e\boxtimes\id).
\]
Put $v=\ell(\id\boxtimes\delta)e:\mathbf1\to X$. Applying $\ell(\id\boxtimes\delta)$ to the two expressions for $s$ gives
\[
       \ell(\id\boxtimes v)=\delta+r(v\boxtimes\id)
\]
by the derivation identity and $me=\eta$. But $v=0$ since the unique copy of $U$ in $W$ lies in $B$. Thus $\delta=0$. At every closed point the maximal ideal of the local ring vanishes by Nakayama's lemma. This finite-type scheme is therefore finite and reduced, hence \'etale over $\C$.

Fix the dimensions $p_i$. A single affine chart suffices for all the points with these dimensions. Indeed, in each $E_i$ choose a common complement to the finitely many subspaces $P_i$ that occur. Each condition of complementarity is open and dense in the Grassmannian of possible complements. In these graph coordinates the equations have degree at most three, twice from the two inputs and once from the quotient projection. There are $n=\sum_{i\ne0}p_i(m_i-p_i)$ variables, so the affine B\'ezout bound gives at most $3^n$ points. For $n>0$ one can take $n$ general linear combinations of the equations, cutting the dimension of every positive-dimensional component at each step since the common zero set is finite. For $n=0$ the chart is a point. Summing over the $p_i$ gives \eqref{eq:intercount}. The last assertion follows from \cref{thm:index} and monotonicity of $B_{\rm int}$.
\end{proof}

\section{Finiteness from partial character data}\label{sec:partialdata}

\subsection{Characters of simple currents and their Galois translates}\label{sec:regspectrum}

We keep the notation of \compref{lem:twistlevel}{21}{Lemma~I.3.5}. Write $s(n)$ for the number of squares in $(\Z/n\Z)^\times$. Let $L(b)$ be the least common multiple of the prime powers $p^a\le8b$ with $s(p^a)\le b$, and put $J(m,A)=(m-1)(A+m/12)$. The function $J(m,A)$ is unrelated to the simple current in the conformal shift. Thus $L$ in this section has a different meaning from the linear function used for reconstruction.

The use of tensor powers in \compref{prop:thermal}{12}{Proposition~I.2.3} has another consequence. For simple currents of strongly rational VOAs the trace estimate is the same as for the vacuum. For regular VOAs we will need to account for the shift of the conformal vector. This will also give bounds for certain modules which need not be invertible.

\begin{proposition}\label[proposition]{prop:regthermal}
Let $M$ be a simple current, possibly the vacuum module, of a regular VOA $V$ of CFT type. Use $U,\Omega,a$ as in \compref{eq:correction}{46}{(I.6.1)}, with $a_1a=\kappa\vac$. For $t>0$ one has
\begin{align}
 \tr_M e^{-tL(0)}
      &\le \exp\!\left(\frac{\pi^2 c_{\rm eff}(V)}{6t}
                              +\frac{\kappa t}{2}\right),\label{eq:regtemp}\\
 \chi_M(it/(2\pi))
      &\le \exp\!\left(\frac{c_{\rm eff}(V)}{24}
                                     (t+4\pi^2/t)\right).\label{eq:regchibound}
\end{align}
For strongly rational $V$ one can take $\kappa=0$.
\end{proposition}

\begin{proof}
Tensor powers of $V$ are regular by \compref{lem:tensorregular}{251}{Lemma~I.7.1}. Their simple modules are tensor products, so effective central charges add. The modular matrices are tensor products by factorization of the complete traces. Thus tensor powers of a simple current are simple currents by \eqref{eq:regverlinde}.

For strongly rational $V$ take $a=0$ and use \compref{prop:localcoeff}{109}{Proposition~II.6.4} on the pointed subcategory generated by $M$. Its estimate for the trace has $B=0$. Indeed all fusion products there are simple, and the only intermediate label in $i^\vee i$ is the unit. This gives \eqref{eq:regtemp}.

In general $\chi_M$ is a sum of $d=\ord\sigma\le2$ simple current characters of $U$. Indeed the $X_i$ inducing simple currents are invertible by the dimension calculation in \cref{prop:weakreg}, and \eqref{eq:regtrace} applies. By the first case, \compref{prop:regreduction}{46}{Proposition~I.6.2} and $c(U)=c(V)+12\kappa$, we get \eqref{eq:regtemp} with an extra factor of two. Apply this to $M^{\otimes j}$ over $V^{\otimes j}$ for arbitrary $j$. The sum of the $j$ copies of $a$ solves the weight-one equation with norm $j\kappa$, and the extra factor is still at most two. Taking $j$th roots and letting $j\to\infty$ removes it. Finally multiply by $e^{tc(V)/24}$ and use $c(U)\le c_{\rm eff}(V)$.
\end{proof}

For an automorphism $\gamma$ of the cyclotomic field of \cref{thm:regverlinde}, use the row convention $(G_\gamma)_{i,\widehat\gamma(i)}=\pm1$.

\begin{corollary}\label[corollary]{cor:regspectrum}
Fix $C\in\Q_{\ge0}$ and $b\in\Z_{>0}$. For regular VOAs $V$ of CFT type with $c_{\rm eff}(V)\le C$ and at most $b$ distinct lowest weights of simple modules modulo $\Z$, the level and weight bounds of \compref{lem:twistlevel}{21}{Lemma~I.3.5} hold. The characters of all simple currents and of their Galois translates (the modules with permuted labels) form a finite set. One can compute a common determining truncation and finite lists containing all such truncations and all possible values of any specified Fourier coefficient after any specified modular transformation.
\end{corollary}

\begin{proof}
Apply the proof of \compref{lem:twistlevel}{21}{Lemma~I.3.5} using \cref{thm:regverlinde}. Here and below $f|_0g$ denotes the modular translate $\tau\mapsto f(g\tau)$, and order at infinity means the smallest exponent of $q$. All such translates of any character have order at least $-C/24$. For a simple current, \eqref{eq:regchibound} bounds the coefficient of $q^\alpha$ by $\exp(2\pi(\alpha+C/12))$, by evaluation at $\tau=i$ and nonnegativity. This gives a computable integral majorant on every bounded interval. The proof of \compref{thm:spectrum}{125}{Theorem~II.5.2} and \compref{lem:cuspcompute}{123}{Lemma~II.5.1} now apply. The same finite calculation gives all Galois translates. Indeed $G_\gamma$ is the matrix of a modular transformation by the proof of \cref{thm:regverlinde}, and we need only consider representatives modulo $\Gamma(L(b))$ and both signs.
\end{proof}

We can also bound the character of a single simple module using its Frobenius--Perron dimension. This will be useful when we have no information about the other labels.

\begin{corollary}\label[corollary]{cor:locdims}
In \cref{cor:regspectrum} take also a rational bound $L\ge1$. The assertions on characters and transformed coefficients hold for all simple modules of Frobenius--Perron dimension at most $L$, and for all their Galois translates. There are computable constants $0<l\le H$ depending only on $C,b,L$ such that
\begin{equation}\label{eq:locdims}
       l\le u_X/f_X,\qquad |\gamma(u_X/f_X)|\le H
                    \qquad(f_X\le L)
\end{equation}
for all embeddings $\gamma$, where $u_X$ is the leading coefficient of the character after inversion.
\end{corollary}

\begin{proof}
We first bound the dimension of the subcategory $\mathcal D$ generated by a simple $X$ with $f_X\le L$. All eigenvalues of the fusion matrix $N_X$ belong to a computable finite set. They are algebraic integers in the common cyclotomic field of \cref{cor:regspectrum}, with all conjugates bounded in modulus by $L$. It suffices to bound the elementary symmetric functions of the conjugates. The same holds with $1+2L$ for fusion by $\mathbf1\oplus X\oplus X^\vee$. If that matrix has at most $e$ distinct eigenvalues then every simple of $\mathcal D$ occurs in the first $e$ powers, starting at the unit, by diagonalizability. Hence each occurs in power $e-1$ and $\operatorname{FPdim}\mathcal D\le(1+2L)^{2(e-1)}$.

Enlarge $L$ in the rest of the proof to bound the dimensions of all simples in $\mathcal D$. Use the strongly rational $U$ in \compref{eq:correction}{46}{(I.6.1)}. The simples $B X_i$ in the notation of \eqref{eq:reginduce}, for $M^i\in\mathcal D$ and $B\in\mathcal J$, are closed under products and duals by that formula and rigidity. Their dimensions are $f_i$ by the proof of \cref{prop:weakreg}. Adjoin all powers of the simple current $K$. Every simple in the resulting subcategory is a translate of one of these labels by a power of $K$, so the bound $L$ still holds.

Let $h$ be the minimum weight in this enlarged subcategory. By \compref{eq:fpchannels}{20}{(I.3.18)} and \compref{prop:localcoeff}{109}{Proposition~II.6.4} one may take $B=(L^2-1)/2-2h$ there, giving $h\ge-B/3$ and hence $h\ge-(L^2-1)/2$. Use $B=3(L^2-1)/2$ in \compref{eq:localtemp}{109}{(II.6.4)}. Multiplying by $e^{tc(U)/24}$, using $c(U)\le c_{\rm eff}(U)=c_{\rm eff}(V)$ and summing at most two terms in \eqref{eq:regtrace} gives
\[
      \chi_{M^i}(it/(2\pi))
            \le 2L\exp\!\left(\frac{C}{24}(t+4\pi^2/t)
                                  +\frac{L^2-1}{2}t\right).
\]
Evaluation at $t=2\pi$ now gives the same finite calculation as for \cref{cor:regspectrum}.

In particular the leading coefficients $u_X$ of $\chi_X(-1/\tau)$, positive by \compref{eq:effgrowth}{47}{(I.6.3)}, belong to a computable finite list. The exponent $-c_{\rm eff}/24$ lies in a bounded interval with bounded denominator, so one may retain all positive coefficients in those positions. The $f_X$ already lie in the first finite set. This proves \eqref{eq:locdims}.
\end{proof}

\subsection{Reading the level from low weights}\label{sec:lowlevel}

We can restrict the count of residues in \compref{lem:twistlevel}{21}{Lemma~I.3.5} to a short interval above the minimum. We will use this when the rank itself is unknown. For a regular VOA of CFT type write $A=c_{\rm eff}/24$, $N=\ord T$ and
\begin{equation}\label{eq:lowwindow}
       \Lambda_x=\big\{e^{2\pi i(h_i-c/24)}\ \big|\
                             h_i-h_{\min}\le x\big\},\qquad
       N_x=\operatorname{lcm}_{\lambda\in\Lambda_x}\ord\lambda .
\end{equation}
Thus $\Lambda_x$ records the exponents of the character column $\chi=\boldsymbol\chi_V$ through $x-A$, modulo $\Z$. The common shift by $-c/24$ does not affect their number. The endpoint in \eqref{eq:lowwindow} is included. The counts $b(x)$ below use a strict upper bound instead.

\begin{theorem}\label{thm:lowlevel}
For every regular VOA of CFT type, the level of its one-point representation satisfies
\begin{equation}\label{eq:lowdivisibility}
                 N=N_{c_{\rm eff}/6},\qquad
                 N_{c_{\rm eff}/8}\mid N\mid 3N_{c_{\rm eff}/8}.
\end{equation}
Suppose $A>0$. Put $H=5+8A$ and count the distinct lowest weights modulo $\Z$ in $[h_{\min},h_{\min}+x)$, writing $b(x)$ for their number. The pairs $(x,K)$ we use are
\begin{equation}\label{eq:levelpairs}
       (x,K)=\big(2(1+\delta)A,(1+\delta)/\delta\big)\quad(\delta>0),
             \qquad (2A,H),\qquad \big((2-1/H)A,2H\big).
\end{equation}
Write $Y=Kb(x)$, let $s(n)$ be the number of squares in $(\Z/n\Z)^\times$ and put
\begin{equation}\label{eq:levelpower}
    \mathcal N(Y)=\{n\ge1\mid s(n)< Y^4 \nu(n)\},\qquad
    \nu(n)=\prod_{p^a\parallel n}\big(1+a(1-1/p)\big).
\end{equation}
Every prime power exactly dividing $N$ belongs to $\mathcal N(Y)$. For each Fourier exponent of a character its denominator divides some $n$ in this set. The integer $n$ may depend on the exponent. In \compref{lem:twistlevel}{21}{Lemma~I.3.5} the bound on the dimension of the translates of a single character can also be taken to be $\sum_{n\in\mathcal N(Y)}n^2$.
\end{theorem}

Thus for fixed rational $\delta>0$ the number of residues strictly below $h_{\min}+(1+\delta)c_{\rm eff}/12$ alone bounds $N$ effectively. With an upper bound also on $c_{\rm eff}$ one can omit $\delta$ and even shorten the interval as in the last pair. These tests apply in particular to \compref{thm:spectrum}{125}{Theorem~II.5.2}, \cref{cor:regspectrum}, \cref{thm:onemin}, and \cref{prop:tied}.

The exponent denominators and the determining cutoffs grow at most polynomially in $Y$ for bounded $A$. Indeed
\begin{equation}\label{eq:smallorder}
           \max\mathcal N(Y)=O_\epsilon(Y^{4+\epsilon})
                           \qquad (\epsilon>0)
\end{equation}
with effective constants. For every $\eta>0$ the multiplicative function $n\nu(n)/s(n)$ is $O_\eta(n^\eta)$. Its value on $p^a$ is at most $8(1+a)$, which is at most $p^{a\eta}$ for $p^\eta\ge16$. At the remaining primes take the maximum of $8(1+a)p^{-a\eta}$ for $a\ge1$, a finite calculation for rational $\eta$. This gives \eqref{eq:smallorder} by taking $\eta$ sufficiently small. In particular the total number of residues is at most $\sum_{n\in\mathcal N(Y)}n$.

We first show that a nonzero part of a character vector must have substantial low terms both before and after inversion. Then we bound the norm of inversion between translation eigenspaces at each modulus. The exact assertion \eqref{eq:lowdivisibility} will use orders of scalar functions instead of norms.

\subsubsection{A mean square estimate on the fundamental domain}

\begin{lemma}\label[lemma]{lem:lowangle}
Let $F$ be a nonzero holomorphic column on $\HH$ transforming in weight zero under a finite-dimensional unitary representation $\rho$ of $\SL$. Put $S=\rho(\sh)$ and $T=\rho(\tht)$, with $T$ of finite order. Suppose all exponents are at least $-A$, where $A>0$. Let $P$ be an orthogonal projection commuting with $T$ whose range contains the coefficients of $F$ at exponents strictly below $B>0$. Write $\beta=\|PSP\|$. Then
\begin{equation}\label{eq:meanwindow}
             \beta>\frac{B-A}{B+A}\quad (B>A),\qquad
             \beta>\frac1H\quad (B=A),\qquad
             \beta>\frac1{2H}\quad \big(B=(1-1/H)A\big),
\end{equation}
where $H=5+8A$. More generally, putting $K_B=4B+2$, we have
\[
     (5+8B)\beta>1-K_B(A/B-1)
           \qquad\text{if }K_B(A/B-1)\le\tfrac12 .
\]
\end{lemma}

\begin{proof}
Identify the vertical sides of the standard fundamental domain by $q=e^{2\pi i\tau}$. Filling in the cusp gives the Jordan domain with boundary
\[
             q=\exp\big(2\pi i x-2\pi\sqrt{1-x^2}\big),
                          \qquad -1/2\le x\le 1/2 .
\]
On this boundary $\sh$ acts by complex conjugation. Let $q=\phi(z)$ be the Riemann map from the disk, normalized by $\phi(0)=0$ and $\phi'(0)>0$. It commutes with conjugation and extends homeomorphically to the boundary by the Carath\'eodory theorem.

\emph{The first moment of the exponents.}
In the disk coordinate write $F=\sum_\alpha v_\alpha z^\alpha$ on a finite root cover. Substitution adds only nonnegative integers to the powers, so $(1-P)v_\alpha=0$ for $\alpha<B$. Coefficients at different powers modulo $\Z$ are orthogonal, since they belong to different eigenspaces of $T$.

The one-form $(2\pi i)^{-1}F^*dF$ is invariant by unitarity. Integrate its exterior derivative over the part of the fundamental domain outside $|z|<r$, with $0<r<1$. In a local coordinate $\tau=x+iy$ this derivative is $\|F'(\tau)\|^2\,dx\,dy/\pi$. The vertical sides cancel by translation and the two halves of the lower arc cancel by inversion, with opposite orientations. Thus Stokes' theorem gives, with the circle traversed counterclockwise,
\[
   \sum_\alpha \alpha\|v_\alpha\|^2 r^{2\alpha}
                =\frac1{2\pi i}\int_{|z|=r}F^*dF\le0 .
\]
Only the inner circle was parametrized by the Riemann map, so no derivative at a corner is needed.

Write $u(t)=F(e^{it})$, $-\pi<t<\pi$, in the branch from the standard domain. Normalize its mean square norm to one. By continuity up to the boundary on the closed sector, Parseval's identity and the last inequality as $r\uparrow1$ give
\[
        \sum_\alpha\|v_\alpha\|^2=1,\qquad
        \sum_\alpha\alpha\|v_\alpha\|^2\le0 .
\]
Here the negative powers are finite and the positive terms increase monotonically. Put $v=Pu$, $x=u-v$ and $a=\|v\|^2$ in the mean square norm. The powers in $v$ start at $-A$ or higher, those in $x$ at $B$ or higher. Separating the two contributions gives
\begin{equation}\label{eq:excess}
    \sum_{\alpha\ge B}(\alpha-B)\|(1-P)v_\alpha\|^2
                         \le (A+B)a-B .
\end{equation}

\emph{The two projections.}
Now $Su(t)=u(-t)$. Thus for $Q=S^{-1}PS$ and $w=Qu$ we have $\|w\|^2=a$. We have $\|PQ\|=\beta$, so $|\langle v,w\rangle|\le\beta a$. Thus
\[
    4a^2=|\langle u,v+w\rangle|^2
                \le\|v+w\|^2\le2(1+\beta)a .
\]
Since $a\ge B/(A+B)$ by \eqref{eq:excess}, we get $2B/(A+B)\le2a\le1+\beta$. For $B>A$ equality throughout would force $u(t)=v_{-A}e^{-iAt}+v_B e^{iBt}$ since equality in the moment estimate requires $Pu$ to be supported at $-A$ and $(1-P)u$ at $B$. Such a nonzero sum cannot satisfy the reflection identity, by linear independence of the exponentials.

\emph{Using the phases of translation.}
At $B=A$ the preceding argument gives only $\beta\ge0$. For each eigenvalue of $T$ write it as $e^{2\pi i(B+d)}$ with $0\le d<1$, and let $D$ act by $d$ there. On that eigenspace the exponents in $x$ start at $B+d$ or higher. Thus $\langle Dx,x\rangle\le(A+B)a-B$ by \eqref{eq:excess}. Put $z=\Re\langle v,w\rangle/a\le\beta$. Since $\|w-x\|^2=1-2(1-z)a$,
\[
       B\|w-x\|^2+\langle Dx,x\rangle\le (A-B+2Bz)a .
\]
Completing the square on each eigenspace bounds the left side below by
\[
       B\langle D(B+D)^{-1}w,w\rangle+\frac{B^2}{B+1}\,z^2 a.
\]
Indeed the remainder is the squared norm of $(B+D)^{1/2}(x-B(B+D)^{-1}w)$. Its projection under $P$ contributes at least $B^2\|Pw\|^2/(B+1)$ since $Px=0$ and $P$ commutes with $D$. Also $\|Pw\|^2\ge z^2a$ by Cauchy--Schwarz.

To estimate the first term put $r=2B/(2B+1)$. We claim that
\[
        K_B\frac{d}{B+d}
           \ge 1-\cos(2\pi d)-\frac{2r}{\pi}\sin(2\pi d).
\]
With $y=1-2d$ this is
\[
 \sin^2(\pi y/2)\ \ge\
 r\left(y-\frac{\sin(\pi y)}{\pi}
                +\frac{(1-r)y^2}{1-(1-r)y}\right).
\]
The left side is at least $y^2$ by concavity of sine on $[0,\pi/2]$. On the right $y-\sin(\pi y)/\pi\le y^2$ for $|y|\le1$. For $y\le0$ the difference is nonpositive. For $0\le y\le1$ use $\sin(\pi y)\ge\pi y(1-y)$, which follows from $\sin t\ge t-t^3/6$ for $0\le y\le1/2$, $t=\pi y$, and then by reflection. The remaining denominator is at least $r$, proving the claim.

\emph{Combining the estimates.}
We have $\|QTQ\|=\|PSTS^{-1}P\|=\beta$ since $STS^{-1}=T^{-1}S^{-1}T^{-1}$. Thus $|\langle Tw,w\rangle|\le\beta a$. Applying the phase bound to $w$ gives
\[
 K_B\langle D(B+D)^{-1}w,w\rangle
       \ge \big(1-\sqrt{1+4r^2/\pi^2}\,\beta\big)a .
\]
Combine this with the square estimate and use that $2z-Bz^2/(B+1)$ is increasing for $z\le1$. With $h=2K_B+1=5+8B$ and $b=K_B B/(B+1)$ this gives
\[
  1-K_B(A/B-1)\le (h+\delta)\beta-b\beta^2,
           \qquad \delta=\sqrt{1+4r^2/\pi^2}-1 .
\]
Here $\delta<2r^2/9<b/(2h)$. The latter comparison, with $u=2B+1$, reduces to $9u^3-2(u^2-1)(4u+1)=u(u-1)^2+7u+2>0$. The quadratic on the right increases on $[0,1]$ and is strictly below $1/2$ at $\beta=1/(2h)$. Thus if the left side is at least $1/2$, then $\beta>1/(2h)$ and the right side is strictly below $h\beta$. This proves the general estimate.

At $B=A$ it gives $\beta>1/H$. For $B=(1-1/H)A$ we have $K_B(A/B-1)=K_B/(H-1)<1/2$ and $h<H$, giving $\beta>1/(2H)$.
\end{proof}

\subsubsection{Two unipotent subgroups}

For an integer $q_0\ge1$ let $R=\Z/q_0\Z$ and let $G=\mathrm{SL}_2(R)$. Use
\[
 U(x)=\begin{pmatrix}1&x\\0&1\end{pmatrix},\quad
 D(t)=\operatorname{diag}(t,t^{-1}),\quad
 L(y)=\begin{pmatrix}1&0\\y&1\end{pmatrix},
                   \qquad S=\begin{pmatrix}0&-1\\1&0\end{pmatrix}.
\]
Take a unitary irreducible representation $\pi$ on which $\pi(U(1))$ has order $q_0$. Write $P_\lambda$ for the projection to its $\lambda$-eigenspace.

\begin{lemma}\label[lemma]{lem:localangle}
For the above representation of $G$,
\begin{equation}\label{eq:anglemass}
           \|P_\lambda\pi(S)P_\mu\|^4
                   \le\frac{\nu(q_0)}{s(q_0)}.
\end{equation}
\end{lemma}

\begin{proof}
Multiply the operator in \eqref{eq:anglemass} by its adjoint on the right. The product is $\pi(f)=\sum_g f(g)\pi(g)$ for the function obtained by averaging
\[
                         U(x)L(y)U(z),\qquad x,y,z\in R ,
\]
with complex phases from the eigenprojections. In fact the middle projection $\pi(S)P_\mu\pi(S)^{-1}$ averages the lower subgroup. For fixed product matrix, $y$ is its lower left entry. The diagonal entries fix $xy,yz$. Any change in $x,z$ preserving these products leaves $xyz$ unchanged, so the upper right entry $x+z+xyz$ fixes $x+z$. Thus every nonempty fiber has size exactly $\gcd(y,q_0)$, by adding to $x$ and subtracting from $z$ an element annihilated by $y$. Dropping the phases gives
\[
       |G|\sum_g |f(g)|^2
       \le \frac1{q_0}\sum_{y\in R}\gcd(y,q_0)=\nu(q_0).
\]
The average factors by the Chinese remainder theorem, with local value $1+a(1-1/p)$ by summing over the valuations of $y$. Also $|G|\le q_0^3$ by counting first columns and then second columns. Schur orthogonality gives
\[
         \|\pi(f)\|^2\le\|\pi(f)\|_{\rm HS}^2
              \le \frac{|G|}{\dim\pi}\sum_g|f(g)|^2 .
\]
By the Chinese remainder theorem $\pi$ is a tensor product of irreducibles at the prime powers. Each local translation has full prime power order, hence a primitive eigenvalue. Their product gives a primitive $q_0$th root in the spectrum of $\pi(U(1))$, and conjugation by $D(t)$ gives all its powers by squares of units. This proves \eqref{eq:anglemass}.
\end{proof}

\begin{lemma}\label[lemma]{lem:localannihilator}
Now suppose $q_0=p^a$ and let $E$ be the fixed space of $U(p^{a-1}R)$. There is a nonzero vector perpendicular to $\pi(g)E$ for at least a quarter of the elements $g\in G$. Except for $p^a=3$ one can take at least a third.
\end{lemma}

\begin{proof}
Suppose first $a\ge2$. The kernel of reduction modulo $p^{a-1}$ identifies with the additive group of trace-zero matrices over $\mathbb F_p$ by $B\mapsto1+p^{a-1}B$. There are no invariant vectors for this kernel by normality and the order of $\pi(U(1))$. Take any eigenvector for a character of the kernel that occurs, and write its nonzero linear functional on the matrices as $\ell$, using $t\mapsto e^{2\pi it/p}$. For $g$ with first column $(x,y)^{\mathsf t}$ modulo $p$, the vector is perpendicular to $\pi(g)E$ whenever
\[
           \ell(g E_{12} g^{-1})=
            \ell\!\begin{pmatrix}-xy&x^2\\-y^2&xy\end{pmatrix}\ne0 .
\]
This is a nonzero binary quadratic form, even for $p=2$. It vanishes on at most two of the $p+1$ lines, and the lines occur equally often. The proportion is at least $(p-1)/(p+1)$.

Now let $a=1$ and put $m=\dim\pi$, $d=\dim E$. We may assume $d>0$. We show that
\[
                         m\ge (p+1)d/2 .
\]
Choose a simultaneous eigenvector $v\ne0$ for the diagonal group on $E$. Its line is stable under the upper triangular subgroup. The $p+1$ cosets of this subgroup therefore give a spanning list for $\pi$ by irreducibility,
\[
                        v,\qquad \pi(U(x)S)v
                              \quad(x\in\mathbb F_p).
\]
Under orthogonal projection to $E$ the last $p$ vectors all have the same image $w$. Thus $E$ is spanned by $v,w$.

If $d=1$, the spectrum of $\pi(U(1))$ includes $1$ and at least $(p-1)/2$ nontrivial eigenvalues by conjugation by the $D(t)$. If $d=2$, the displayed list is independent. Indeed projection to $E$ forces the coefficient of $v$ in any relation to be zero since $v,w$ are independent. The group permutes the list up to nonzero scalars, transitively on its positions, so every coefficient is zero. This proves the dimension bound in both cases.

The same cosets index the spaces $\pi(g)E$ with equal frequency. The sum of any $k<(p+1)/2$ of them has dimension at most $kd<m$. A nonzero vector perpendicular to that sum gives the required fraction on taking $k=\lfloor p/2\rfloor$.
\end{proof}

\begin{proof}[Proof of \cref{thm:lowlevel}]
If $A=0$, all characters are constant since their translates are bounded at infinity and the representation has finite image. Thus $N=1$ since every character is nonzero. Assume $A>0$ and use the unitary representation of $G_N=\mathrm{SL}_2(\Z/N\Z)$ given by \cref{thm:regverlinde}. Project $\chi$ orthogonally to any irreducible summand with nonzero projection $F$. Let $n\mid N$ be the order of translation on this summand.

By \eqref{eq:levelker} this summand factors through $G_n$.

\emph{Counting residues.}
Apply \cref{lem:lowangle} with $B=x-A$. Use either $q_0=n$ or a full prime power factor $q_0=p^a$ of $n$. On the summand $G_{q_0}$ acts by an irreducible representation $\pi$ on the first tensor factor, and $G_{n/q_0}$ acts on the second. Translation on the first factor is the power of the full translation with exponent one modulo $q_0$ and zero modulo $n/q_0$. Thus its order is $q_0$. Among the $T$-eigenvalues corresponding to the $b(x)$ residues, take those present on this summand and raise them to this power. For $P$ use the sum of the projections on the first factor for the resulting distinct eigenvalues, tensored with the identity on the second. Its range contains the coefficients of $F$ strictly below $B$ since descendants only raise the exponent by integers. Inversion acts by $\pi(S)$ tensored with a unitary operator. Hence
\[
             1/K<\|P\rho(\sh)P\|
                  \le b(x)\max_{\lambda,\mu}\|P_\lambda\pi(S)P_\mu\|
\]
by the block matrix norm estimate. Thus $q_0\in\mathcal N(Y)$ by \cref{lem:localangle}. Every eigenvalue of $T$ occurs in some such $F$ since all entries of $\chi$ are nonzero. In particular every prime power exactly dividing $N$ occurs as a full prime power factor of some $n$.

Group the projections of $\chi$ by $n$. For each $n$ the $i$th entry of the corresponding sum is invariant under $\Gamma(n)$ and an eigenfunction of translation if nonzero, since the projection commutes with $T$. Its translates therefore span a space of dimension at most $|G_n|/n\le n^2$, by taking cosets of the upper unipotent subgroup. This proves the dimension bound.

\emph{Reading the prime powers.}
Fix $p^a$ exactly dividing $N$ and a summand as above with $p^a\mid n$. Put $x=4A$ for $p^a=3$ and $x=3A$ otherwise. If $p^a$ does not divide $N_x$, every eigenvalue contributing through $x-A$ has $p$-part of order dividing $p^{a-1}$. Thus these coefficients of $F$ belong to the fixed space $E$ of \cref{lem:localannihilator} tensored with the multiplicity space. Pair $F$ against a vector as in \cref{lem:localannihilator} tensored with a suitable vector of the multiplicity space. We can arrange a nonzero scalar function $f$ this way. In fact the orbit of the first vector spans the irreducible space, and each of its translates has the same proportion in the lemma.

In the product of $f|_0 g$ over $\mathrm{SL}_2(\Z/N\Z)$ all factors have order at least $-A$. At least the fraction $A/x$ have order strictly greater than $x-A$, since their terms through that order are annihilated. The product is therefore a nonzero invariant function holomorphic on $\HH$ and vanishing at infinity, which is impossible. This proves $p^a\mid N_x$ and hence \eqref{eq:lowdivisibility}.
\end{proof}

\subsubsection{How much of the fusion category occurs in low weights?}

For a regular VOA of CFT type put $f_i=\operatorname{FPdim}M^i$, $F(V)=\sum_i f_i^2$, and
\[
             W(x)=\sum_{h_i-h_{\min}<x} f_i^2 .
\]
Each label contributes its squared Frobenius--Perron dimension, regardless of the number of states in the module. Let $o$ denote the column of positive Verlinde ratios as in \compref{lem:minprimary}{22}{Lemma~I.3.6}, now using \cref{thm:regverlinde}. Write $\varphi$ for Euler's totient.

\begin{corollary}\label[corollary]{cor:lowfusion}
Let $V$ be a nontrivial regular VOA of CFT type. For each pair $(x,K)$ of \eqref{eq:levelpairs},
\begin{equation}\label{eq:lowfusion}
          \frac{\sqrt{F(V)}}{K}
                       < f_o^{\,\varphi(N)-1} W(x),\qquad N=\ord T .
\end{equation}
Fix a rational $\delta>0$. An upper bound on $W((1+\delta)c_{\rm eff}/12)$ alone gives a computable bound on $F(V)$, hence on the rank and all fusion multiplicities. With an upper bound also on $c_{\rm eff}$ there are only finitely many isomorphism classes, even if one uses just $W((2-1/H)A)$. For strongly rational VOAs, a bound on $W((1+\delta)c_{\rm eff}/12)$ together with an upper bound on $c$ suffices for finiteness.

In particular, for a positive strongly rational VOA with at least two simple modules the least nonvacuum conformal weight satisfies
\[
                     h_1<\frac{c}{12(1-F(V)^{-1/2})}.
\]
If $F(V)\ge H^2$, then $h_1<c/12$. If $F(V)\ge4H^2$, then $h_1<(2-1/H)A$.
\end{corollary}

\begin{proof}
Apply \cref{lem:lowangle} to the full character column with $P$ the projection onto the labels counted in $W(x)$. This gives $\|PSP\|>1/K$.

For $p_i=\dim M^i_{h_{\min}}$, \compref{eq:effgrowth}{47}{(I.6.3)} gives $Sp>0$, and $S^2p=p$ by contragredience. Thus $p_o>0$ and $S_{io}=f_i/\sqrt{F(V)}$ by \compref{lem:integralties}{126}{Lemma~II.5.5}.

For every $j$ the ratio $S_{oj}/S_{0j}$ is a nonzero algebraic integer in $\Q(e^{2\pi i/N})$. All conjugates have modulus at most $f_o$, being eigenvalues of fusion by $o$. The integral norm bounds its reciprocal by $f_o^{\varphi(N)-1}$. Using also $|S_{ij}/S_{0j}|\le f_i$, we obtain
\[
           |S_{ij}|\le
            f_o^{\varphi(N)-1} f_i |S_{oj}|
              =\frac{f_o^{\varphi(N)-1}}{\sqrt{F(V)}} f_i f_j .
\]
The Hilbert--Schmidt norm bound on the indicated block gives \eqref{eq:lowfusion}.

For each pair $(x,K)$ in \eqref{eq:levelpairs}, we have $f_o^2\le W(x)$, and $b(x)\le W(x)$ since $f_i\ge1$. Hence upper bounds on $K,W(x)$ bound $N$ by \cref{thm:lowlevel}. This proves effectivity. The rank is at most $F(V)$ and $N_{ij}^k\le f_i f_j/f_k\le F(V)$. Apply \compref{thm:regular}{45}{Theorem~I.6.1} and \compref{thm:rankintro}{3}{Theorem~I.1.1}. In the positive case $o=0$ and $W(h_1)=1$. If $h_1>c/12$ use \eqref{eq:lowfusion} at $x=h_1$, and otherwise the displayed bound is immediate. The other two conclusions follow since $W(x)=1$ for $x\le h_1$.
\end{proof}

For pointed fusion rules $F(V)$ is the rank and $W(x)$ counts the labels in the interval. The quadratic order of the bound in this count cannot be reduced. For the rank-one lattice of norm $2m$ the rank of the module category is $2m$, whereas for fixed $x>0$ the number of residues $j\bmod 2m$ with $\min(j,2m-j)^2<4mx$ is of order $\sqrt m$.

\begin{corollary}\label[corollary]{cor:regularcandidates}
For regular VOAs of CFT type, rational upper bounds on $c_{\rm eff}$ and the number of inequivalent simple modules give a computable finite list containing and distinguishing the character vectors by truncations. One can include the fusion rules and the modular matrices on the full traces.
\end{corollary}

\begin{proof}
For $U$ in \compref{eq:correction}{46}{(I.6.1)} use $r(U)\le4r(V)$ and $c(U)\le c_{\rm eff}(V)$ in \compref{prop:effchars}{23}{Proposition~I.3.7}. Take all choices of the simple currents $J$ if present and $K$, and all choices of the labels $X_i$ in \cref{thm:regverlinde}. Compute the fusion rules by \eqref{eq:reginduce}, the characters by \eqref{eq:regtrace} at the vacuum and the matrices by \eqref{eq:regP} using $PP^{\mathsf t}=d\,\id$. The cutoff in \compref{lem:twistlevel}{21}{Lemma~I.3.5} with the rank of $V$ suffices by \cref{thm:regverlinde}. Compute each character of $U$ through at least this exponent before adding the terms in \eqref{eq:regtrace}.
\end{proof}

\subsection{An explicit rank bound from the denominators of the lowest weights}\label{sec:tied}

In the rank estimates below $n$ denotes the least positive integer such that $nh_i\in\Z$ for every lowest weight. This is the order of the projective image of $T$, since the vacuum has lowest weight zero. Put
\[
                       K(n)=n\prod_{p\mid n}p^{1/(p-1)}
\]
with the product over distinct primes.

\begin{theorem}\label{prop:tied}
For any regular VOA $V$ of CFT type, put $m_i=\dim M^i_{h_{\min}}$ for the simple modules $M^i$. Then
\begin{equation}\label{eq:tiedrank}
               r(V)\le K(n)^{c_{\rm eff}(V)}\sum_i m_i^2 .
\end{equation}
Thus upper bounds on $c_{\rm eff}$, the number of distinct lowest weights modulo $\Z$ and the leading coefficient of the diagonal partition function suffice for finiteness up to isomorphism.

If the fusion rules are weakly integral, $\sum_i m_i^2=1$ and the integer $F(V)=\sum_i(\operatorname{FPdim}M^i)^2$ satisfies
\begin{equation}\label{eq:weakindex}
          F(V)\ \mid\ \prod_{p^a\parallel n}
              p^{\lfloor c_{\rm eff}(V)(a+1/(p-1))\rfloor}.
\end{equation}
The exponent $c_{\rm eff}$ in \eqref{eq:tiedrank} is asymptotically sharp even at fixed charge eight.
\end{theorem}

\begin{proof}
We use Kling's comparison of integral structures \cite[Theorem 1.1 and Remark 2.8]{Kling}. We first explain why we can use $n$ even when the linear representation has higher level.

For every prime $p$, normalize all valuations above it by $v(p)=1$. Put $A=c_{\rm eff}/24$. For any simple character $f$ and any $g\in\SL$, every nonzero coefficient $y$ of $f|_0 g$ satisfies
\begin{equation}\label{eq:klingvaluation}
 v(y)\ge
 \begin{cases}
   -12A\big(a+1/(p-1)\big) & (p^a\parallel n,\ a\ge1),\\
   0 &(p\nmid n).
 \end{cases}
\end{equation}
Indeed the projective representation is trivial on $\Gamma(n)$ by \eqref{eq:levelker} applied modulo scalars. Choose $l>0$ clearing the denominator of $A$ and killing the finite group of scalars on this kernel. Then
\[
                          \Delta^{lA}f^l,\qquad\Delta=\eta^{24}=q\prod_{j\ge1}(1-q^j)^{24},
\]
is a modular form on $\Gamma(n)$ of even weight $12lA$, integral at infinity and holomorphic at all cusps by \cref{thm:regverlinde}. We may assume $A>0$, as for $A=0$ the characters are constant.

Enlarge the prime-to-$p$ part of the level to a multiple at least three, and write $m$ for the resulting level. Since the series at infinity is integral, \compref{lem:cuspcompute}{123}{Lemma~II.5.1} puts all cusp expansions in $\Q(e^{2\pi i/m})$. Thus the form is defined over this field by \cite[Proposition A.17]{Kling}. If $p^a\parallel n$, Kling's theorem bounds the denominator at every cusp by $12lA\,p^{a-1}(pa-a+1)$ powers of a uniformizer of the corresponding cyclotomic field at $p$. Indeed geometric integrality gives integrality at each cusp by the change of level basis. Dividing by the ramification index $p^{a-1}(p-1)$ gives $12lA(a+1/(p-1))$ in our normalization. At primes outside $n$ use the prime-to-level comparison. The minimum valuation of the coefficients of a nonzero Laurent series with bounded denominators is additive under products, by scaling to minimum zero and reducing. This applies to $f|_0g$ since it is a finite algebraic combination of integral character series, and $\Delta$ has minimum valuation zero. Division by $l$ proves \eqref{eq:klingvaluation}.

Write $u=Sm$. Every $u_i$ is strictly positive by \compref{eq:effgrowth}{47}{(I.6.3)} and inversion, and all its conjugates are real since complex conjugation commutes with the cyclotomic Galois group. Apply \eqref{eq:klingvaluation} to the leading coefficient $u_i$ at inversion. The product formula and the arithmetic--geometric mean inequality give
\[
      \frac1{[E:\Q]}\sum_{\gamma:E\hookrightarrow\C}\gamma(u_i)^2
                    \ge |\operatorname{Norm}_{E/\Q}(u_i)|^{2/[E:\Q]}
                    \ge K(n)^{-24A}
\]
in a common cyclotomic field $E$. Summing and using $\sum u_i^2=\sum m_i^2$ proves \eqref{eq:tiedrank}. For the finiteness assertion use \cref{cor:regspectrum} and \compref{thm:regular}{45}{Theorem~I.6.1}.

Under weak integrality the minimum is unique with multiplicity one by \cref{prop:weakreg} and \eqref{eq:regtrace}. Thus $u$ is the positive column and $u_0=1/\sqrt{F(V)}$ by normalization. This gives \eqref{eq:weakindex} directly from \eqref{eq:klingvaluation}.

Finally take the lattice $\sqrt p\,E_8$ for primes $p$. Its dual is $p^{-1/2}E_8$. The cosets give $p^8$ simple modules and a root gives the residue $1/p$, so $n=p$ and $c_{\rm eff}=8$ by the lattice character formula \cite[Example 2.4]{MR}. The quotient of the rank by $K(p)^8$ is $p^{-8/(p-1)}$, tending to one. The prime factors in $K(n)/n$ cannot simply be discarded. For the Yang--Lee model, $n=5$, $c_{\rm eff}=2/5$, $\sum_i m_i^2=1$ and $5^{2/5}<2$.
\end{proof}

The sum in \eqref{eq:tiedrank} can be restricted to certain labels. This will let us use a uniqueness condition on just those labels. For a fusion subcategory $\mathcal D\subseteq\operatorname{Rep}(V)$ put
\begin{equation}\label{eq:places}
  \begin{aligned}
  J(\mathcal D)&=\{j\mid S_{Xj}/S_{0j}=f_X
                  \ \text{for all simple }X\in\mathcal D\},\\
  A_{\mathcal D}&=\frac{1}{\operatorname{FPdim}\mathcal D}
             \sum_{X\in\operatorname{Irr}\mathcal D} f_X u_X,
       \qquad u=Sm,\qquad f_X=\operatorname{FPdim}X .
  \end{aligned}
\end{equation}
Here $m_i=\dim M^i_{h_{\min}}$ and $u_i$ is the leading coefficient of the $i$th character after inversion. The set $J(\mathcal D)$ always contains the label $o$ of \compref{lem:integralties}{126}{Lemma~II.5.5}. For a group of simple currents the test is that each current act by the eigenvalue one on column $j$.

\begin{proposition}\label[proposition]{prop:projectrank}
Let $V$ be a regular VOA of CFT type and $\mathcal D$ any fusion subcategory. Write $b_{\mathcal D}=\operatorname{FPdim}\mathcal D$. Then
\begin{align}
         A_{\mathcal D}&=\sum_{j\in J(\mathcal D)}S_{0j}m_j ,
                                   \label{eq:restrictedlead}\\
     \sum_i m_i^2 &\le b_{\mathcal D}\sum_{j\in J(\mathcal D)}m_j^2 ,
                                   \label{eq:restrictedmass}\\
             r(V)&\le K(n)^{c_{\rm eff}(V)}
                        b_{\mathcal D}\sum_{j\in J(\mathcal D)}m_j^2 .
                                   \label{eq:restrictedrank}
\end{align}
The inequality in \eqref{eq:restrictedmass} is strict for a nontrivial $\mathcal D$.
\end{proposition}

\begin{proof}
Put $R=\sum_{X\in\operatorname{Irr}\mathcal D} f_X N_X$. The regular element of the fusion ring of $\mathcal D$ satisfies $N_Y R=f_Y R$ for every simple $Y$ there, by rigidity. Consequently $RS=b_{\mathcal D} S P$, with $P$ the coordinate projection onto $J(\mathcal D)$. This follows column by column from \cref{thm:regverlinde}. The vacuum component of $Ru=b_{\mathcal D} S Pm$ gives \eqref{eq:restrictedlead}. Also
\[
        b_{\mathcal D}\|Pm\|^2=u^*Ru\ge\|u\|^2=\|m\|^2 .
\]
Indeed $u$ is strictly positive and $R-\id$ is entrywise nonnegative, and nonzero for a nontrivial subcategory. Now use \eqref{eq:tiedrank}.
\end{proof}

\subsection{Finiteness from one interval of conformal weights}\label{sec:polar}

For the next result the individual exponents, the central charge and the number of characters may all vary. For a regular VOA of CFT type put
\begin{equation}\label{eq:defpolar}
 \begin{aligned}
   \mathcal P(V)&=\sum_i\sum_{h<c/24}\dim M^i_h ,\\
   W_V(x)&=\sum_i\sum_{x\le h-c/24<x+1}\dim M^i_h ,\\
   Z_V(t)&=\sum_i|\chi_{M^i}(\sqrt{-1}\,t)|^2 \qquad (t>0).
 \end{aligned}
\end{equation}
The function $W_V(x)$ counts states in an interval of length one, including the lower endpoint and excluding the upper one. We reserve $W(x)$ in \cref{cor:lowfusion} for a sum of squared dimensions of simple objects. The number $\mathcal P(V)$ is the sum of the coefficients of the negative powers of $q$ in the simple characters. The index $i$ runs over isomorphism classes, including separate terms for equal characters of inequivalent modules. We use the same convention in the diagonal partition function $Z_V(t)$.

\begin{theorem}\label{thm:polar}
For any family of regular VOAs of CFT type the following are equivalent.
\begin{enumerate}
\item There are only finitely many isomorphism classes in the family.
\item The total number $\mathcal P(V)$ of states of conformal weight strictly below $c(V)/24$ in the sum of the simple modules, counted with multiplicity, is bounded.
\item The values $Z_V(1)=\|\boldsymbol{\chi}_V(\mathrm i)\|_2^2$ of the diagonal partition functions are bounded.
\item The total number $W_V(-1)$ of states of the simple modules in the single interval $[c(V)/24-1,c(V)/24)$ is bounded, with multiplicity.
\end{enumerate}
Equivalently, in \textup{(3)} one can ask for a choice of $t_V>0$ for each $V$ such that $Z_V(t_V)$ is bounded. Likewise in \textup{(4)} one can ask for a choice of $x_V\ge-1$ such that $W_V(x_V)$ is bounded.

From a rational upper bound in any of \textup{(2)}--\textup{(4)} one can compute upper bounds on $c_{\rm eff}$, the rank and the level, and a finite list of truncations containing and distinguishing all possible character vectors. For every $x\ge-1$ we have
\begin{equation}\label{eq:windowgrowth}
\begin{aligned}
    c_{\rm eff}(V)+\log Z_V(1)&=O\big(\log^2(2+W_V(x))\big),\\
    \log r(V)&=O\big((1+\log Z_V(1))^2\big)
                =O\big(\log^4(2+W_V(x))\big)
\end{aligned}
\end{equation}
with absolute effective constants. For bounded $c_{\rm eff}$ the rank is bounded by a polynomial in $Z_V(1)$ and also by one in $1+W_V(x)$.
\end{theorem}

The length one in the moving interval cannot be decreased. For the holomorphic lattice VOAs of $E_8^{\oplus 3m}$ the exponents are integers. Any shorter length allows an interval inside $(0,1)$, where the count is always zero.

For the equivalence and the effective bounds we bound the leading exponent at infinity of each character and evaluate the corresponding term at $\tau=i$. For this step we use only the first pair in \eqref{eq:levelpairs}. The arithmetic at the cusps in \cref{prop:tied} enters later, when we estimate the growth of the rank.

We first bound the effective central charge by counting Virasoro descendants. The representation of the Virasoro algebra on a minimizing module need not be a Verma module. At $c>1$ we instead count vacuum descendants and use \compref{prop:inject}{12}{Proposition~I.2.1} to detect them on that module.

\begin{lemma}\label[lemma]{lem:polarbound}
With $A=c_{\rm eff}/24$ and $D=\mathcal P(V)$ we have
\begin{equation}\label{eq:polarbound}
 \begin{gathered}
     A\le D+1,\qquad D\le 1+\lceil A\rceil W_V(x)\quad(x\ge-1),\\
     D\ge 2^k\qquad\text{if } k\in\Z_{\ge1},\quad k(k+7)< A,\\
     \sqrt{Z_V(1)}\le 1+(1+Ae^{2\pi})De^{2\pi A}.
 \end{gathered}
\end{equation}
\end{lemma}

\begin{proof}
On each simple module translation is injective except for the vacuum line in $V$. Indeed \compref{eq:vactrans}{55}{(I.7.1)} identifies its kernel with the images of the vacuum under module maps from $V$. Apply Schur's lemma.

If $h_{\min}<0$, translate a lowest vector at the minimum to see a nonzero state at each exponent $-A+n$ for $n\ge0$. If $h_{\min}=0$ and $A>0$, the vacuum and the translates of the nonzero conformal vector do the same for $n=0$ and $n\ge2$. This proves the first inequality. In each module there are at most $\lceil A\rceil$ negative exponents. For each such exponent $\alpha$, a unique nonnegative integer $j$ satisfies $\alpha+j\in[x,x+1)$ since $x+1\ge0$. Apply $L(-1)^j$ to the corresponding space. Only the vacuum line can be lost. Different exponents in the same module may map to the same space, which accounts for the factor $\lceil A\rceil$. This proves the second inequality.

Suppose $2r=k(k+7)<A$. There are at least $2^k$ partitions of $r$ into parts at least two. Choose any subset of $4,\ldots,k+3$ and replace the sum of the omitted parts by twos and threes, possible since that sum is zero or at least four. The chosen subset is recovered from the parts at least four.

Take a simple module $M$ at the minimum and write $M(j)=M_{h_{\min}+j}$. If $c>1$, the universal Virasoro vacuum module $U$ at charge $c$ is simple by \cite[Theorem 4.2.1(ii)]{GKvac}. It embeds in $V$ and has a nondegenerate invariant form. The ordered Virasoro monomials just counted are independent in $U_r$. Hence \compref{eq:quadratic}{12}{(I.2.3)} for $U$ acting on $M$ gives
\[
                D\ge\sum_{j=1}^{2r}\dim M(j)
                     \ge\dim U_r\dim M(0)\ge 2^k.
\]
If $c\le1$, write $c=1-6(t-1)^2/t$ with $t>0$. The possible zeros in the Kac determinant are $(c-1)/24+(at-b)^2/(4t)$ for positive integers $a,b$ \cite[proof of Lemma 4.4.2]{GKvac}. Since $h_{\min}=c/24-A<(c-1)/24$, a lowest vector generates a Verma module. The same ordered monomials are independent already in $M(r)$.

Finally we pass to the diagonal partition function. Write $\chi_{M^i}=\sum_\alpha m_{i,\alpha}q^\alpha$, and put
\[
 a_i=\chi_{M^i}(\sqrt{-1}),\qquad
 u_i=\sum_{\alpha<0} m_{i,\alpha} e^{-2\pi\alpha},\qquad
 v_i=a_i-u_i .
\]
Inversion and unitarity give $Z_V(t)=Z_V(1/t)$. Differentiating at one yields
\[
       \sum_i a_i\sum_{\alpha>0}\alpha m_{i,\alpha}e^{-2\pi\alpha}
                   \le A\sum_i a_i u_i .
\]
By translation the inner sum is at least $e^{-2\pi}(v_i-\delta_{i0})$. Indeed every state with exponent $\alpha\ge0$ contributes at $\alpha+1$ with the extra factor $\alpha+1\ge1$, apart from the vacuum if it has nonnegative exponent. Its contribution to $v_0$ in that case is at most one. We obtain
\[
           \|a\|^2\le a_0+(1+Ae^{2\pi})\langle a,u\rangle .
\]
Now use Cauchy--Schwarz and $\|u\|\le De^{2\pi A}$.
\end{proof}

\begin{proof}[\hypertarget{proof-polar}{Proof} of the equivalence and effectivity in \cref{thm:polar}]
Finiteness gives all three bounds, and $W_V(-1)\le\mathcal P(V)$. Put $W=W_V(x)$ for any $x\ge-1$. If $A>8$, choose the largest positive $k$ with $k(k+7)<A$. Then \cref{lem:polarbound} gives
\[
          2^k\le D\le 1+(k+1)(k+8)W,\qquad A\le (k+1)(k+8).
\]
Thus $k=O(\log(2+W))$ effectively, since $(k+1)(k+8)\le2^{k/2}$ for $k\ge20$ by induction. For $A\le8$ one has $D\le1+8W$ by \cref{lem:polarbound}. Thus $W$ bounds both $A$ and $D$. The last estimate of \cref{lem:polarbound} gives the first line of \eqref{eq:windowgrowth}. Combined with $A\le D+1$, it also proves \textup{(2)} $\Rightarrow$ \textup{(3)}.

For any $t>0$ we have $Z_V(1)\le Z_V(t)$. In fact $Z_V(t)$ is convex as a sum of positive multiples of exponentials and its derivative vanishes at one.

\emph{A lower bound from one term.}
Suppose $Z_V(1)\le B$ with $B\ge1$. A state at the minimum gives $e^{4\pi A}\le B$, so we can compute a rational upper bound $A_0$ for $A$. Suppose first that $A>0$. A label with $h_i-h_{\min}<3A$ has leading exponent below $2A$, so its contribution to $Z_V(1)$ is at least $e^{-8\pi A}\ge B^{-2}$. Hence $b(3A)\le B^3$.

Take $\delta=1/2$ in the first pair of \eqref{eq:levelpairs}. With $Y=3B^3$, \cref{thm:lowlevel} bounds all exponent denominators by divisors of the integers in $\mathcal N(Y)$, and the dimension of the translates of each character by
\[
                        d=\sum_{n\in\mathcal N(Y)}n^2 .
\]
These assertions include $A=0$ since then the characters are constant. All translates have order at least $-A_0$. Thus \compref{eq:levelval}{22}{(I.3.22)} bounds the first exponent of \emph{every} character by $J(d,A_0)=(d-1)(A_0+d/12)$. Each leading coefficient is a positive integer. Keeping just this term for each label, even if two characters agree, gives
\begin{equation}\label{eq:firsttermrank}
                 B\ge Z_V(1)\ge r(V)e^{-4\pi J(d,A_0)} .
\end{equation}
This bounds the rank. Apply \compref{thm:regular}{45}{Theorem~I.6.1} to conclude finiteness.

For a bound on the level take the least common multiple of the integers in $\mathcal N(Y)$. To distinguish the character vectors keep powers with the indicated denominators from $-A_0$ through $J(2d,A_0)$ by \compref{eq:levelval}{22}{(I.3.22)} applied to differences. At exponent $\alpha$ the coefficient is at most $\sqrt B\,e^{2\pi\alpha}$. Computable integer majorants suffice for the list.
\end{proof}

\emph{The growth of the rank.}
The exponent in \eqref{eq:firsttermrank} can grow as fast as the square of our dimension bound. To prove the second line of \eqref{eq:windowgrowth} we estimate each row separately at one level on which it is nonzero. This avoids taking the least common multiple of all levels.

\begin{proposition}\label[proposition]{prop:partlevel}
Let $V$ be a regular VOA of CFT type with character column $\chi$ and modular representation $\rho$. Let $\mathcal D$ consist of the orders of translation on the irreducible summands with nonzero projection of $\chi$. For each level put
\[
               C(d)=\prod_{p\mid d}\frac{2p}{p-1}.
\]
Then
\begin{equation}\label{eq:partlevel}
        r(V)\le Z_V(1)\max_{d\in\mathcal D}
                            C(d) K(d)^{c_{\rm eff}(V)} .
\end{equation}
\end{proposition}

The maximum uses the individual levels. Their least common multiple can be much larger. To separate the summands without introducing large denominators, we take differences of translates one prime at a time.

\begin{proof}
Write $N=\ord T$, $A=c_{\rm eff}/24$, $G=\mathrm{SL}_2(\Z/N\Z)$ and $\chi=\sum_\alpha m_\alpha q^\alpha$. Let $P_d$ be the orthogonal projection onto all summands of level $d$. These representations factor through $G_d$ by \eqref{eq:levelker}. The projections are defined over $E=\Q(e^{2\pi i/N})$. Indeed sums over levels dividing a fixed divisor are projections to invariants of reduction kernels. Use inclusion-exclusion. For each fixed $\gamma\in\operatorname{Gal}(E/\Q)$ the matrices $\gamma(P_d)$ are again mutually orthogonal projections, since complex conjugation commutes with $\gamma$.

\emph{Step 1. Separate one level.}
For a scalar row $h$ of the projected characters or a linear combination of their translates over $E$, put
\begin{equation}\label{eq:rownorm}
       \|h\|_{\rm av}^2
        =\mathbb E_{g,\gamma}\sum_\alpha e^{-4\pi\alpha}
                 \big|\gamma\big([q^\alpha](h|_0 g)\big)\big|^2
\end{equation}
with uniform averages over $G$ and $\operatorname{Gal}(E/\Q)$. These sums converge since the translates are linear combinations of characters, whose coefficients are integers. Reindexing $g$ shows that translation preserves this norm.

For each row $i$ choose a maximal $d$ for divisibility among the levels with $h=(P_d\chi)_i\ne0$. For $p^a\parallel d$ let $J_p\subset G$ be the kernel of reduction modulo $p^{a-1}$ in the $p$-factor, with identity in the other factors. On a summand of level $d'$ the $J_p$-invariants are the whole summand if $p^a\nmid d'$ and zero otherwise, by normality and the order of translation.

Starting with $h$, take one difference for each $p\mid d$. If $v\ne0$ is the current function, its average over $J_p$ is zero since it still belongs to the span of the rows at level $d$. Thus
\[
         \mathbb E_{k\in J_p}\|v|_0 k-v\|_{\rm av}^2
                      =2\|v\|_{\rm av}^2 .
\]
The orbit has size at least $p$. Indeed, by \eqref{eq:levelker} in the $p$-factor, $J_p$ is generated by conjugates of the upper translation by $p^{a-1}$. Some such conjugate moves $v$, and its $p$th power acts trivially at level $d$. Thus a proportion at least $1-1/p$ of the differences are nonzero. Choose $k_p$ giving a nonzero difference with squared norm at most $2p\|v\|_{\rm av}^2/(p-1)$.

Differences taken at distinct primes commute, as their elements have disjoint supports in the product decomposition of $G$. The same differences applied to $\chi_i$ give exactly the same final function $f$. Indeed they annihilate each level not divisible by $d$, and all strict multiples already give zero in row $i$. Thus
\[
           0<\|f\|_{\rm av}^2\le C(d)\|(P_d\chi)_i\|_{\rm av}^2.
\]

\emph{Step 2. Control the denominators.}
For every $g\in G$ the coefficients of $f|_0g$ satisfy \eqref{eq:klingvaluation} with $d$ in place of $n$. Fix a prime $p$. At the original level the coefficients of $\chi_i|_0h$ are integral at $p$ whenever $h$ is the identity in the $p$-factor. For $p\mid N$ enlarge the prime-to-$p$ part to a multiple at least three, lifting $h$ to this level. The two cusps specialize to the same component, since the components are indexed by the kernels of the surjections on the unchanged $p$-part of the level structure \cite[Theorem 3.1]{Kling}. After clearing the poles with a power of $\Delta$, multiply by a common power of the uniformizer to obtain an integral section as in the proof of \eqref{eq:klingvaluation}. By \cite[Proposition 2.9]{Kling} the two minimum valuations of its expansions equal the valuation on that component. Undoing the common factors leaves these minima equal. For $p\nmid N$ use the prime-to-level assertion.

Apply to $\chi_i$ just the differences for primes other than $p$, calling the result $f_p$. If $p\nmid d$ this means $f_p=f$. Each translate entering $f_p$ has unchanged $p$-component, so the expansion of $f_p$ at infinity is integral at $p$. The $p$-part of its level divides $p^{v_p(d)}$, including when $p\nmid d$. Otherwise a surviving level would be a strict multiple of $d$, since the other prime powers of $d$ are forced by their differences. Apply the argument for \eqref{eq:klingvaluation} at this level to all translates of $f_p$. If $p\mid d$, subtract two such translates, using $f=f_p|_0k_p-f_p$. This gives the required bound at $p$. The pole bound $A$ is unchanged throughout.

To justify this comparison when the coefficients lie in a larger field, take the level after enlargement to be $m\ge3$ and put $K=\Q(e^{2\pi i/m})$. The space of holomorphic forms of the required weight has a basis with expansions over $K$ at all cusps. Indeed use the interpolation in \compref{lem:cuspcompute}{123}{Lemma~II.5.1}, imposing holomorphy at the cusps without prescribing the expansion at infinity. The resulting system is defined over $K$, and its solutions span the space of forms by the interpolation identity. The $q$-expansion principle identifies the resulting forms over $K$ with sections over $K$ \cite[Proposition A.17]{Kling}.

The coordinates of our form in this basis are algebraic, since they are determined by finitely many Fourier coefficients at infinity. Fix a completion of $K$ at $p$ and a finite extension containing these coordinates. Expand the scalars in a basis of the extension ring of integers over the base ring of integers. Integrality at infinity then holds coordinate by coordinate. Applying Kling's bound to each coordinate gives the same normalized bound over the extension.

\emph{Step 3. One leading term per translate.}
Write $a_g,y_g$ for the order and leading coefficient of $f|_0g$. The product of all these translates is invariant and holomorphic on $\HH$, so $\mathbb E_g a_g\le0$. Step~2 and the product formula as in \cref{prop:tied} give $\mathbb E_\gamma|\gamma(y_g)|^2\ge K(d)^{-24A}$. Keeping just these terms and using convexity,
\[
          \|f\|_{\rm av}^2\ge K(d)^{-24A}\mathbb E_g e^{-4\pi a_g}
                                  \ge K(d)^{-24A}.
\]
Finally the total squared norm available to all rows and all levels is bounded by
\[
 \begin{aligned}
 \sum_{d,i}\|(P_d\chi)_i\|_{\rm av}^2
    &=\mathbb E_{g,\gamma}\sum_{d,\alpha}e^{-4\pi\alpha}
               \|\gamma(P_d\rho(g))m_\alpha\|^2 \\
    &=\sum_\alpha e^{-4\pi\alpha}\|m_\alpha\|^2
            \le Z_V(1)
 \end{aligned}
\]
by orthogonality, unitarity and nonnegativity of the coefficients. Each row contributes at least $C(d)^{-1}K(d)^{-24A}$ at its chosen level. This gives \eqref{eq:partlevel}.
\end{proof}

\begin{proof}[\hypertarget{proof-polargrowth}{Proof} of the growth estimates in \cref{thm:polar}]
Take $B=Z_V(1)$ and $Y=3B^3$ as above. The proof of \cref{thm:lowlevel} gives $\mathcal D\subseteq\mathcal N(Y)$ in \cref{prop:partlevel}. Hence for $R=\max\mathcal N(Y)$ we have
\[
                 r(V)\le 2B R^{1+48A}
\]
since $K(n)\le n^2$ and $C(n)\le 2n$. For the latter bound use $2p/(p-1)\le p$ for odd primes. We have $\log R=O(1+\log B)$ by \eqref{eq:smallorder} and $4\pi A\le\log B$. Together with the first line of \eqref{eq:windowgrowth} proved above this gives the second. For bounded $A$, \eqref{eq:polarbound} gives $\sqrt B=O(1+W_V(x))$, proving both polynomial bounds.
\end{proof}

For large $B$ one can use a smaller cutoff when forming the list. For $A>0$ the labels with $h_i-h_{\min}<2A$ contribute at least $e^{-4\pi A}\ge1/B$ each. Thus $b(2A)\le B^2$, and the middle pair of \eqref{eq:levelpairs} allows $Y=(5+8A_0)B^2+1$ instead. Choose a rational $A_0$ with $0<A_0-(\log B)/(4\pi)<1$. Then \eqref{eq:smallorder} gives $d=\sum_{n\in\mathcal N(Y)}n^2=O_\epsilon(B^{24+\epsilon})$ for every $\epsilon>0$. Both the exponent cutoff and the number of possible powers to retain per character are polynomially bounded in $B$. This does not bound the running time of listing all candidate vectors by a polynomial.

By \cref{thm:polar}, a bound on $\mathcal P(V)$ gives finiteness even if several simple modules attain the minimum weight. In classes admitting effective classification from $c_{\rm eff}$ and rank, one can give the exact list with a prescribed integer upper bound on $\mathcal P(V)$. Indeed that bound is decidable on the resulting list by computing finitely many coefficients. For a bound on $Z_V(1)$ the argument gives an enclosing list in these classes and does not require comparing an infinite series with the input bound at equality.

\begin{corollary}\label[corollary]{cor:polarlabels}
Let $V$ be strongly rational. For each simple module $M^i$ with $h_i<c/24$ suppose that no nonvacuum constituent of $M^i\boxtimes(M^i)^\vee$ has lowest weight in $\Z_{\le0}$. Write $b$ for the number of such labels $i$ with $h_i<c/24$. Suppose $c_{\rm eff}\le C$ and
\[
        \dim\End\big(M^i\boxtimes(M^i)^\vee\big)
                =\sum_k(N_{i i^\vee}^k)^2\le d
                          \qquad(h_i<c/24),
\]
where the endomorphisms are in the fusion category and $d\ge1$ is integral. Then
\begin{equation}\label{eq:polarlabels}
       \mathcal P(V)\le b\exp\!\left(\pi\sqrt{CB/6}\right),
           \qquad B=dC/6+\binom d2 .
\end{equation}
Hence upper bounds on $C,b,d$ suffice for finiteness. The hypothesis on the constituents holds for every positive strongly rational VOA.

The same estimate and finiteness statement hold for regular VOAs of CFT type with weakly integral fusion rules, without any hypothesis on the lowest weights of the constituents. In particular for pointed fusion rules one can take $d=1$.
\end{corollary}

\begin{proof}
Apply \compref{lem:densitytwo}{112}{Lemma~II.7.3}\textup{(1)} to one label at a time with $I=\{i\}$ and $a=c/24$. Then $a-h_{\min}=c_{\rm eff}/24$. The dimension of the part of $M^i$ strictly below $a$ is therefore at most
\[
                 \sqrt{\dim V_{\le B}}\le e^{\pi\sqrt{CB/6}}
\]
by \compref{eq:thermal}{13}{(I.2.7)}. Sum over $i$ and apply \cref{thm:polar}.

For the last assertion use \cref{prop:weakreg}. The characters agree with those of a positive strongly rational VOA after permuting by a simple current, by \eqref{eq:regtrace}. This preserves the polar parts, and tensoring a simple label by a simple current leaves its product with its fusion dual unchanged. The same proof applies to the permuted labels.
\end{proof}

\subsection{Finiteness from a leading coefficient}\label{sec:oneprimary}

Let $V$ be a regular VOA of CFT type. In this subsection $A$ denotes the leading coefficient of the vacuum character at the cusp zero,
\[
        \chi_V(-1/\tau)\sim A q^{-c_{\rm eff}/24}
                 \quad(\tau\to i\infty).
\]
For the trivial subcategory in \eqref{eq:places} one has $A_{\mathcal D}=A$ and $J(\mathcal D)$ is the full set of simple labels. Enlarging $\mathcal D$ allows ties outside $J(\mathcal D)$.

\begin{theorem}\label{thm:onemin}
Consider regular VOAs $V$ of CFT type with a fusion subcategory $\mathcal D$ such that just one simple module with label in $J(\mathcal D)$ has lowest weight $h_{\min}(V)$. This label is the one denoted by $o$ in \compref{lem:integralties}{126}{Lemma~II.5.5}, whose column ratios give the Frobenius--Perron dimensions. Write $m$ for the dimension of its lowest space and $F(V)=\sum_i(\operatorname{FPdim}M^i)^2$. Then
\begin{equation}\label{eq:onemin}
                         F(V)=m^2/A_{\mathcal D}^2 .
\end{equation}
Each of the following sets of data suffices for finiteness of $V$ up to isomorphism.
\begin{enumerate}
\item Upper bounds on $c_{\rm eff}$, $1/A_{\mathcal D}$ and $\max_\gamma|\gamma(A_{\mathcal D})|/A_{\mathcal D}$ over all embeddings. With the bound on $c_{\rm eff}$ retained, prescribing $A_{\mathcal D}$ supplies both other bounds. For strongly rational VOAs one can replace the bound on $c_{\rm eff}$ by one on $c$.
\item Upper bounds on $c_{\rm eff}$, the number of distinct lowest weights modulo $\Z$ and the Frobenius--Perron dimensions of the individual simple objects of $\mathcal D$.
\end{enumerate}
In both cases one can compute upper bounds on $m,F(V)$, the rank and the fusion multiplicities, and a finite list of truncations containing and distinguishing the character vectors. The input bounds are rational. If given, $A_{\mathcal D}$ is specified as a real algebraic number.

In particular, if the minimizing module is unique among all simples, the leading term $Aq^{-c_{\rm eff}/24}$ of the vacuum character after inversion suffices, hence so does the vacuum character itself. For \textup{(2)} one may require uniqueness just among the columns on which all fusion matrices of a given group of simple currents act by one, with no bound on the order of the group. Under weak integrality of the fusion rules, the minimizing module is unique among all simples and its lowest space is a line.
\end{theorem}
The exponent in the leading term matters. For example, the holomorphic VOAs $V_{E_8}^{\otimes k}$ all have $A=1$, while $c_{\rm eff}=8k$ distinguishes them.

If $m_o=1$, it suffices to test for ties on the columns of $J(\mathcal D)$ for which $F(V)|S_{0j}|^2$ is irrational. We prove this for all regular VOAs of CFT type in \cref{prop:weakindex} below.

In \eqref{eq:onemin} the problem is to bound $m$ without already having a bound on the rank. If the label $o$ is a Galois translate of a simple current, as in the Galois shuffle property of \cite[Definition 4]{Gannon}, \cref{cor:regspectrum} bounds $m$ under the hypotheses of \textup{(2)}. The hypotheses of \cref{thm:onemin} do not imply this property. In Gannon's example of the Yang--Lee model tensored with $G_2$ at level one \cite[Section 1 and the discussion after Fact 4]{Gannon}, the four lowest weights are $0,-1/5,2/5,1/5$. The only simple current is the unit. The two columns of fusion eigenvalues in each factor are interchanged by the same nontrivial automorphism of $\Q(\sqrt5)$. Hence a Galois conjugate of the unit cannot change just the first label, as would be needed to reach the minimum. Nevertheless the class of the minimizing module $O=M^o$ is a unit of the integral fusion ring here. In the first factor its class $X$ satisfies $X(X-1)=1$. Thus \compref{lem:galtest}{127}{Lemma~II.5.6} applies also beyond the Galois shuffle case, using \cref{thm:regverlinde} for regular VOAs.

Even without a bound on the level, the ratios of conjugates in \eqref{eq:onemin} will control the field generated by $F(V)$. We use the mean square of the conjugates, as in the work of Cassels and Loxton \cite{Cassels,Loxton} on sums of roots of unity. For related bounds see \cite[Sections 2 and 6]{BDKM}. We need only a sparse expansion at one prime at a time. For the use of cyclotomic degrees in short relations between roots of unity see \cite{Mann}.

\begin{lemma}\label[lemma]{lem:cyclounit}
For an integer $b\ge1$ there is a computable $N_b$ with the following property. If $\alpha$ is a cyclotomic integer, $\alpha^{-1}$ is integral and every conjugate of both numbers has modulus at most $b$, then $\alpha\overline\alpha\in\Q(\zeta_{N_b})$, where $\zeta_n=e^{2\pi i/n}$.
\end{lemma}

\begin{proof}
Multiplying $\alpha$ by a root of unity leaves the hypotheses and $\alpha\overline\alpha$ unchanged. Do so to minimize $n$ with $\alpha\in\Q(\zeta_n)$. We show that every $q=p^a\parallel n$ is at most $4^{2b^2}$. We can then take $N_b=\operatorname{lcm}(1,\ldots,4^{2b^2})$.

Fix $q$, and write $\xi=\zeta_q$, $K=\Q(\zeta_{n/q})$ and $t=1-1/p$. We will put the powers of $\xi$ occurring in $\alpha$ and $\alpha^{-1}$ in so short an interval that the identity $\alpha\cdot\alpha^{-1}=1$ must hold as a Laurent polynomial identity.

\emph{Count the powers in both factors together.}
Write $M(z)$ for the mean of the squared moduli of the conjugates of $z$. For $z=\alpha,\alpha^{-1}$ write
\[
        z=\sum_{0\le i<q/p}\xi^i\sum_{0\le j<p}c_{ij}\zeta_p^j
\]
with algebraic integers $c_{ij}$ in $K$, possible since $\Z[\zeta_n]=\Z[\zeta_{n/q},\xi]$. In each row subtract a most frequent entry from the whole row. The sum is unchanged. Averaging first over the lifts of a fixed image of $\zeta_p$ kills cross terms between rows. The average of $\zeta_p^{j-l}$ over its conjugates is $-1/(p-1)$ for $j\ne l$. Thus
\[
      (p-1)M(z)=\sum_i\sum_{j<l}M(c_{ij}-c_{il}).
\]
If a row has $k_i$ nonzero entries, each value occurs at most $p-k_i$ times, so each entry differs from at least $k_i$ others. This gives at least $pk_i/2$ unequal pairs. Each such pair contributes at least one by the norm inequality. Hence at most $2t M(z)$ powers suffice.

If $b=1$, each expansion has at most $2t<2$ terms. A single term would give a root of unity times $\alpha$ in $K$, contrary to minimality. For $b\ge2$,
\[
      M(\alpha)+M(\alpha^{-1})\le b^2+b^{-2}
\]
by applying $x+x^{-1}\le b^2+b^{-2}$ on $[b^{-2},b^2]$. Multiply the two factors by opposite powers of $\xi$ to make one exponent zero. The number $m$ of distinct nonzero exponents used in the two factors now satisfies
\[
             m\le 2t(b^2+b^{-2})-1\le 2t b^2 .
\]

\emph{Shorten the interval.}
If $m=0$, minimality already fails. Suppose $q>4^{2b^2}$. Then $q>(4/t)^m$ since $t\log(4/t)\le\log4$ for $0<t\le1$. For the $m$ exponents $i$ consider the $q$ points $(hi/q)_i$ modulo one, $0\le h<q$. Open cubes of side $t/4$ about them in the unit torus have total volume greater than one. Two intersect. Subtracting the indices gives $0<h<q$ such that every $hi$ is within $tq/4$ of a multiple of $q$, strictly.

Put $d=\gcd(h,q)$ and $Q=q/d>1$. Let $u$ be inverse to $h/d$ modulo $Q$ and $\eta=\xi^u$. Write $j\equiv hi/d\bmod Q$ with $|j|<tQ/4$. Then $\xi^i/\eta^j$ belongs to $K(\xi^Q)$ since $i-uj$ is divisible by $Q$. Thus the two factors are $f(\eta),g(\eta)$ for Laurent polynomials over $K(\xi^Q)$ supported in $(-tQ/4,tQ/4)$.

Clearing negative powers in $fg-1$ gives a polynomial of degree $<tQ$ vanishing at $\eta$. But $\eta$ is a primitive $q$th root, of degree $\varphi(q)/\varphi(d)\ge tQ$ over $K(\xi^Q)$. Thus $fg=1$. Both polynomials are monomials, so a root of unity times $\alpha$ belongs to $K(\xi^Q)=\Q(\zeta_{n/Q})$. This contradicts minimality.
\end{proof}

We now control the subcategory needed for \compref{prop:localcoeff}{109}{Proposition~II.6.4}. The field degree bound will follow from a bound on the dimensions of the Galois translates of the unit.

\begin{lemma}\label[lemma]{lem:smallprimary}
Let $\mathcal C$ be a modular tensor category over $\C$, let $F=\operatorname{FPdim}\mathcal C$, and let $o$ be the label whose column of Verlinde ratios gives Frobenius--Perron dimensions. From an upper bound on
\[
                        \max_\gamma \sqrt{F/\gamma(F)}
\]
over all embeddings of $\Q(F)$, one can compute upper bounds on $[\Q(F):\Q]$, the Frobenius--Perron dimension of the centralizer of the largest weakly integral fusion subcategory, and that of the fusion subcategory generated by $o$.
\end{lemma}

\begin{proof}
We use Bowen Li's description of the largest weakly integral fusion subcategory \cite[Definition 3.3 and Proposition 3.5]{LiDim}. Put $K=\Q(F)$ and let $a_\gamma$ be the Galois image of the unit under an automorphism $\gamma$ of the cyclotomic field of the modular data. Set $Y_\gamma=a_\gamma\boxtimes a_\gamma^\vee$. For the simple character indexed by $j$, its value on $Y_\gamma$ is
\begin{equation}\label{eq:galindex}
              \gamma(S_{0j}^2)/S_{0j}^2 ,
\end{equation}
a totally positive algebraic integer, with value $F/\gamma(F)$ at $j=o$ \cite[Lemmas 2.6 and 2.8]{LiDim}. If $\gamma$ fixes $F$ then $Y_\gamma$ contains the unit and has Frobenius--Perron dimension one, hence is the unit. Thus every $S_{0j}^2$ belongs to $K$ and $Y_\gamma$ depends only on $\gamma|_K$, since the characters separate the classes. The category $\mathcal B$ generated by these $Y_\gamma$ is the centralizer of the largest weakly integral subcategory $\mathcal E$.

Let $b\ge1$ be an integer upper bound as in the statement. The number $\alpha=\operatorname{FPdim}a_\gamma$ satisfies $\alpha^2=F/\gamma(F)$. It is a cyclotomic integer and $\alpha^{-2}=\gamma(F/\gamma^{-1}(F))$ is integral as well. All conjugates of $F$ lie in $[F/b^2,F]$, the upper bound following either from $\alpha\ge1$ or from the spectral radius bound. Thus all conjugates of $\alpha$ and $\alpha^{-1}$ have modulus at most $b$. By \cref{lem:cyclounit} every $F/\gamma(F)$ belongs to $\Q(\zeta_{N_b})$. So does $F$, since the sum of their reciprocals over the embeddings is the nonzero rational trace of $F$ divided by $F$.

Take $k$ bounding $[K:\Q]$, for instance $\varphi(N_b)$, or use a given smaller bound. Let $Y$ be the sum of the $Y_\gamma$ for one lift per embedding of $K$. Its Frobenius--Perron dimension is at most $R=kb^2$. Every eigenvalue of its fusion matrix lies in $K$ and has all conjugates in $[0,R]$, by \eqref{eq:galindex}, the abelian Galois group and the spectral radius bound. There are at most $e=(R+1)^k$ distinct eigenvalues. Indeed the list of integer parts of the conjugates, taken in a fixed order of embeddings of $K$, distinguishes these algebraic integers, since otherwise their difference would have nonzero absolute norm less than one.

The matrix is diagonalizable. Thus the classes of the powers of $Y$ are spanned by the first $e$ powers, starting with the unit. Every simple of $\mathcal B$ occurs in these powers, hence in $Y^{\boxtimes(e-1)}$ since $Y$ contains the unit. Consequently $\operatorname{FPdim}\mathcal B\le R^{2(e-1)}$.

On $\mathcal E$ the spherical dimensions $d_j$ agree up to sign with the Frobenius--Perron dimensions $f_j$ \cite[proof of Proposition 3.5]{LiDim}. The signs multiply on all fusion summands by equality in the triangle inequality. Hence the subcategory $\mathcal E_+$ of positive sign has index at most two \cite[Corollary 4.28]{DGNO}. On it $S_{jo}/S_{0o}=f_j=d_j$. The centralizer criterion \cite[Proposition C.3]{DGNO}, applied to this entire subcategory, puts $o$ in $\mathcal E_+'$. Now \cite[Theorem 3.14]{DGNO} gives $\operatorname{FPdim}(\mathcal E_+')\le2\operatorname{FPdim}\mathcal B$.
\end{proof}

\begin{proof}[Proof of \cref{thm:onemin}]
Write $O_V$ for the simple module with label $o$ for $V$. It attains the minimum by \compref{lem:integralties}{126}{Lemma~II.5.5} as in \cref{cor:lowfusion}. Now \eqref{eq:restrictedlead} gives $A_{\mathcal D}=m S_{0o}=m/\sqrt{F(V)}$, proving \eqref{eq:onemin}. When $\mathcal D$ is trivial, the full vector of leading coefficients is $m$ times column $o$, cf.\ \cite[Lemma 3.4 and Proposition 3.5]{GJ} in the self-contragredient case.

To reduce \textup{(2)} to \textup{(1)}, use \cref{cor:locdims}. Indeed $A_{\mathcal D}$ is an average of $u_X/f_X$ with weights $f_X^2/b_{\mathcal D}$. The conjugates of the weights are nonnegative and still sum to one, since the $f_X$ are totally real. Thus $A_{\mathcal D}\ge l$ and $|\gamma(A_{\mathcal D})|\le H$ independently of the number of summands.

Return to $U$ as in \compref{eq:correction}{46}{(I.6.1)}. In the notation of \cref{thm:regverlinde,prop:weakreg},
\[
                     F(U)=d^2 F(V)=(dm)^2/A_{\mathcal D}^2 .
\]
The integer $dm$ cancels in $F(U)/\gamma(F(U))$, so the bound on $|\gamma(A_{\mathcal D})|/A_{\mathcal D}$ suffices in \cref{lem:smallprimary} for $\operatorname{Rep}(U)$. Enlarge the resulting subcategory generated by the minimal primary $O_U$ of $U$ by adjoining $J$ if present. This at most doubles its Frobenius--Perron dimension, since all new simples are translates by $J$.

The label of $O_U$ occurs in one of the sums \eqref{eq:regtrace}. For $d=1$ this is immediate. For $d=2$ one has $S^U_{J,O_U}/S^U_{U,O_U}=1$ and $d_J=-1$, so $\mu_{O_U}=-1$. This is precisely the sector exhausted by the $KBX_i$. The column ratio formula following \eqref{eq:regP} shows that the corresponding column of $V$ gives the Frobenius--Perron character, so this sum gives the character of $O_V$. Its one or two terms have labels in the bounded subcategory.

Let $P\ge1$ bound the Frobenius--Perron dimension of that subcategory. Then the simple dimensions there are at most $\sqrt P$ and $m_{ii}=\sum_p (N_{ii}^p)^2\le P$ by \compref{eq:fpchannels}{20}{(I.3.18)}. The minimum $h$ of $U$ occurs there by \compref{lem:minprimary}{22}{Lemma~I.3.6}. For strongly rational $V$ take $U=V$, so even if only an upper bound on $c$ was given we have $c_{\rm eff}\le c+12(P-1)$ by \compref{eq:minweight}{19}{(I.3.15)}. Use \compref{eq:localcoeff}{109}{(II.6.5)} with $s=h$, $B=(P-1)/2-2h$, so $s+B/3\le(P-1)/6$. As $c_{\rm eff}(U)=c_{\rm eff}(V)$ the sum of at most two contributions gives $m\le 2\sqrt P\exp(\pi\sqrt{c_{\rm eff}(V)(P-1)}/3)$. The bound for $1/A_{\mathcal D}$ now gives one on $F(V)$, hence on the rank and fusion multiplicities. Apply \compref{thm:regular}{45}{Theorem~I.6.1} and \cref{cor:regularcandidates}.

A fixed vacuum character fixes $c_{\rm eff}$ and $A$ by inversion. The simple-current case takes $L=1$. The weakly integral assertion was proved in \cref{prop:tied}.
\end{proof}

\subsubsection{The contribution of the weakly integral subcategory}

The next result allows ties at the minimum. We need a line only at the label $o$, where the fusion eigenvalues give the Frobenius--Perron dimensions. For any regular VOA of CFT type write
\[
    E=\sum_{i\,:\,f_i^2\in\Z} f_i^2,\qquad D=F(V)/E,\qquad
    g=\max_\gamma\sqrt{F(V)/\gamma(F(V))}.
\]
Thus $E$ is the dimension of the largest weakly integral fusion subcategory. Indeed the argument at the end of the proof of \compref{lem:integralties}{126}{Lemma~II.5.5} applies to words in all the indicated simples, and every simple of a weakly integral fusion category has integral squared dimension \cite[Lemma 6.4]{DLN}.

\begin{proposition}\label[proposition]{prop:weakindex}
Let $V$ be a regular VOA of CFT type. Suppose that the lowest space of the simple module $O$ with label $o$ is a line. This holds in particular for strongly rational $V$ with pseudo-unitary module category. Write $m_i=\dim M^i_{h_{\min}}$, $u=Sm$, $A=u_0$, and let $n$ be the common denominator in \cref{prop:tied}. Then
\begin{align}
        \sum_i m_i^2&\le D, &
        r(V)&\le K(n)^{c_{\rm eff}}D,                 \label{eq:weakrank}\\
        u_i&\le \frac{D f_i}{\sqrt{F(V)}}, &
        E&\le \min\{A^{-2},K(n)^{c_{\rm eff}}\}D .    \label{eq:weaksize}
\end{align}
If $D>1$ then $\sum_i m_i^2<D$. Upper bounds on $c_{\rm eff}$, $1/A$ and $g$ therefore suffice for finiteness up to isomorphism. The same holds if the number of distinct lowest weights modulo $\Z$ replaces $1/A$. For strongly rational VOAs in both criteria one may use $c$ in place of $c_{\rm eff}$. In either case we obtain a computable bound on $F(V)$ for rational inputs. One may replace the bound on $g$ by the condition that $F(V)$ be a rational multiple of a prescribed positive algebraic number.
\end{proposition}

\begin{proof}
The assertion about pseudo-unitarity follows from the proof of \compref{prop:weakint}{128}{Proposition~II.5.7}. We will apply \cref{prop:projectrank} with a subcategory obtained from the strongly rational $U$ of \compref{eq:correction}{46}{(I.6.1)}.

\emph{Choose the subcategory on $U$.}
Let $\mathcal E_U$ be its largest weakly integral fusion subcategory and $\mathcal B_U$ the centralizer of $\mathcal E_U$. By \cite[proof of Lemma 3.4(i) and Propositions 3.5--3.6]{LiDim}, the simple labels $Y$ of $\mathcal E_U$ correspond bijectively to the columns in $J(\mathcal B_U)$ by
\[
   Y\longmapsto Z=Y O_U,\qquad
   F(U)|S^U_{U,Z}|^2=(\operatorname{FPdim}_U Y)^2 .
\]
Here $O_U$ gives the positive dimension character. These columns are precisely those for which $F(U)|S^U_{U,Z}|^2$ is rational. Indeed by \eqref{eq:galindex} this says that the column agrees with the positive character on every generator $Y_\gamma$ of $\mathcal B_U$, hence on all summands of their products by the triangle inequality.

\emph{Pass to the orbits for $V$.}
Use $\mathcal J,K,X_i,d$ from \cref{thm:regverlinde}. Call a label neutral if it centralizes $\mathcal J$. Since $\mathcal J\subseteq\mathcal E_U$, all labels of $\mathcal B_U$ are neutral. Their images under induction form a fusion subcategory $\mathcal B$ by \eqref{eq:reginduce}. The same formula gives $f_i=\operatorname{FPdim}_U X_i$ by uniqueness of the positive character. Thus $\operatorname{FPdim}\mathcal B\le\operatorname{FPdim}\mathcal B_U$, which is bounded effectively in terms of $g$ by \cref{lem:smallprimary} since $F(U)=d^2 F(V)$.

The column of $V$ indexed by $j$ uses the orbit of $KX_j$. By the column formula after \eqref{eq:regP},
\[
 j\in J(\mathcal B)\ \Longleftrightarrow\ KX_j\in J(\mathcal B_U),
 \qquad F(V)|S_{0j}|^2=F(U)|S^U_{U,KX_j}|^2 .
\]
Choose $KX_o=O_U$ as in the proof of \cref{thm:onemin}. Then $K^{-1}(Y O_U)=Y X_o$ is neutral exactly when $Y$ is, by multiplicativity of the double braiding with each simple current in $\mathcal J$. The bijection above commutes with tensoring by these currents. Restricting to neutral $Y$ and taking orbits therefore gives a bijection
\begin{equation}\label{eq:weakcolumns}
 \{i\mid f_i^2\in\Z\}\ \xrightarrow{\ M^i\mapsto M^i\boxtimes O\ }\
       J(\mathcal B)=\{j\mid F(V)|S_{0j}|^2\in\Q\}.
\end{equation}
Each product is simple by \eqref{eq:reginduce}, and the corresponding $j$ satisfies $F(V)|S_{0j}|^2=f_i^2$.

\emph{Apply the projection.}
Put $b=\operatorname{FPdim}\mathcal B$. For the matrix $R$ in the proof of \cref{prop:projectrank} with $\mathcal D=\mathcal B$, the vacuum diagonal entry gives
\[
         1=b\sum_{j\in J(\mathcal B)} |S_{0j}|^2=bE/F(V).
\]
Thus $b=D$. By \compref{lem:integralties}{126}{Lemma~II.5.5} only $o$ contributes to the minimum on these columns. This proves \eqref{eq:weakrank} by \cref{prop:projectrank}. Also $Ru=D S e_o$, with $e_o$ the coordinate vector. Since $Ru\ge u$ entrywise, this gives the first inequality of \eqref{eq:weaksize}, hence $E\le D/A^2$.

Finally $D/\sqrt{F(V)}=(Ru)_0=\sum_{X\in\operatorname{Irr}\mathcal B} f_X u_X$ satisfies \eqref{eq:klingvaluation} since the $f_X$ are algebraic integers. Its square is $D/E$. All conjugates of $D/E$ are positive and at most $D/E$ since $E$ is rational and $D$ is a Frobenius--Perron dimension. Taking norms gives $D/E\ge K(n)^{-c_{\rm eff}}$, as required. Now use $F(V)=DE$, \cref{cor:regspectrum} for the alternative bound on $n$, and \compref{thm:regular}{45}{Theorem~I.6.1}. For strongly rational $V$ a bound on $g$ bounds the dimension of the subcategory generated by $O$ by \cref{lem:smallprimary}, so we can bound $c_{\rm eff}-c$ by \compref{eq:minweight}{19}{(I.3.15)} as in the proof of \cref{thm:onemin}. Rational factors cancel in the definition of $g$.
\end{proof}

\subsection{Four simple modules at one central charge}\label{sec:shiftfamily}

Dong and Mason \cite[Theorem 4.2]{DMShift} constructed infinitely many shifted holomorphic VOAs at a fixed central charge, allowing negative weights in the algebra. We keep CFT type by using a discriminant class with just one shortest representative.

\begin{lemma}\label[lemma]{lem:ternaryconstruction}
Let $s\ge9$ be an odd multiple of three. Take $l=3$ for $s\equiv1\bmod4$ and $l=5$ for $s\equiv3\bmod4$. There is a totally isotropic subspace $U$ of dimension $(s-l)/2$ for the dot product on $\mathbb F_3^s$ whose only words of full support are $\pm\mathbf1_s$, where $\mathbf1_s$ has every entry one.
\end{lemma}

\begin{proof}
We recall that nondegenerate symmetric forms over $\mathbb F_3$ are classified by dimension and determinant. Indeed one can diagonalize and replace two entries $-1,-1$ by $1,1$ using the sum and difference of the two basis vectors. In dimension at least three every such form has a nonzero isotropic vector, and a nondegenerate plane represents both nonzero scalars.

For odd $b\ge7$ we construct a space $P\subset\mathbb F_3^b$ of dimension $(b+1)/2$ on which the restricted form has rank four. Its only words with all coordinates nonzero are $\pm\mathbf 1_b$, and the image $v$ of $\mathbf 1_b$ modulo the radical is nonzero. At $b=7$ use the words
\[
        (x_0,x_1,-x_1-x_0,x_2,-x_2-x_0,x_3,-x_3-x_0).
\]
Their squared norm is $x_0^2-\sum_{i=1}^3(x_i-x_0)^2$, and full support requires $x_i=x_0\ne0$ for every $i$.

In the nondegenerate quotient of $P$, choose $u$ with $u^2=1$, $(u,v)=1$ and $u\ne v$. If $v^2=1$, add a nonzero isotropic vector in $v^\perp$ to $v$. If $v^2=-1$, add a vector of norm $-1$ in $v^\perp$ to $-v$. For isotropic $v$, add a suitable multiple of $v$ to a vector pairing to one with $v$. Denote by $\lambda(p)$ the pairing of the class of $p\in P$ with $u$. Replace $P$ by
\[
                \{(p,x,-x-\lambda(p))\mid p\in P,\ x\in\mathbb F_3\}.
\]
For full support one must have $p=\pm\mathbf 1_b$ and then $x=\lambda(p)=\pm1$ with matching sign. The new norm is
\[
                  p^2-\lambda(p)^2-(x-\lambda(p))^2 .
\]
Hence the nondegenerate quotient is $u^\perp$ in the old quotient plus a line of norm $-1$. Since $u^2=1$, the determinant changes sign, and the new all-ones vector has nonzero class since $v-u\ne0$. This proves the induction.

Now take $b=s$. The determinant in rank four is $+1$ for $s\equiv1\bmod4$ and $-1$ for $s\equiv3\bmod4$. The all-ones vector is isotropic since $3\mid s$. Its image therefore belongs to a totally isotropic subspace of dimension two in the first case and one in the second. Indeed splitting off a hyperbolic plane through the given vector leaves a plane of the opposite determinant. Take $U$ to be the inverse image of the indicated subspace. Its dimension is $(s-3)/2$ or $(s-5)/2$, as required.
\end{proof}

\begin{proposition}\label[proposition]{prop:shiftfamily}
Let $b$ be a positive odd integer and $c\ge6$ an integer with $c\equiv-2b\bmod8$, or take $(c,b)=(-2,1)$. Then there is a non-self-contragredient regular VOA of CFT type with
\[
                      r(V)=4,\qquad c(V)=c,\qquad c_{\rm eff}(V)=c+3b .
\]
The simple modules can be labeled by $u\in\Z/4\Z$, with $0$ for the vacuum, so that fusion is addition and $\chi_0=\chi_2$. For each $c=6,10,14,\ldots$ infinitely many such VOAs have identical matrices on the complete one-point functions. For $c=6$ and $b=8j+1$, $j\ge0$, we have $c_{\rm eff}=24j+9$ and
\begin{equation}\label{eq:shiftmatrices}
 S_{uv}=\tfrac12 e^{-2\pi i(u-1)(v-1)/4},\qquad
 T_{uv}=\delta_{uv}e^{2\pi i((u-1)^2-3)/8}.
\end{equation}
\end{proposition}

\begin{proof}
\emph{An odd unimodular lattice.}
It suffices to treat the first allowed charge for each $b$, since tensoring with $V_{E_8}$ increases both charges by eight. For $b=1$ take $M=\Z$ with $w=1$ of norm one and $c=-2$. For odd $b\ge3$ put $s=3b$ and use the following table, where $N=c+3b$ and $l$ is the dimension of the discriminant group of $Q$ over $\mathbb F_3$.
\[
\begin{array}{c|rrrl}
  b\bmod4 & c & N & l & Q\\ \hline
    1&6 &s+6 &5 &\sqrt3\,E_6^*\\
    3&10&s+10&3 &E_6\oplus A_2^2
\end{array}
\]
Use the ternary space $U$ of \cref{lem:ternaryconstruction}. Indeed $s=3b\equiv-b\bmod4$, so the two choices of $l$ agree. It is totally isotropic for the dot product and has odd dimension $(s-l)/2$. Its only words of full support are $\pm\mathbf 1_s$.

Start with the orthogonal sum $R=(\sqrt3\,\Z)^s$ and take the integral overlattice
\[
           R_U=\{x/\sqrt3\mid x\in\Z^s,\ x\bmod 3\in U\}.
\]
On discriminant groups of exponent three we use here the \emph{bilinear} form $3(x,y)\bmod 3$ on representatives in the dual. For $R_U$ this is the dot product on $U^\perp/U$, of dimension $l$ and determinant $(-1)^{\dim U}=-1$ by splitting off hyperbolic planes. For $Q=\sqrt3\,E_6^*$ the discriminant group is $E_6/3E_6^*$ with the root pairing modulo three. The $E_6$ Cartan matrix has determinant three. Deleting the end of a length-two arm gives a $D_5$ minor of determinant four, so the five remaining simple roots give a basis of the quotient and its form has determinant one in $\mathbb F_3$. Also $Q$ is integral since $3E_6^*\subset E_6$, and it is even since $3x^2=(3y)^2\in2\Z$ for $x=\sqrt3\,y$ with $y\in E_6^*$. For the other choice of $Q$ the three diagonal entries are $1,2,2$, using the dual vectors of squared norms $4/3,2/3,2/3$. Again the determinant is one. Hence the two bilinear forms are negatives of each other up to isometry. The inverse image of the graph of an anti-isometry in $R_U^*\oplus Q^*$ gives an integral unimodular lattice $M$ of rank $N$. Indeed its index over $R_U\oplus Q$ is $3^l$ and the latter determinant is $3^{2l}$. It is odd since $R$ contains vectors of norm three.

\emph{A unique shortest representative.}
The vector
\[
              w=(\mathbf 1_s/\sqrt3,0)\in R_U\oplus Q
\]
is characteristic in $M$, that is, $(w,x)\equiv x^2\bmod 2$ for all $x\in M$, where $x^2=(x,x)$. This holds on $R\oplus Q$ since $Q$ is even. It extends to $M$ since the index is odd. Every characteristic vector of $M$ has first $s$ coordinates odd multiples of $1/\sqrt3$, by pairing with the displayed generators of $R$. Thus its squared norm is at least $s/3$. Equality requires that the last component vanish and that the first $s$ signs give a word of $U$ by the graph construction. The only possibilities are $\pm w$.

This conclusion holds also for the indicated $M,w$ at $b=1$, with $N=1$. Let $L=\{x\in M\mid x^2\in2\Z\}$ and $\xi=w/2$. Then $\det L=4$ and $\xi\in L^*$. Since $w^2=b$ is odd, $2\xi\notin L$ and $4\xi\in L$. Thus $\xi+L$ generates $L^*/L$. Each $w+2x$ for $x\in L$ is characteristic. The vector $-w$ is excluded from $w+2L$ since $w\notin L$. Consequently $\xi$ is the unique shortest vector of $\xi+L$. In particular,
\[
                  x^2/2-(\xi,x)>0\qquad(0\ne x\in L).
\]

\emph{The shift.}
Take $V$ to be the lattice VOA $V_L$ with conformal vector $\omega_L+T\xi$, identifying $\xi$ with the corresponding Heisenberg state. The last strict inequality gives CFT type, since the left side is the integral weight of the momentum ground state and oscillators add nonnegative integers. Regularity and the parametrization of simple modules by $L^*/L$ follow from \cite[Theorems 3.1 and 4.1]{DMShift}. The fusion rule for the unshifted lattice VOA is addition in this group \cite[Example 2.4]{MR}. The fields on the same weak modules satisfy the same intertwining operator identities after the shift, since the products and translation are unchanged.

The central charge is $N-12\xi^2=N-3b=c$. Completing the square in $p^2/2-(\xi,p)$ for $p\in L^*$ shows that the least weight over all modules is $-\xi^2/2$, attained at $p=\xi$. Thus $c_{\rm eff}=N$, distinguishing the examples. The new $L(1)$ takes $\xi$ to $-2\xi^2\vac\ne0$, excluding self-contragredience by invariance.

The same completion of the square gives the character on the module of momenta $u\xi+L$ as
\[
      \chi_u(\tau)=\frac{\Theta_{(u-1)\xi+L}(\tau)}{\eta(\tau)^N},
      \qquad \Theta_{y+L}(\tau)=\sum_{p\in y+L}q^{p^2/2}.
\]
Here $\xi^2=b/4$. Thus $T_{uu}=\exp(2\pi i((u-1)^2 b/8-N/24))$ and $\chi_0=\chi_2$ by negation. If we have tensored with copies of $V_{E_8}$, increase $N$ accordingly and include these lattice factors in $L$.

To identify $S$ on the complete traces, use \compref{eq:correction}{46}{(I.6.1)} with $a=-\xi$. Thus $\sigma=1$, $U$ is the unshifted lattice VOA and $K$ translates the momentum by $-\xi$, as follows from the zero modes of the Heisenberg states under $\Delta(-\xi,z)$. For $U$ consider
\[
      \frac1{\eta(\tau)^N}\sum_{p\in u\xi+L}
                 e^{2\pi i z(\xi,p)}q^{p^2/2}.
\]
Poisson summation at $(z/\tau,-1/\tau)$ gives the Fourier matrix with $(u,v)$-entry $\tfrac12 e^{-2\pi i b u v/4}$ and the common factor $e^{\pi i z^2\xi^2/\tau}$. Evaluation and differentiation in $z$ at zero therefore give the required laws in bracket weights zero and one, for $\vac$ and $\xi$. These insertions suffice to determine the entire matrix. For $U$ the three different theta series are independent by their distinct exponents modulo $\Z$. Thus the vacuum columns, as $\tau$ varies, span the hyperplane of vectors with entries $1$ and $3$ equal. The normalized derivatives $(2\pi i)^{-1}\partial_z$ at $z=0$ vanish at labels $0,2$ and are opposite at $1,3$. The entry at $1$ is nonzero since its first coefficient is $(\xi,\xi)=b/4$ by uniqueness of the shortest representative of $\xi+L$. This gives the missing direction.

Apply the permutation $u\mapsto u-1$ in \eqref{eq:regP}. In the shifted grading the corresponding bracket weight-one insertion is $\xi-\xi^2\vac$, and it separates labels $0$ and $2$ even though their characters agree. With $c$ fixed, increasing $b$ by eight increases $N$ by $24$, so preserves both matrices. The resulting VOAs are pairwise nonisomorphic by their effective central charges. For $c=6$ and $b=8j+1$ we obtain \eqref{eq:shiftmatrices}.
\end{proof}

\section{Bounds from categorical dimensions}\label{sec:fprank}

\subsection{Counting simple modules of bounded dimension}\label{sec:smalllabels}

We give a finiteness criterion allowing arbitrary ties at the minimum. Here the dimension of a simple object means its Frobenius--Perron dimension. For a fusion category $\mathcal C$ write $r(\mathcal C)$ for its rank and put
\[
       s_L(\mathcal C)=\#\{X\in\operatorname{Irr}\mathcal C
                              \mid \operatorname{FPdim}X\le L\},
       \qquad s_L(V)=s_L(\operatorname{Rep}(V)).
\]

\begin{theorem}\label{thm:smalllabels}
Let $V$ range over regular VOAs of CFT type with $c_{\rm eff}\le C$ and at most $b$ distinct lowest weights modulo $\Z$. Put $\phi=(1+\sqrt5)/2$. For every $L\ge1$,
\begin{equation}\label{eq:fewdims}
       s_L(V)\le K_{C,b,L}\,(1+\log r(V))^{\lfloor\log_\phi L\rfloor}.
\end{equation}
In particular the number of simple currents is bounded independently of the rank. For fixed $L\ge1$ and $\delta,\epsilon>0$, only finitely many isomorphism classes satisfy $s_L(V)\ge\delta r(V)^\epsilon$. This includes any fixed positive fraction of the labels. The constant in \eqref{eq:fewdims}, and under this lower bound an upper bound on the rank, are computable for rational inputs.
\end{theorem}

After reduction to a strongly rational VOA we pass to a conformal extension of bounded index. A maximal symmetric subcategory there has at most four simple objects. Its centralizer splits into factors over this symmetric subcategory. In each factor a simple outside the common subcategory generates the whole factor together with it. Thus \cref{cor:locdims} bounds the size of each factor that can contribute a simple of small dimension. We count the positions that can occur in such a simple. To keep the exponent in \eqref{eq:fewdims} when returning to the original VOA, we compare pairs of labels.

\begin{lemma}\label[lemma]{lem:boundedlength}
Let $V$ be regular of CFT type with $c_{\rm eff}(V)\le C$ and at most $b$ distinct lowest weights modulo $\Z$. The length over $V$ of any simple conformal extension $B$ of CFT type is at most
\begin{equation}\label{eq:boundedlength}
            \exp\left(\pi C/6+2\pi J(b^3,C/24)\right).
\end{equation}
Here $J$ is as in \compref{lem:twistlevel}{21}{Lemma~I.3.5}.
\end{lemma}

\begin{proof}
By \cref{prop:interregular}, $B$ is regular with $c_{\rm eff}(B)=c_{\rm eff}(V)$. The bound \eqref{eq:regchibound} gives $\chi_B(i)\le e^{\pi C/6}$. Each simple $V$-character contributes at least $\exp(-2\pi J(b^3,C/24))$ at $i$ by its first term and \compref{lem:twistlevel}{21}{Lemma~I.3.5} and \cref{cor:regspectrum}. This gives the assertion.
\end{proof}

\begin{proof}[Proof of \cref{thm:smalllabels}]
\emph{Reduction to a strongly rational VOA.}
Use $U$ in \compref{eq:correction}{46}{(I.6.1)}, with $d=\ord\sigma$. We have $c_{\rm eff}(U)=c_{\rm eff}(V)$ and, as in the proof of \cref{prop:weakreg},
\[
         s_L(U)=d^2s_L(V),\qquad r(U)=d^2r(V).
\]
We may take $b$ integral by rounding down. To count the distinct twists of $U$, let $\Xi=\{e^{2\pi i h_i}\}$ for the simple $V$-modules, so $|\Xi|\le b$. Call a simple $U$-module $X$ local if it occurs in a restriction from $V$. For the simple current $K$ of \cref{thm:regverlinde}, comparison with the vacuum row in \eqref{eq:regP} for translation gives
\[
                   \theta_{KX}/\theta_K\in\Xi
                         \qquad(X\text{ local}).
\]
For $d=1$ this accounts for every label. For $d=2$, taking $X=J$ gives $\theta_{KJ}=\theta_K$ since $J$ occurs in the vacuum. Thus $\mu_K=-1$ since $\theta_J=-1$. By \compref{prop:regreduction}{46}{Proposition~I.6.2} multiplication by $K$ exchanges the local and nonlocal labels.

For local $X$ the label $K^{-2}X$ is local as well. The double braidings with $K$ and $K^{-1}$ are inverse scalars. Balancing and $\theta_{K^{-1}}=\theta_K$ therefore give
\[
       \theta_X^2=\frac{\theta_{KX}}{\theta_K}
                         \frac{\theta_{K^{-1}X}}{\theta_K}\in\Xi\Xi .
\]
There are at most $b(b+1)/2$ unordered products and at most two square roots of each. Thus $b_0=b+b(b+1)$ bounds the number of twists of $U$. If $n$ clears the denominators of the $h_i$, all local twists have order dividing $2n$. In particular $K^2$ is local and $\theta_{K^2}=\theta_K^4$, so $\theta_K^{8n}=1$. The remaining twists lie in $\theta_K\Xi$, hence also have order dividing $8n$. For the rest of the counting argument we write $V$ for this strongly rational $U$, with at most $b_0$ twists. We return to the original rank and count at the end.

\emph{Removing Tannakian subcategories with trivial twist.}
If the module category contains a nontrivial Tannakian subcategory $\operatorname{Rep}(G)$ with trivial twist, extend by the algebra of functions on $G$ with left translation. It is connected \'etale \cite[Example 3.3(i)]{DMNO} and simple, since its ideals correspond to invariant subsets. The extension is of CFT type by \compref{thm:unitary}{129}{Theorem~II.5.8} applied inside $\operatorname{Rep}(G)$, since no nonunit label there has weight zero or negative weight. It is a simple strongly rational VOA by \cite[Theorem 3.2]{HKL} and \cite[Theorem 4.10]{CMSY}. Its effective central charge is unchanged, and restriction shows that the set of lowest weights modulo $\Z$ can only decrease.

Let $M$ be an integer upper bound in \eqref{eq:boundedlength} with $b_0$ in place of $b$. At each step put $k_G=\sum_{X\ne\mathbf1}\dim X$ over the nontrivial irreducibles of $G$. The regular representation shows that the length over the initial VOA increases by at least $k_G$. Thus the process stops and $\sum_G k_G\le M-1$, counting steps with multiplicity. Moreover $|G|\le 2^{k_G}$. Indeed if there is just one nontrivial irreducible, its dimension $d$ satisfies $d^2=1+md$ by taking its product with its dual, so $d=1$. Otherwise
\[
     |G|=1+\sum_{X\ne\mathbf1}(\dim X)^2
          \le 2+(k_G-1)^2\le 2^{k_G}.
\]
The first inequality concentrates the sum in two parts $1,k_G-1$, and the second follows by induction for $k_G\ge2$.

Write $W$ for the last extension, $A$ for its algebra in $\mathcal C=\operatorname{Rep}(V)$ and $a=\operatorname{FPdim}_{\mathcal C}A$. By \cref{thm:index} the ratios of the global Frobenius--Perron dimensions telescope. Each step has index $|G|$, so $a=\prod_G |G|\le 2^{M-1}$.

Write $[Z:X]$ for the multiplicity of a simple $X$ in $Z$ and $f_X$ for its Frobenius--Perron dimension in the category in question. Put $\mathcal B=\operatorname{Rep}(W)$ and $\mathcal M=\mathcal C_A$ for the fusion category of all right $A$-modules. Then $\mathcal B$ is the category of local modules and
\[
        \operatorname{FPdim}\mathcal M=a\operatorname{FPdim}\mathcal B,
        \qquad r(\mathcal B)\le a r(\mathcal C),
        \qquad s_L(\mathcal C)\le a L\,s_L(\mathcal M).
\]
Indeed $A$ is connected \'etale by \cref{prop:interregular} and its proof. For the dimension formula use \cite[Section 3.3, Lemma 3.11 and Corollary 3.32]{DMNO}. A simple of $\mathcal M$ occurs in a free module $X\boxtimes A$ on a simple $X\in\mathcal C$, by adjunction. The endomorphism space of this free module has dimension $[X\boxtimes A:X]\le a$ by rigidity and $[X^\vee\boxtimes X:Y]=[X\boxtimes Y:X]\le f_Y$ for each simple $Y$. Thus each free module on a simple has length at most $a$. Since $\mathcal B$ is a full fusion subcategory of $\mathcal M$, this proves the rank bound. The free functor is tensor, so for $f_X\le L$ any simple summand has dimension at most $L$ in $\mathcal M$. Each such summand determines at most $aL$ choices of $X$, since its underlying object contains $X$ and has dimension at most $aL$ in $\mathcal C$.

\emph{The common symmetric subcategory.}
Choose a maximal symmetric subcategory $\mathcal S\subseteq\mathcal B$. By Deligne's theorem \cite[Theorem 2.43]{DGNO} it is $\operatorname{Rep}(H,z)$, with braiding given by the parity of a central involution $z$, possibly trivial. The twist on a symmetric category is a tensor automorphism of the identity, so it is given by another central element $t$ of $H$, with $t^2=1$ by duality. The subcategory $\operatorname{Rep}(H/\langle z,t\rangle)$ is Tannakian with trivial twist. Hence $H=\langle z,t\rangle$ and $\mathcal S$ is pointed of order $h\le4$.

Put $\mathcal A=\mathcal S'$ in $\mathcal B$. The simples of $\mathcal S$ act freely by tensor product on the simple labels of $\mathcal A$. Indeed if $gX\simeq X$, then $\theta_g=1$ by balancing and its categorical dimension is one by multiplicativity. With trivial twist on $g$ the latter dimension is its parity sign in $\operatorname{Rep}(H,z)$ \cite[discussion following Corollary 2.46]{DGNO}. Thus both $z,t$ act trivially and $g=1$.

\emph{Decomposition over $\mathcal S$.}
Every fusion subcategory $\mathcal D$ between $\mathcal S$ and $\mathcal A$ has symmetric center $\mathcal S$ by maximality. If $\mathcal D\ne\mathcal S$, take a minimal $\mathcal D_1$ strictly containing $\mathcal S$ in $\mathcal D$, and let $\mathcal D_2$ be its centralizer in $\mathcal D$. Then
\[
       \mathcal D_1\cap\mathcal D_2=\mathcal S,\qquad
       \mathcal D_1\vee\mathcal D_2=\mathcal D
\]
by \cite[Theorem 3.14 and Lemma 3.38]{DGNO}. For simples $X,Y$ from the two factors, $X\boxtimes Y$ is simple. Its endomorphism space has dimension given by the common summands of $X^\vee\boxtimes X$ and $Y\boxtimes Y^\vee$ with multiplicities. These must lie in $\mathcal S$ and hence only the unit contributes, by freeness. The same calculation shows that two pairs give isomorphic products exactly when they differ by $(X,Y)\mapsto(gX,g^{-1}Y)$ for $g$ in $\mathcal S$. Every simple occurs since the two factors generate and centralize each other.

Starting with $\mathcal D=\mathcal A$ and iterating on the second factor now identifies the $\mathcal S$-orbits of simple labels of $\mathcal A$ with tuples of $\mathcal S$-orbits in factors $\mathcal A_1,\ldots,\mathcal A_p$ minimal above $\mathcal S$. Dimensions multiply. Each factor gives at least two choices, so $2^p\le r(\mathcal A)/h$. For a simple $X$ of $\mathcal A$ call the positions at which the corresponding simple is noninvertible its support. The braiding lets us compute tensor products one factor at a time. In particular multiplying at a position by an invertible preserves noninvertibility there.

\emph{Factors with extra invertibles.}
Fewer than $b_0$ factors contain an invertible outside $\mathcal S$. Otherwise choose one such $g_i$ from each of $b_0$ distinct factors. They centralize each other, so the successive products
\[
             \mathbf1,\quad g_1,\quad g_1g_2,\quad\ldots,\quad
                          g_1\cdots g_{b_0}
\]
have twists given by the corresponding products of twists. Two twists coincide since $\mathcal B$ still has at most $b_0$. The intervening product $g$ has twist one and lies outside $\mathcal S$ by the tuple description. Yet $g$ centralizes $\mathcal S$ and itself, since its self-monodromy is $\theta_g^2=1$. This contradicts maximality of $\mathcal S$.

In every other factor each noninvertible has dimension at least $\phi$. Indeed take one of minimum dimension $x>1$. Its product with its dual has no invertible summand except the unit, by freeness, so $x^2\ge1+x$.

There is a computable bound on the number of choices of dimension at most $L^2$ at any one position. If there is a simple of dimension at most $L^2$ outside $\mathcal S$, it generates the factor together with $\mathcal S$. Its own generated subcategory has bounded dimension by the proof of \cref{cor:locdims} for $W$. Adjoining $\mathcal S$ multiplies this dimension by at most four by \cite[Lemma 3.38]{DGNO}.

\emph{Returning to all modules.}
We have $\operatorname{FPdim}\mathcal B=h\operatorname{FPdim}\mathcal A$ by \cite[Theorem 3.14]{DGNO}. Partition the simples of $\mathcal M$ by the relation that $Z$ is a summand of $X\boxtimes Y$ for some $X\in\mathcal A$, writing $Y\sim Z$. This is an equivalence relation by rigidity. Each class contributes at least $\operatorname{FPdim}\mathcal A$ to $\operatorname{FPdim}\mathcal M$. Indeed, for any $Y$ in the class, rigidity gives
\[
 f_Y\operatorname{FPdim}\mathcal A
    =\sum_{Z\sim Y} f_Z
        \sum_{X\in\operatorname{Irr}\mathcal A}
          f_X[Z\boxtimes Y^\vee:X]
    \le f_Y\sum_{Z\sim Y}f_Z^2 .
\]
For the equality decompose $X\boxtimes Y$ and sum its dimension against $f_X$. For the inequality keep in $Z\boxtimes Y^\vee$ only summands belonging to $\mathcal A$. Dividing by $f_Y$ and summing over classes gives at most $ah$ classes.

In one class containing labels of dimension at most $L$, fix such a label $Y$. For each such $Z$ in the class choose a simple $X_Z\in\mathcal A$ with $Z\subseteq X_Z\boxtimes Y$. Then $X_Z\subseteq Z\boxtimes Y^\vee$, so $f_{X_Z}\le L^2$. A fixed $X_Z$ accounts for at most $L^3$ labels $Z$, since $\operatorname{FPdim}(X_Z\boxtimes Y)\le L^3$ and each simple has dimension at least one. Delete from the set of positions those factors having extra invertibles and the supports of all simple $\mathcal A$-summands of $Y\boxtimes Y^\vee$. Only a bounded number of positions are deleted, since there are at most $L^2$ such summands, each of dimension at most $L^2$, and a noninvertible has dimension at least $\sqrt2$. Write $I_Z$ for the remaining support of $X_Z$.

For any $Z,Z'$ under consideration,
\begin{equation}\label{eq:supportdiff}
               |I_Z\mathbin{\triangle} I_{Z'}|\le\log_\phi L^2 .
\end{equation}
Indeed take a simple summand in $\mathcal A$ of $Z\boxtimes (Z')^\vee$, which exists by equivalence. It occurs in
\[
           X_Z\boxtimes Q\boxtimes X_{Z'}^\vee
\]
for some simple summand $Q$ of $Y\boxtimes Y^\vee$. Necessarily $Q\in\mathcal A$ by rigidity. At every position of the symmetric difference, exactly one of the three entries is noninvertible. Thus the chosen summand has dimension at least $\phi^{|I_Z\mathbin{\triangle} I_{Z'}|}$ and at most $L^2$, proving \eqref{eq:supportdiff}.

Choose $I_Z$ of largest size. Its size is bounded since $f_{X_Z}\le L^2$. The choice of $Z$ saves a factor of two in the exponent, since
\[
         2|I_{Z'}\setminus I_Z|\le |I_Z\mathbin{\triangle}I_{Z'}|
                                  \le 2\log_\phi L .
\]
Thus we have at most
\[
        \sum_{j=0}^{\lfloor\log_\phi L\rfloor}\binom pj
\]
choices for these additional positions. Outside the union of the deleted, fixed and additional positions only the unit orbit is possible. On that union there are boundedly many choices per position, as shown above, and the orbit determines the simple up to $h$ choices. This proves \eqref{eq:fewdims} since $p\le\log_2(a r(V))$. Restoring the original notation, the logarithm is $\log_2(a r(U))\le\log_2(4a r(V))$, and $s_L(V)=s_L(U)/d^2$. This changes only the computable constant. Finally $\delta r^\epsilon\le K_{C,b,L}(1+\log r)^{\lfloor\log_\phi L\rfloor}$ bounds $r$ effectively, by monotonicity of the ratio for large $r$. Apply \compref{thm:regular}{45}{Theorem~I.6.1}.
\end{proof}

\begin{corollary}\label[corollary]{cor:boundedext}
Upper bounds on $c_{\rm eff}(V)$ and the number of distinct lowest weights modulo $\Z$ of a regular VOA $V$ of CFT type give a uniform bound on the number of conjugacy classes of conformal vectors of CFT type on its underlying vertex algebra. In every simple conformal extension $B$ of CFT type, if $M$ bounds \eqref{eq:boundedlength}, the pointwise stabilizer of $V$ in $\Aut(B)$ has order at most $1+(M-1)^2$, and there are at most $B_{\rm int}(\lfloor M-1\rfloor)$ intermediate subalgebras, with $B_{\rm int}$ as in \eqref{eq:intercount}. The bounds are computable for rational inputs.
\end{corollary}

\begin{proof}
Use \cref{thm:conformal,thm:smalllabels} with $L=1$. For the extension use \cref{thm:index,thm:intermediates} and $\sum_{i\ne0}m_i\le M-1$ in \eqref{eq:multSpaces}. It suffices to check $B_{\rm int}(a)B_{\rm int}(c)\le B_{\rm int}(a+c)$ for nonnegative integers $a,c$. Group terms on the left by $p=i+j$, where $0\le i\le a$ and $0\le j\le c$. If there are $k$ decompositions, each satisfies
\[
  p(a+c-p)-i(a-i)-j(c-j)=i(c-j)+j(a-i)\ge k-1.
\]
Indeed $i$ can decrease in at most $\min(i,c-j)$ ways and increase in at most $\min(j,a-i)$ ways. Since $k\le3^{k-1}$, the terms for $p$ sum to at most $3^{p(a+c-p)}$.
\end{proof}

\section{Complete reducibility for arbitrary twists}\label{sec:twregular}

In this section $\sigma$ denotes the semisimple part of the automorphism being considered. For a weak $g$-twisted module, in the convention of \cite[Definitions 4.1 and 5.1]{BakTw}, write
\[
 g=\sigma e^{-2\pi i\mathcal N},\qquad
 V^\alpha=\ker(\sigma-e^{-2\pi i\alpha}),\quad 0\le\Re\alpha<1 .
\]
Here $\mathcal N$ is a locally nilpotent derivation commuting with $\sigma$. If $a\in V^\alpha$ is homogeneous, we set
\[
 Y^g(a,z)=\sum_{p\in\alpha+\Z}
     (e^{-(\log z)\mathcal N}a)_p z^{-p-1}
\]
and $d(a,p)=\wt a-p-1$. The modes here are the logarithm-free coefficients. In particular $[L(0),a_p]=d(a,p)a_p-(\mathcal N a)_p$. We use the weak twisted-module identities and the spanning estimates of \compref{sec:gaps}{36}{Section~I.5.1}. For regular VOAs we will prove complete reducibility and count the simple summands up to isomorphism.

\begin{lemma}\label[lemma]{lem:twsemisimple}
Let $V$ be a simple $C_2$-cofinite VOA of CFT type and $M$ a simple weak $g$-twisted module for any automorphism $g=\sigma e^{-2\pi i\mathcal N}$. Then $L(0)$ is diagonalizable on $M$ if and only if $g$ is semisimple on $V$.
\end{lemma}
\begin{proof}
By \compref{thm:twbottom}{38}{Theorem~I.5.4} there is an eigenvector, which generates $M$. For a homogeneous $\sigma$-eigenvector $a$ and $L(0)v=\lambda v$ the commutator in \compref{sec:gaps}{36}{Section~I.5.1} gives
\[
 (L(0)-\lambda-d(a,p))^j a_pv=(-1)^j(\mathcal N^j a)_p v.
\]
If $\mathcal N=0$, the eigenvectors span a submodule. Conversely, if $L(0)$ is diagonalizable then the left side vanishes for $j=1$ since it vanishes for large $j$. Thus every field of an element of $\mathcal N V$ is zero, including its logarithmic coefficients. The kernel of the twisted field map is an ideal by the product identity and does not contain the vacuum. Simplicity gives $\mathcal N=0$.
\end{proof}

\begin{theorem}\label{thm:twregular}
Let $V$ be a regular VOA of CFT type and $g$ any automorphism. Every weak $g$-twisted module is a direct sum of simple weak $g$-twisted modules. The number of isomorphism classes of simple weak $g$-twisted modules is
\[
       |\mathcal S_g|=\#\{[M]\in\operatorname{Irr}(V):M\circ g\simeq M\}.
\]
Here $\mathcal S_g$ denotes the set of these twisted isomorphism classes. It is nonempty since $V\circ g\simeq V$. Every simple weak $g$-twisted module is a grading-restricted generalized module. On each such module $L(0)$ acts semisimply if and only if $g$ is semisimple on $V$. We use $Y_{M\circ g}(a,z)=Y_M(ga,z)$.
\end{theorem}

We give the change of fields used in the proof. This is Li's construction \cite[Proposition 3.19]{LiPseudo}. Compare Huang and Sadowski \cite[Theorems 4.1 and 4.8]{HuSad} for generalized twisted modules, with the inverse convention for monodromy. For weak modules we do not require $L(1)t=0$.

\begin{lemma}\label[lemma]{lem:weakdelta}
Let $V$ be of CFT type, $\tau\in\Aut(V)$ and $t\in V_1$ with $\tau t=t$. An equivalence from weak $\tau$-twisted modules to weak $\tau e^{2\pi i t_0}$-twisted modules is given by
\[
     \widetilde Y(a,z)=Y^\tau(\Delta(t,z)a,z),\qquad
     \Delta(t,z)=z^{t_0}\exp\left(\sum_{j\ge1}
                             \frac{(-1)^{j-1}}{j}t_j z^{-j}\right).
\]
\end{lemma}

\begin{proof}
The $t_j$ for $j\ge0$ commute since $t_0t=0$, $t_1t\in\C\vac$ and $t_jt=0$ for $j>1$. The positive modes lower weights and $t_0$ is locally finite. Thus $\Delta(t,z)a$ is a finite sum of complex powers times polynomials in $\log z$ with state coefficients. For $A(z)=(\log z)t_0+\sum_{j\ge1}(-1)^{j-1}t_j z^{-j}/j$, the mode commutator gives $[A(z),Y(a,x)]=Y(A(z+x)a,x)$ by Taylor expansion of $\log(z+x)$. Exponentiation gives
\begin{equation}\label{eq:weakdelta}
 \Delta(t,z)Y(a,x)b=Y(\Delta(t,z+x)a,x)\Delta(t,z)b .
\end{equation}
One can first exponentiate with a formal scalar parameter and then set it to one coefficientwise, since only finitely many weights occur at each power of $x$ and the matrix exponentials are entire.

The new fields preserve the vacuum and are local by finiteness. One circuit in $z$ adds the factor $e^{2\pi i t_0}$, giving the asserted equivariance. For the product identity, multiplying two local fields by scalars $f(z),l(z)$ replaces their $n$-th product by
\[
       \sum_{j\ge0}\frac{(\partial_z^j f)(z)}{j!}l(z)
                    \big(Y^\tau(a,z)_{(n+j)}Y^\tau(b,z)\big)
\]
by the Leibniz rule in \cite[(3.2)]{BakTw}, differentiating also $\log z$. Thus the new $n$-th product is obtained by applying $Y^\tau(\,\cdot\,,z)$ to the coefficient of $x^{-n-1}$ on the right of \eqref{eq:weakdelta}. The left side gives $\widetilde Y(a_n b,z)$, as required. Maps are unchanged and $-t$ gives the inverse.
\end{proof}

\begin{proof}[Proof of \cref{thm:twregular}]
First take a finite-order automorphism $\gamma$. The fixed-point algebra $V^{\langle\gamma\rangle}$ is regular by \cite[Theorem 1.1]{SY}. Restrict a weak $\gamma$-twisted module to it and take a simple summand $P$ and a nonzero weight vector $v\in P$ of weight $\lambda$. By the single-mode reduction \compref{eq:singlemode}{36}{(I.5.2)} the twisted submodule $U$ generated by $v$ is spanned by single modes on $v$. Thus the sum of its weight spaces in $\lambda+\Z$ is precisely $P$, since the modes returning to this coset are the invariant ones.

We show that every nonzero submodule of $U$ meets $P$. First, for any nonzero state $a\in V$ and nonzero vector $w\in U$ we have $Y^\gamma(a,z)w\ne0$. Otherwise locality gives
\[
          (z-x)^k Y^\gamma(a,z)Y^\gamma(b,x)w=0
\]
for each $b$ and some $k$. Cancel the factor by expanding first in $x/z$. Thus $Y^\gamma(a,z)$ kills the submodule generated by $w$. The kernel of the field map on this nonzero submodule is an ideal of $V$, a contradiction.

Take a nonzero weight vector $w$ of weight $\mu$ in the submodule. Put $\eta=\mu-\lambda+\Z$, of finite order $d$ in $\Q/\Z$. By the single-mode spanning of $U$ some homogeneous eigenstate $a$ has mode degrees in $\eta$. Apply modes of this same $a$ successively to $w$, choosing a nonzero output each time as just proved. After $d-1$ steps the weight is in $\lambda+\Z$, so the resulting nonzero vector lies in $P$. This includes $d=1$.

Since $P$ is simple and contains the generator, $U$ is simple. Such submodules span the original module since the fixed-point summands do. A sum of simple submodules is semisimple. By \compref{thm:twbottom}{38}{Theorem~I.5.4} and \cref{lem:twsemisimple} the simples are ordinary for this finite-order twist, so $V$ is $\gamma$-rational. The count follows from \cite[Theorem 10.2]{DLM}.

For general $g$, the eigenvalues of $\sigma$ generate a finitely generated subgroup $\Gamma$ of $\C^\times$, since $V$ has a finite homogeneous set of $\sigma$-eigenvectors strongly generating it. Split off the torsion and choose logarithms on a free basis, writing
\[
     \xi=\zeta(\xi)e^{2\pi i l(\xi)}\qquad(\xi\in\Gamma)
\]
with $\zeta$ a character of finite order and $l:\Gamma\to\C$ additive. On the $\xi$-eigenspace let $\gamma$ act by $\zeta(\xi)$ and $A$ by $l(\xi)$. Multiplicativity of eigenvalues makes $\gamma$ a finite-order automorphism and $A$ a derivation. By \cite[Theorem 1.1(1)]{Han}, $A-\mathcal N=t_0$ for a unique $t\in V_1$. Since $\gamma$ commutes with both derivations, $(\gamma t)_0=t_0$. Thus $\gamma t=t$ by uniqueness, and $g=\gamma e^{2\pi i t_0}$. Apply \cref{lem:weakdelta}. The exponential factor fixes every class of ordinary $V$-modules since it is implemented by $e^{2\pi i t_0}$ on their finite-dimensional weight spaces. This proves the count, with the vacuum module among the fixed classes. The last assertions follow from \compref{thm:twbottom}{38}{Theorem~I.5.4} and \cref{lem:twsemisimple}.
\end{proof}

\subsection{The minimum weight in finite twisted sectors}\label{sec:twistedmin}

For a strongly rational holomorphic VOA, M\"oller \cite[Theorem 1.4]{MoPos} proved nonnegativity of the lowest weight in a nonidentity finite twisted sector, with a one-dimensional lowest space in case of equality. Dong, Sun and Wang \cite[Corollary 5.5]{DSW} proved the strict inequality conjectured in \cite[Conjecture 1.1]{MoPos} by applying positivity for simple currents to cyclic fixed points. We allow several untwisted modules and compare with the least of their lowest weights, which can be negative. We keep the CFT type assumption throughout, as distinct from the setting of \cite[Conjecture 2.2]{MoPos}.

\begin{theorem}\label{thm:twistedmin}
Let $W$ be a regular VOA of CFT type, $G$ a finite group of automorphisms, and $h$ the minimum of the lowest weights of the simple untwisted $W$-modules. For a weight $u$ absent from a module we take its weight space at $u$ to be zero. For $g\in G$ write $\mathcal S_g$ for the simple $g$-twisted modules up to isomorphism and set
\[
                         s(g)=\sum_{M\in\mathcal S_g}(\dim M_h)^2 .
\]
Every weight of every $M\in\mathcal S_g$ is at least $h$. The class function $s$ is strictly positive definite, that is, $(s(a^{-1}b))_{a,b\in G}$ is positive definite. In particular
\begin{equation}\label{eq:twistedmin}
                   s(g)<s(1)\qquad (g\ne1).
\end{equation}
The same positive definiteness and strict inequality hold with $s$ replaced by
\[
         s_{x,y}(g)=\sum_{M\in\mathcal S_g} t_x(M)t_y(M),
    \qquad
    t_x(M)=
    \begin{cases}
       \tr_M e^{-2\pi x(L(0)-c(W)/24)} & (0<x<\infty),\\
       \dim M_h & (x=\infty),
    \end{cases}
\]
for arbitrary $x,y\in(0,\infty]$.
\end{theorem}

\begin{corollary}\label[corollary]{cor:posorb}
Let $W$ be a regular VOA of CFT type with a unique simple module $M$ attaining the minimum $h$. Assume $\dim M_h=1$. For every nonidentity finite-order automorphism all simple twisted modules have lowest weights strictly greater than $h$. For every finite $G\le\Aut(W)$ the fixed-point algebra also has a unique minimizing simple module with a line at the same minimum. In particular a strongly rational $W$ is positive if and only if $W^G$ is positive.
\end{corollary}

We give a fusion ring argument. In a complexified fusion ring use the involution $*$ given by duality and conjugation of coefficients. Write $\tau$ for the coefficient of the unit. In the regular representation with orthonormal simple classes, $*$ acts by taking adjoints and $\tau$ is a faithful trace since $\tau(XX^*)$ is the sum of the squared absolute values of the coefficients of $X$. Write $X>0$ for positive definite left multiplication. A unital homomorphism respecting $*$ preserves this property. Indeed a positive definite matrix in the ring has a positive square root and inverse in the ring by polynomial interpolation.

\begin{lemma}\label[lemma]{lem:gradepositive}
In a fusion ring graded by a finite group $G$ let $X=\sum_g X_g$, $Y=\sum_g Y_g$ be the decompositions by degree. Suppose that for some $Z$ in the neutral component, invertible in the complexified fusion ring,
\[
                         XZ^*>0,\qquad YZ^{-1}>0 .
\]
Then $s(g)=\tau(X_gY_g^*)$ is strictly positive definite.
\end{lemma}

\begin{proof}
Put $A=XZ^*$ and $B=YZ^{-1}$. Since $B=B^*$, we have $Z^*B=Y^*$. Thus
\[
                   s(g)=\tau(X_gY^*)=\tau(A_g B).
\]
The map $R\mapsto (R_{a^{-1}b})_{a,b\in G}$ is a unital $*$-homomorphism into matrices over the fusion ring. Indeed the paths $a,b,c$ in a matrix product run through the factorizations $a^{-1}c=(a^{-1}b)(b^{-1}c)$. Hence $(A_{a^{-1}b})$ is positive definite. For any nonzero complex vector $v$ so is its compression $C=\sum_{a,b}\overline v_a v_b A_{a^{-1}b}$. The required quadratic form is
\[
          \sum_{a,b}\overline v_a v_b\,s(a^{-1}b)
                         =\tau(B^{1/2}CB^{1/2})>0 .\qedhere
\]
\end{proof}

\begin{proof}[Proof of \cref{thm:twistedmin}]
Put $U=W^G$. It is regular by \cite[Theorem 1.1]{SY}. As a $U$-module $W$ is a finite sum of simples, since each multiplicity is bounded by the dimension in the corresponding lowest weight. Thus $c_{\rm eff}(U)=c_{\rm eff}(W)$ by \compref{eq:effgrowth}{47}{(I.6.3)}. The conformal vector is common, so $h_{\min}(U)=h$. Restriction to $U$ proves the assertion about all twisted weights.

\emph{Induction and the positive column.}
Let $\mathcal C=\operatorname{Rep}(U)$ and let $\mathcal D$ be the category of modules over the algebra object $W$ in $\mathcal C$. This is a fusion category. The algebra is connected \'etale by \cref{lem:separable}, and one can use \cite[Section 3.3]{DMNO}. By \cite[Theorems 4.14, 4.15 and 4.17]{McCross} it is graded by $G$ with simple classes in degree $g$ given by $\mathcal S_{g^{-1}}$, and induction identifies $\mathcal C$ with its equivariantization. The inverse accounts for \cite[Definition 4.6]{McCross}, where $Y(gv,e^{2\pi i}z)=Y(v,z)$, whereas \compref{sec:gaps}{36}{Section~I.5.1} uses $Y(v,e^{2\pi i}z)=Y(gv,z)$. Here $W$ is simple and all modules in question restrict to the vertex tensor category of $U$ by \cref{thm:twregular,cor:regcat}. We use the free module functor $F:\mathcal C\to\mathcal D$, which is tensor, in particular inducing a unital $*$-homomorphism. The forgetful functor in its adjunction is restriction to $U$. The image of a simple under $F$ is supported on one conjugacy class of degrees, since the sum over any one such class is an equivariant summand.

Let $B_{ij}$ be the multiplicity of $U^i$ in the restriction of an untwisted simple $W^j$. Then
\[
                          S_U B=B S_W .
\]
Indeed insertion of any state of $U$ gives the same equality of traces before transformation. Apply inversion in the common bracket grading and use \compref{lem:traceweight}{37}{Lemma~I.5.2} on the complete $U$-traces. For the two positive columns $o_U,o_W$ of \compref{lem:integralties}{126}{Lemma~II.5.5} we get
\[
        B_{o_U,o_W}=(S_U e_{o_U})^* B(S_W e_{o_W})>0 .
\]
Here $e_i$ is a coordinate vector. By adjunction $F(O_U)$ contains the untwisted simple $O_W$. Its supporting conjugacy class is therefore $\{1_G\}$, so $F(O_U)$ lies entirely in the neutral component.

\emph{Two positive elements.}
In the complexified fusion ring of $\mathcal C$ put
\[
                    P_x=\sum_i t_x(U^i)[U^i].
\]
The column $S_U(t_x(U^i))_i$ is strictly positive by the character transformation for finite $x$ and by \compref{eq:effgrowth}{47}{(I.6.3)} for $x=\infty$. Hence $P_x O_U^*>0$ and $P_x O_U^{-1}>0$ for every $x$, where $O_U^{-1}$ denotes the inverse of its class in the complexified ring. Indeed the Verlinde eigenvalues of $O_U$ are nonzero, and those of these two products are respectively
\[
        \frac{(S_U t_x)_j(S_U)_{o_U j}}{|(S_U)_{0j}|^2},
                  \qquad \frac{(S_U t_x)_j}{(S_U)_{o_U j}} .
\]
By adjunction the coefficient at a simple $M$ of $F(P_x)$ is exactly $t_x(M)$, including when $x=\infty$. These coefficients are preserved by transport of twisted modules under $G$. Apply \cref{lem:gradepositive} to $F(P_x),F(P_y),F(O_U)$, where the class $F(O_U)$ is invertible in the complexified ring of the neutral component. Indeed its inverse is a polynomial in $F(O_U)$ since the constant term of its minimal polynomial is nonzero. This proves strict positive definiteness for $g\mapsto s_{x,y}(g^{-1})$ and thus, by transposition, for $s_{x,y}$. For $g\ne1$ the principal minor on $1,g$ gives $|s_{x,y}(g)|<s_{x,y}(1)$.
\end{proof}

\begin{proof}[Proof of \cref{cor:posorb}]
Here $s(1)=1$, so $s(g)=0$ for $g\ne1$. In the preceding notation $F(P_\infty)$ is a single simple class with coefficient one. Since $P_\infty$ is a nonnegative integral sum and $F$ kills no simple, $P_\infty$ itself is a single simple class with coefficient one. For strongly rational $W$ the fixed points are strongly rational, since the invariant form restricts nondegenerately by averaging. Positivity is the case $h=0$ of the line and uniqueness condition. Conversely if $U$ is positive, restriction gives nonnegative weights on all simple $W$-modules, and only $W$ can contain the vacuum $U$-module by adjunction.
\end{proof}

\begin{corollary}\label[corollary]{cor:groundunit}
Let $W$ be a regular VOA of CFT type with minimum weight $h$. Suppose that multiplication by
\[
             P_W=\sum_{M\in\mathcal S_1}(\dim M_h)[M]
\]
in the fusion ring of $W$ has determinant $\pm1$. For every nonidentity finite-order automorphism all simple twisted modules have lowest weight strictly greater than $h$. The test allows several untwisted contributions to $P_W$.
\end{corollary}

\begin{proof}
Use the cyclic group of the automorphism and the notation of the proof of \cref{thm:twistedmin}. In the graded ring put $X=F(P_\infty)$ and $Z=F(O_U)$. The neutral component of $X$ is $P_W$. The positive definite element $X Z^*$ has neutral component $P_W Z^*$, itself positive definite since its matrix keeps exactly the diagonal blocks for the grading. The element $P_W Z^*$ is central. Indeed the crossed braiding with a neutral object in the first position is an ordinary interchange \cite[Theorem 4.15]{McCross}. Hence
\[
                    X P_W^{-1}=(X Z^*)(P_W Z^*)^{-1}
\]
is positive definite. It is integral by hypothesis and its neutral component is the unit, so all diagonal entries are one. Positive definiteness forces every off-diagonal entry to vanish by integrality. Thus $X=P_W$, as claimed.
\end{proof}

\subsection{A quadratic bound for the level of a fixed-point algebra}

A cyclic grading gives a refinement of \compref{lem:twistlevel}{21}{Lemma~I.3.5}. We keep $L(b)$ and $s(m)=|((\Z/m\Z)^\times)^2|$ from that lemma. For a rational $z$ write $\operatorname{den}(z)$ for its reduced positive denominator.

\begin{theorem}\label{thm:twistorder}
Let $W$ be a regular VOA of CFT type with $r$ simple modules and $g$ an automorphism of finite order $n$. Let $b_g$ be the number of distinct residues of $n h_M$ modulo $\Z$ as $M$ runs through the simple $g$-twisted modules of lowest weights $h_M$. Thus $b_g\le|\mathcal S_g|\le r$. For any weight $t$ in such a module put
\[
                  d=\operatorname{den}\big(n^2(t-c(W)/24)\big).
\]
Then $s(d)\le b_g$, so $d\le30 b_g^2$ and $d\mid L(b_g)$. In particular
\begin{equation}\label{eq:twistorder}
         n^2L(r)t\in\Z,\qquad
         t>h_{\min}(W)\ \Longrightarrow\
         t-h_{\min}(W)\ge\frac{1}{n^2L(r)} .
\end{equation}
For a finite group $G\le\Aut(W)$ of exponent $e$, the order of $T$ on the complete traces of $W^G$ divides $e^2 L(r)$. The representation has kernel containing $\Gamma(e^2 L(r))$.
\end{theorem}

\begin{proof}
\emph{Galois automorphisms preserving a degree.}
Take $U=W^{\langle g\rangle}$. The induction in the proof of \cref{thm:twistedmin} gives a cyclic grading of its fusion rules. Each simple $U$-module $i$ induces into a single degree since the group is abelian. Tensor products multiply degrees, and by adjunction the labels of degree $g^{-1}$ are precisely the constituents of the simple $g$-twisted modules.

Identify the cyclic group with the $n$-th roots of unity and write $\epsilon_i$ for the degree of $i$. Multiplying the fusion character $i\mapsto S_{i0}/S_{00}$ by $\epsilon_i$ gives another fusion character, say column $J$. By symmetry,
\[
               \frac{S_{Ji}}{S_{0i}}=a\epsilon_i,\qquad
                        a=\frac{S_{0J}}{S_{00}} .
\]
Unitarity gives $|a|=1$. The fusion matrix of $J$ has $n$-th power $a^n\id$ by \cref{thm:regverlinde}, so nonnegativity gives $a^n=1$. Thus any cyclotomic automorphism fixing the $n$-th roots preserves the degree of each label under its signed permutation. Indeed the signs cancel in the ratio when we apply the signed permutation to column $i$ using symmetry of $S$.

\emph{Counting the powers of one eigenvalue.}
Take a constituent in degree $g^{-1}$ with weight $t$. Its $T^n$-eigenvalue is $\xi=e^{2\pi i n(t-c(W)/24)}$, of order $D$, say. By \cref{thm:regverlinde} the powers $\xi^{u^2}$ for all units $u$ modulo $\operatorname{lcm}(D,n)$ congruent to $1$ modulo $n$ occur in this same degree. Indeed we can lift each unit to a unit modulo the least common multiple of $n$ and the order of $T$ for $U$. The corresponding Galois permutation preserves the degree by the preceding paragraph. All weights of a simple $g$-twisted module agree modulo $1/n$, so there are at most $b_g$ such powers.

We have $d=D/\gcd(D,n)$. The number of the indicated squares modulo $D$ is at least $s(d)$. To see this, work at a prime $p$ with $f=v_p(D)>0$ and $j=v_p(n)$. For $j=0$ we get $s(p^f)$, and for $j\ge f$ the required lower bound is one. For $0<j<f$ we square the subgroup of units congruent to $1$ modulo $p^j$. Its size is $p^{f-j}$. For odd $p$ squaring is bijective on it, and for $p=2$ the kernel has at most four elements. Thus the image has at least $s(p^{f-j})$ elements by \compref{lem:twistlevel}{21}{Lemma~I.3.5}. At $p=2$ use $\max(1,2^{f-j}/4)$ for the lower bound. Multiply over the primes.

The numerical bounds now follow as in that lemma. Apply \cref{cor:regspectrum} to $W$ for the denominators of $c(W)/24$ and $h_{\min}(W)$. Finally every simple $W^G$-module occurs in some twisted sector since induction takes it to a nonzero object and restriction is right adjoint. Apply the cyclic bound to each such sector and use \cref{thm:regverlinde} for $W^G$.
\end{proof}

The quadratic dependence is necessary even for a fixed holomorphic VOA. In $V_{E_8}$ take a root $\alpha$ and $g=\exp(2\pi i\alpha_0/n)$ for $n\ge2$. Its order is $n$ since some lattice vector pairs to one with $\alpha$. By \cref{lem:weakdelta} the weights in the unique twisted simple are
\[
                  j+\tfrac12\|\beta+\alpha/n\|^2,
                  \qquad j\in\Z_{\ge0},\quad\beta\in E_8 .
\]
The minimum is $1/n^2$ by the minimum norm of the lattice and the triangle inequality. This proves sharpness of the power both for the denominator and for the gap. The level of the cyclic fixed points is a multiple of $n^2$, by taking the difference with the vacuum exponent.

\subsection{Real parts of weights for an arbitrary automorphism}

Let $W$ be regular of CFT type. For $g\in\Aut(W)$ define $k$ and $Y_0$ on each generalized $\xi$-eigenspace of $g$ in $W$ by
\begin{equation}\label{eq:angle}
              k=\frac{\xi}{|\xi|}\id,\qquad
                Y_0=-\frac{\log|\xi|}{2\pi}\id .
\end{equation}
Products multiply generalized eigenvalues. Thus $k$ is an automorphism and $Y_0$ is a derivation, the zero mode of a unique $Y\in W_1$ by \cite[Theorem 1.1]{Han}. For $u,v\in W_1$ write $(u,v)_1\vac=u_1v$.

\begin{theorem}\label{thm:angle}
Let $W$ be a regular VOA of CFT type, $h$ its minimum untwisted conformal weight and $g$ any automorphism. The number $(Y,Y)_1$ of \eqref{eq:angle} is real and nonnegative, vanishing precisely when all eigenvalues of $g$ have modulus one. There is a bijection between the simple $g$-twisted and $k$-twisted modules such that for each corresponding pair $M,N$
\begin{equation}\label{eq:angleweights}
          \Re\operatorname{Spec}_M L(0)+\tfrac12(Y,Y)_1
                         =\operatorname{Spec}_N L(0)
\end{equation}
as multisets. Each weight on the left is counted with the dimension of its generalized weight space, adding multiplicities when different weights have the same real part. All numbers on the right are real and at least $h$.

Every weight on the right is strictly greater than $h$ if $k$ has infinite order. The same strict inequality holds for all $k\ne1$ if $\sum_{X\in\mathcal S_1}(\dim X_h)^2=1$ or the determinant condition of \cref{cor:groundunit} holds. For $k=1$ equality occurs in some simple module, even if $g$ has nontrivial unipotent part.
\end{theorem}

We will use the following trace identity here and in \cref{lem:currentcut}. Write $E_2=1-24\sum_{n\ge1}nq^n/(1-q^n)$. For $u\in W_1$ and $c=c(W)$,
\begin{equation}\label{eq:currentcut}
   \tr_W u_0^2 q^{L(0)-c/24}
       = Z_W(u[-1]u,\tau)+(E_2/12)(u,u)_1\chi_W .
\end{equation}
Indeed take the constant Laurent coefficient in $x=\log y$ in \compref{eq:hseries}{50}{(II.2.7)} and \compref{eq:ope}{50}{(II.2.8)}. On the iterate side it is $Z_W(u[-1]u,\tau)$. On the product side the zero modes give the left-hand side of \eqref{eq:currentcut}. The commutators contribute
\[
 (u,u)_1\chi_W
 \left(-\frac1{12}+2\sum_{n\ge1}\frac{nq^n}{1-q^n}\right)
      =-\frac{E_2}{12}(u,u)_1\chi_W ,
\]
since $[u_m,u_{-m}]=m(u,u)_1\id$ and $e^x/(1-e^x)^2=x^{-2}-1/12+O(x^2)$. This calculation uses ordinary homogeneity and one-point convergence. In particular $u$ need not be primary.

\begin{proof}[Proof of \cref{thm:angle}]
\emph{Writing the grading as a quadratic polynomial.}
Let $\gamma$ have finite order. Choose $t_1,\ldots,t_d\in W_1^\gamma$ whose zero modes commute, act semisimply with integral eigenvalues on $W$ and are linearly independent. For $z\in\C^d$ put
\[
    t(z)=\sum z_i t_i,\qquad Q_{ij}=(t_i,t_j)_1,\qquad
                    k(z)=\gamma\exp(2\pi i t(z)_0).
\]
Here and below $d=0$ is allowed. On a simple $\gamma$-twisted module $L$, transport the fields by \cref{lem:weakdelta}. Since $u_0\omega=0$, $u_1\omega=u$, $u_2\omega=-L(1)u$ for $u\in W_1$, the new grading is
\begin{equation}\label{eq:shiftgrade}
        L(0)+\sum z_i A_i+\tfrac12 z^{\mathsf T}Qz,\qquad
        A_i=(t_i)_0+\tfrac12 L(1)t_i ,
\end{equation}
identifying weight zero with scalars. The operators commute also on $L$, since $(t_i)_0t_j=0$ by the injectivity in \cite[Theorem 1.1]{Han}. Taking $z$ a coordinate vector gives the grading on another simple $\gamma$-twisted module. It is semisimple by \cref{thm:twregular}, so the $A_i$ are simultaneously diagonalizable on each weight space.

For a joint eigenvector, let $s$ be its original weight and $\lambda$ its column of $A_i$-eigenvalues. Its weight becomes
\begin{equation}\label{eq:chargepoly}
              p(z)=s+\lambda^{\mathsf T}z+\tfrac12 z^{\mathsf T}Qz .
\end{equation}
At rational points these values are rational, by restriction to a regular finite cyclic fixed-point algebra, and at least $h$ by \cref{thm:twistedmin}. Interpolation on a rational grid gives rational coefficients, and continuity gives $p\ge h$ on $\mathbb R^d$. In particular $Q$ is positive semidefinite. If $Qv=0$ for a real $v$, then every $\lambda^{\mathsf T}v=0$ by this lower bound on the line $\mathbb R v$. Thus $t(v)_0$ acts by a scalar on $L$. Commuting with the twisted fields shows that every field of $t(v)_0 W$ vanishes. The action is faithful by simplicity, as in \cref{lem:twsemisimple}. Independence gives $v=0$. Therefore $Q$ is positive definite. Any real point where $p=h$ must be $-Q^{-1}\lambda$, hence rational.

\emph{The unipotent part.}
Let $v\in W_1^\gamma$ have locally nilpotent zero mode on $W$ commuting with the $(t_i)_0$. We read the quadratic and linear terms of the grading change from traces.

First, adding $v$ to $u=0$ or $u=t_i$ leaves the left side of \eqref{eq:currentcut} unchanged. Indeed $v_0^2$ and $u_0v_0$ are nilpotent on each weight space of $W$. On the right, $u[-1]u$ has bracket weights among $0,1,2$. By \cref{thm:regverlinde} and \compref{lem:separateE}{95}{Lemma~I.11.2} the coefficient of $E_2$ is unchanged as well. Hence
\[
                    (v,v)_1=(v,t_i)_1=0 .
\]

Next, $v_0$ has just one eigenvalue $\lambda$ on $L$. Its generalized eigenspaces over all weights are submodules, by the zero-mode commutator and local nilpotence on $W$. Put $U=W^{\langle\gamma\rangle}$. By \compref{eq:bracketweight}{48}{(II.2.1)} the state $\widehat v=v+\tfrac12 L(1)v$ has bracket weight one in $U$. Since $U$ is regular, $L$ restricts to a finite sum of simples. Indeed each simple with lowest weight $s$ occurs at most $\dim L_s$ times. Thus the function
\[
           Z_L(\widehat v,\tau)
                =\big(\lambda+\tfrac12 L(1)v\big)\chi_L(\tau)
\]
transforms with weight one on the left and weight zero on the right on a common congruence subgroup by \cref{thm:regverlinde}. It vanishes by \compref{lem:separateE}{95}{Lemma~I.11.2}. The same calculation on $W$, where the eigenvalue is zero, gives $L(1)v=0$, hence $\lambda=0$. Thus adding $v$ to $t(z)$ in \eqref{eq:shiftgrade} adds only a commuting nilpotent on each weight space. This leaves the eigenvalues and their multiplicities unchanged.

\emph{An arbitrary twist.}
As in the proof of \cref{thm:twregular}, split the eigenvalue group as its torsion subgroup times a free abelian group with basis $\exp(2\pi i z_i)$. Take the torsion component for $\gamma$ and the integer coordinates for the derivations $(t_i)_0$. They are independent since the eigenvalues generate the group. Take $v_0=-\mathcal N$ for $g=\sigma e^{-2\pi i\mathcal N}$. All these derivations commute with one another and with $\gamma$, so their defining states are fixed by $\gamma$. Thus $g=k(z)\exp(2\pi i v_0)$. Write $z=x+iy$ with $x,y$ real. Now $k=k(x)$ and $Y=t(y)$. Transport the same simple $\gamma$-twisted module $L$ by $t(z)+v$ for $M$ and by $t(x)$ for $N$. The two equivalences of \cref{lem:weakdelta} give the bijection. Since $\Re p(x+iy)=p(x)-Q[y]/2$ with $Q[y]=y^{\mathsf T}Qy=(Y,Y)_1$, this proves \eqref{eq:angleweights}. Positive definiteness of $Q$ gives the assertion about vanishing. If $k$ has infinite order then $x$ cannot be rational, so the inequality is strict. For finite order use \cref{cor:posorb,cor:groundunit} and the definition of $h$ when $k=1$.
\end{proof}

\subsection{A finite list of formulas for all twisted characters}\label{sec:twistform}

Even for one lattice VOA the twisted characters form an infinite family. We give a uniform finiteness statement allowing the twist to vary. We use additive parameters $z_i\in\C$ for the torus coordinates $e^{2\pi i z_i}$. An integral shift of $z$ leaves the twist unchanged but may permute the simple modules. The elliptic translation law below gives a common period in each variable for the character of each individual module. Compare Krauel and Mason \cite[Theorem 1]{KMWeak}, \cite[Theorems 1.2 and 4.2]{KMJac} for Jacobi traces and the change of fields. Here we must bound the integral coordinates on the VOA and determine the possible quadratic forms without a list of the VOAs themselves.

Use $Q[u]=u^{\mathsf T}Qu$ and $q^a=\exp(2\pi i\tau a)$. A formula consists of a positive definite symmetric rational matrix $Q$ of size $d$, a lattice $\Lambda=D^{-1}\Z^d$ for a positive integer $D$, a positive integer $P$ with $PQ\Z^d\subset\Lambda$, and one Laurent series $C_\lambda$ in a fixed fractional power of $q$ for each $\lambda\in\Lambda/PQ\Z^d$. It gives the function
\begin{equation}\label{eq:twistform}
        \sum_{\lambda\in\Lambda/PQ\Z^d} C_\lambda(q)
        \sum_{a\in P\Z^d}
         q^{Q[Q^{-1}\lambda+a+z]/2},\qquad z\in\C^d .
\end{equation}
For $d=0$ the formula is a single series. The grading operator in the character includes the usual subtraction of $c/24$.

\begin{theorem}\label{thm:twistform}
Fix $C\in\Q_{\ge0}$ and $r\in\Z_{>0}$. For all regular VOAs $W$ of CFT type with $c_{\rm eff}\le C$ and at most $r$ simple modules one can compute the following data.
\begin{enumerate}
\item A finite list of tuples of formulas \eqref{eq:twistform} covering the characters of all simple weak $g$-twisted modules, for arbitrary $g\in\Aut(W)$. For each $W,g$ a single tuple evaluated at one common $z$ gives one character per simple isomorphism class, retaining repetitions. In every tuple on the list, all $C_\lambda$ have nonnegative integral coefficients and the sums in \eqref{eq:twistform} converge normally on $\HH\times\C^d$.
\item An integer $B$ such that if equality with $h_{\min}(W)$ occurs in \eqref{eq:angleweights}, then the order of $k$ in \eqref{eq:angle} divides $B$.
\end{enumerate}
The computation supplies the coefficients of candidate series to any prescribed order. We do not assert a test for realization of a tuple.
\end{theorem}

We begin by extracting the current form from a finite representation of the automorphism group.

\begin{lemma}\label[lemma]{lem:currentcut}
For regular VOAs $W$ of CFT type with $c_{\rm eff}(W)\le C$ and $r(W)\le r$, where $C\in\Q_{\ge0}$ and $r$ is a positive integer, there is a computable $J$ such that for every $u\in W_1$, the scalar $(u,u)_1$ is determined linearly by
\[
                 \tr_{W_j}u_0^2,\qquad 0\le j\le J ,
\]
with computable coefficients depending only on $C,r,c(W)$.
\end{lemma}

\begin{proof}
Choose a common level $N\ge3$ by \cref{cor:regspectrum} and put $m=\lceil C/24\rceil$. The first term on the right of \eqref{eq:currentcut} has bracket weights among $0,1,2$. Its components and $\chi_W$ become holomorphic modular forms on $\Gamma(N)$ after multiplication by $\Delta^m$, by \cref{thm:regverlinde} and the bound at each cusp.

For $i=0,1,2$ let $H_i$ consist of the quotients by $\Delta^m$ of holomorphic forms of weight $12m+i$ on $\Gamma(N)$. A basis with computable cyclotomic expansions is obtained by the interpolation in the proof of \compref{lem:cuspcompute}{123}{Lemma~II.5.1}. Use that proof for the numerator, impose holomorphy at all cusps and leave the coefficients at infinity free. The interpolation identity gives all numerators, and the order bound there selects an independent basis. In particular $\chi_W\in H_0$.

The space
\[
                H_0+H_1+H_2+(E_2/12)H_0
\]
is a direct sum by \compref{lem:separateE}{95}{Lemma~I.11.2}. Increase the Fourier cutoff until the combined basis has full rank. This terminates by independence. Projection onto the last summand, division by $E_2/12$ and extraction of the coefficient at $-c/24$ give $(u,u)_1$ by CFT type. Take $J$ large enough for the finitely many possible $c$ from \cref{cor:regularcandidates}.
\end{proof}

\begin{lemma}\label[lemma]{lem:boundtorus}
Under the same bounds one may use decompositions
\[
             g=\gamma\exp(2\pi i(t(z)_0+v_0))
\]
as in the proof of \cref{thm:angle} with the order of $\gamma$ and the matrix $Q$ in computable finite sets. The angular part is $k=\gamma\exp(2\pi i t(\Re z)_0)$.
\end{lemma}

\begin{proof}
Take $K_*,N$ in \cref{thm:regshort} with $K_*\ge\max(J,1)$. This is allowed by increasing the starting weight $H_1$ used after \cref{thm:regshort} and then using \eqref{eq:origcut}. The dimension through weight $N$ has a computable bound by \cref{cor:regularcandidates} and \compref{lem:cuspcompute}{123}{Lemma~II.5.1}.

Write $g=\sigma\exp(2\pi i v_0)$ with $\sigma$ semisimple and $v_0$ locally nilpotent. Choose a homogeneous eigenbasis of $\sigma$ through $N$, including the vacuum. The diagonal changes of basis preserving the data of \cref{thm:regshort} and commuting with $v_0$ form a diagonalizable algebraic group $D_0$ containing $\sigma$ on this truncation. Indeed its equations are
\[
             x_{\vac}=1,\qquad x_i x_j=x_l,\qquad x_i=x_j ,
\]
the last two types coming from nonzero product coefficients and nonzero matrix entries of $v_0$, respectively. There are only finitely many possible systems. Smith normal form gives a splitting into a finite group and a torus, together with the integer exponents of a basis of cocharacters of the torus on every coordinate. All these data run over computable finite lists.

The action through $K_*$ extends uniquely to $W$ by \cref{thm:regshort}. It is algebraic by \cref{cor:regshort}, since a faithful representation of a complex algebraic group identifies it with its image. It still commutes with $v_0$, by injectivity of restriction of the Lie algebra. Take the finite component of $\sigma$ for $\gamma$. From the cocharacters retain a maximal subset with independent differentials through $K_*$. They generate the image torus since the resulting connected subgroup has full dimension. Their infinitesimal actions are $(t_i)_0$ by \cite[Theorem 1.1]{Han}, with the normalization that a character $x^a$ has derivative $a$ at one. They commute with $v_0$ and are integral on the whole VOA. Write the torus component in these coordinates as $(e^{2\pi i z_i})_i$. The assertion about $k$ follows on every simultaneous eigenspace.

Finally \cref{lem:currentcut} on the $t_i$ and $t_i+t_j$ gives a finite list of $Q$ by polarization. The traces use only sums of squares of the integer exponents just bounded. Retain positive definite rational matrices, as justified by \eqref{eq:chargepoly}.
\end{proof}

\begin{proof}[Proof of \cref{thm:twistform}]
\emph{Bounded orders.}
For an automorphism $\delta$ of order $l$, $W^{\langle\delta\rangle}$ has the same effective central charge as $W$ and at most $l^2r$ simple modules. Indeed each simple in a sector for $\delta^i$ has restriction of length at most $l$. Under the equivariantization in the proof of \cref{thm:twistedmin}, the right adjoint of forgetting equivariance takes a simple to the sum of its $l$ translates with the permutation equivariance. This follows by projecting an equivariant map onto the identity summand, the other components being determined by equivariance. Since forgetting kills no nonzero object this bounds the length. All fixed-point simples occur and each sector has at most $r$ simples. Thus for bounded $l$ we have a computable finite list of possible twisted characters, using sums of at most $l$ characters from \cref{cor:regularcandidates}. To obtain full series, use truncations through the order required by \compref{lem:cuspcompute}{123}{Lemma~II.5.1}. We can lengthen the truncations in \cref{cor:regularcandidates} to any prescribed order by the coefficient bounds in the proof of \compref{prop:effchars}{23}{Proposition~I.3.7} for the summands. Solve the linear system, discarding inconsistent data. Every solution for actual data gives the required series by the order bound there.

\emph{Charges and equality.}
Use \cref{lem:boundtorus}. For $m=\ord\gamma$ let $D=2m^2 L(r)$ and take $\Lambda=D^{-1}\Z^d$. The polynomial \eqref{eq:chargepoly} has values in $(2/D)\Z$ on $\Z^d$ by \cref{thm:twistorder}, since the twist is then $\gamma$. First and second differences give
\[
                     \lambda\in\Lambda,\qquad
                     Q\Z^d\subset (2/D)\Z^d.
\]
Discard any proposed pair $(m,Q)$ failing the second inclusion. This ensures that the quotient in \eqref{eq:twistform} is defined even for candidates. Each possible $Q^{-1}\Lambda$ is contained in $b^{-1}\Z^d$ for a computable $b$. At equality $\Re z=-Q^{-1}\lambda$, so $k^{mb}=1$. Take the least common multiple over the finite list. This proves the second assertion.

\emph{Translation and interpolation.}
On a simple $\gamma$-twisted module $L$ write $L_{s,\lambda}$ for the joint spaces in \eqref{eq:chargepoly}. Under \cref{lem:weakdelta} with $t(a)$ for $a\in\Z^d$ the simultaneous labels become
\[
              (s+\lambda^{\mathsf T}a+Q[a]/2,\ \lambda+Qa).
\]
Indeed $\Delta(t(a),x)t_i=t_i+x^{-1}(Qa)_i\vac$. These changes of fields compose by addition since all nonnegative modes in their exponents commute. They permute the at most $r$ simple classes in the sector. Every cycle has length at most $r$. Thus $a\in P\Z^d$, with $P=\operatorname{lcm}(1,\ldots,r)$, preserves every class and hence the multiplicities under this translation. Completing the square gives \eqref{eq:twistform} with
\[
           C_\lambda(q)=
            \sum_s \dim L_{s,\lambda}\,
                  q^{s-c/24-Q[Q^{-1}\lambda]/2}.
\]
The expression is independent of the representative. The series converges normally on $\HH$ by comparison with the character of $L$, for each fixed representative. The theta sums converge normally on compact subsets by positive definiteness. This also proves convergence for arbitrary $z$ in the presence of the commuting nilpotent part, which leaves the trace unchanged.

To compute candidates for these finitely many series evaluate at $z=-Q^{-1}\mu$ for all representatives $\mu$. The automorphisms at which we evaluate are taken with $v=0$ and have order dividing $mb$. Write $H_\mu$ for the character at that point. Each $H_\mu$ belongs to the finite list for bounded orders computed above. The unknowns $C_\lambda$ enter linearly, with rows indexed by $\mu$ and columns by $\lambda$. The matrix of theta sums has constant term the identity, since an exponent vanishes precisely for $\lambda=\mu$ in the quotient, with one summand then contributing. The entries are computable series in a common fractional power of $q$, by positive definiteness. Invert over this power series ring and allow all choices of right-hand sides. The possible finite principal parts are known from the preceding computations.

An arbitrary choice of the $H_\mu$ need not come from a common sector. To ensure the coefficient and convergence assertions for every candidate, retain a proposed coefficient $a=[q^e]C_\lambda$ only if
\[
                  a\in\Z_{\ge0},\qquad a\le |[q^e]H_\lambda| ,
\]
and replace it by zero otherwise. This coefficientwise test is effective over the algebraic numbers. It makes no assertion that the modified series still solve the interpolation equations for an arbitrary choice of right-hand sides. It preserves every realized tuple since all theta coefficients at these points are nonnegative and the diagonal constant term is one. Each candidate $H_\lambda$ is holomorphic on $\HH$ and meromorphic at the cusp by construction. Its absolutely convergent Laurent expansion therefore gives a majorant for the modified series on compact subsets. Taking all choices simultaneously for the simple classes gives the required list.
\end{proof}

\begin{corollary}\label[corollary]{cor:heatall}
Let $W$ be a regular VOA of CFT type. For each semisimple automorphism $k\ne1$ with eigenvalues of modulus one,
\[
                  s_{x,y}(k)<s_{x,y}(1)
                      \qquad (0<x,y\le\infty)
\]
in the notation of \cref{thm:twistedmin}. For arbitrary $g$ and any simple $g$-twisted module $M$, let $d_M(R)$ count the weights with $\Re t+(Y,Y)_1/2\le h_{\min}(W)+R$, with generalized multiplicities as in \eqref{eq:angleweights}. For $R\ge0$ and $x>0$,
\[
             d_M(R)\le e^{2\pi x(R-c_{\rm eff}/24)}
                                   \sqrt{s_{x,x}(1)} .
\]
\end{corollary}

\begin{proof}
When either argument is infinite use \cref{thm:angle,thm:twistedmin}. Otherwise put $k$ in the compact abelian group generated by $\gamma$ and the real torus in the proof of \cref{thm:angle}. The function $s_{x,y}$ on this group is continuous by normal convergence of \eqref{eq:twistform}, applied separately on each translate of the torus. It is strictly positive definite on every finite subgroup. Any finite tuple of torsion points lies in one such subgroup. By density and continuity the matrices on arbitrary finite tuples are therefore positive semidefinite. If the value at $k$ equals the value at one, the rows indexed by $1,k$ in every such positive semidefinite matrix agree by the null vector criterion. Thus the value is the same on the closure of the powers of $k$. A nontrivial closed subgroup of a compact abelian Lie group contains a nonidentity torsion point, contradicting \cref{thm:twistedmin}. For the last assertion use \eqref{eq:angleweights} and keep the indicated terms in $t_x$ of the corresponding module. Each contributes at least $\exp(-2\pi x(R-c_{\rm eff}/24))$.
\end{proof}

\section{Higher Zhu algebras and truncation of modules}\label{sec:noethpaths}

The algebra on a finite set of consecutive levels will serve two purposes. We use its filtration to control the higher Zhu algebras, then its representations to test rationality.

Let $V$ be a strongly finitely generated VOA of CFT type, $g$ an automorphism of finite order $t$, and $\Gamma=t^{-1}\Z_{\ge0}$. Choose a finite homogeneous strong generating set $X$ of positive-weight $g$-eigenvectors. Thus the negative-mode strings in $X$ on the vacuum span $V$. Such a set exists by taking the eigencomponents of strong generators. The hypothesis on generators is equivalent to $C_1$-cofiniteness of the VOA, with
\[
 C_1(V)=TV+\operatorname{span}\{a_{-1}b:a,b\in V_{>0}\}
\]
as in \cite[(2.16) and Theorem 2.4]{NoethZ}. Liu proves left and right Noetherianity at level zero and under additional hypotheses at higher levels \cite[Theorems A and E]{NoethZ}. The next theorem proves the conjecture stated after Theorem E there.
For clarity we give the convention for higher twisted Zhu algebras, including the correction just before \cite[Remark 2.4]{DJrat}. Let $n=l+i/t$ with $l\in\Z_{\ge0}$, $0\le i<t$, and put $\delta_i(s)=1$ for $0\le s\le i$ and zero for $i<s\le t$. If $u$ is homogeneous with $gu=e^{-2\pi i r/t}u$, $0\le r<t$, put
\[
 u\circ_{g,n}v=\Res_z
   \frac{(1+z)^{\wt u-1+\delta_i(r)+l+r/t}}
        {z^{2l+\delta_i(r)+\delta_i(t-r)+1}}Y(u,z)v .
\]
The space $A_{g,n}(V)$ is the quotient of $V$ by the span of these products and the vectors $(T+L(0))u$. Its product vanishes for $r\ne0$ and for $r=0$ is induced by
\[
 u*_{g,n}v=\sum_{j=0}^l(-1)^j\binom{l+j}{l}
       \Res_z\frac{(1+z)^{\wt u+l}}{z^{l+j+1}}Y(u,z)v .
\]
We write $A_g=A_{g,0}$ and $A_n=A_{1,n}$. The order of the two indices of a bimodule below is output level first, input level second.

\begin{theorem}\label{thm:noethzhu}
Let $V$ be a $C_1$-cofinite VOA of CFT type and $g$ an automorphism of order $t<\infty$. For all $k,l\in t^{-1}\Z_{\ge0}$ the following hold.
\begin{enumerate}
\item $A_{g,k}(V)$ is left and right Noetherian and finitely presented as an associative algebra. The Dong--Jiang bimodule $A_{g,k,l}(V)$ is finitely generated on each side.
\item All the $A_{g,k}(V)$ have the same Gelfand--Kirillov dimension, at most $\dim X_V^g$, where $X_V=\operatorname{Specm} R_V$ and $X_V^g$ is the fixed locus. In particular they are all finite dimensional if $A_g(V)$ is finite dimensional.
\end{enumerate}
\end{theorem}

\subsection{Paths between levels}

Use weak $g$-twisted modules graded by levels in $\Gamma$, so a mode of degree $d$ sends level $l$ to level $l+d$, with negative levels zero. Initial levels may vanish and the dimensions are unrestricted. This grading need not be the $L(0)$-grading. We call such modules admissible and say that $V$ is $g$-rational if every admissible module is completely reducible. Write $\Omega_l(M)$ for the vectors annihilated by all modes of degree strictly less than $-l$. For $N\in\Gamma$ take vertices $l\in\Gamma$ through $N$ and arrows
\[
             a[k,l]=a_{\wt a+l-k-1}\colon l\longrightarrow k
                 \qquad(a\in X)
\]
whenever the index is allowed. Thus $ga=e^{-2\pi i(l-k)}a$. Set a disallowed mode equal to zero. Multiply paths by composition, with the right factor first, and denote the vertex idempotents by $e_l$. Write $P=P_{g,N}$ for the quotient of the path algebra by all relations holding on the truncations of the indicated modules to these levels. Filter by total letter weight, with the $e_l$ in degree zero. We distinguish this filtration from the \emph{mode degree} $k-l$.

\begin{lemma}\label[lemma]{lem:pathwords}
For the above $V,g,N$ the following hold.
\begin{enumerate}
\item Any product of modes between two of the levels is a sum of paths with the same endpoints, of total letter weight at most the sum of the state weights. The formula is independent of the module. The paths may be taken to lower the level first, preserve it, and then raise it.
\item There are canonical algebra and bimodule isomorphisms
\[
       e_l P e_l\simeq A_{g,l}(V),\qquad
       e_k P e_l\simeq A_{g,k,l}(V).
\]
For $g=1$ the second space also identifies with $A^\diamond_{k,l}(V)$ of \cite{LiBim}.
\item Every left $P$-module occurs as a truncation of a module generated by those levels. In any such graded weak module a $P$-submodule of the truncation generates a twisted submodule with precisely that truncation.
\end{enumerate}
\end{lemma}

\begin{proof}
The images of $X$ generate $R_V$, since negative strings reduce there to products with index $-1$ or to zero. Apply the sorting argument before \compref{lem:gaps}{38}{Lemma~I.5.3} on the full module. At a given input level every expansion there terminates uniformly, since a mode lowering the level below zero vanishes. Thus the formulas do not depend on the module.

Order the modes to lower the level first, then preserve it and finally raise it. Intermediate levels may exceed $N$ during reordering, but a surviving ordered word stays between zero and the larger endpoint. This proves (1) and the assertion on generated submodules in (3).

For (2) use the induced module of the regular $A_{g,l}(V)$-module,
\[
           M_l=\bigoplus_{j\in\Gamma} A_{g,j,l}(V),
\]
from \cite[Proposition 5.4 and Theorem 5.12]{DJrat}. The universal property in Theorem~5.12 there applies to all inducing modules, including those that factor through a lower level. See also \cite[Proposition 5.4]{TwistedReg} for the relations of the bimodule. Its cyclic vector $u_l=[\vac]$ at level $l$ can be sent to any vector $v$ at that level in any graded weak module. Indeed $v\in\Omega_l$ and the map on the inducing module is $b\mapsto bv$. The resulting map preserves levels by the degrees of the modes. Thus $p\mapsto p u_l$ identifies $P e_l$ with the truncation of $M_l$. It is onto by (1), and injective since a path combination killing $u_l$ kills all such $v$. On level $l$ the zero modes act by left multiplication. Right multiplication on the column commutes with all fields and acts as prescribed on $u_l$. These are the asserted algebra and bimodule structures. For $g=1$ apply the same argument to \cite[Theorems 4.8 and 4.11 and Lemma 4.10]{LiBim}.

Finally present a $P$-module as a quotient of a sum of the columns $Pe_l$. In the corresponding sum of the $M_l$ divide out by the twisted submodule generated by the kernel. By the submodule assertion this gives exactly the desired truncation.
\end{proof}

Two inductions below use the same shift of levels. Put $\delta=1/t$, $I=Pe_0P$ and let $H_N$ act at level $j$ by $L(0)-j$. This is an element of $P$ by \cref{lem:pathwords}\textup{(1)} and is central by the mode degrees. For $N>0$ we have a filtered isomorphism
\begin{equation}\label{eq:bottomstep}
    P_{g,N}/I \simeq P_{g,N-\delta},\qquad H_N\longmapsto H_{N-\delta}-\delta .
\end{equation}
Shift the surviving vertices down by $\delta$, keeping the mode indices. This gives exactly the relations on the right. Indeed every graded module can be shifted up by $\delta$ with zero at the bottom. Conversely, by \cref{lem:pathwords}\textup{(3)}, the regular module of the quotient is a truncation with zero bottom level and hence shifts down. In both directions paths keep their letter weights. The formula for $H_N$ follows since the new level is $j-\delta$.

\subsection{The filtration by total letter weight}

\begin{proof}[Proof of \cref{thm:noethzhu}]
Write $G=\operatorname{gr}P$. For a homogeneous $g$-eigenvector $a$ let $z_a$ denote the symbol in filtration degree $\wt a$ of the sum of its zero modes over all levels. It is zero for a noninvariant vector. By \cref{lem:pathwords}\textup{(1)} and the commutator formula every $z_a$ is central in $G$. Indeed a zero mode preserves the level, so its commutator with an arrow uses just the two endpoints.

Let $S$ be the graded polynomial ring with one variable of weight $\wt a$ for each invariant letter $a$, acting by $z_a$. Ordered paths use at most $tN$ lowering and $tN$ raising arrows. Each remaining arrow in the symbol is the restriction of a $z_a$ to its vertex. Consequently $G$ is a finite $S$-module. Moreover, for the ideal $J$ in $G$ generated by arrows changing the level,
\begin{equation}\label{eq:pathnil}
                         J^{2tN+1}=0 .
\end{equation}
In fact reordering any word in its assigned filtration degree keeps the number of level changes, since all commutator terms disappear in that degree.

The same module finiteness holds for $e_k G e_l$, with the $S$-action factoring through the corner on either side. Lifting homogeneous generators gives finite generation on each side for $e_k P e_l$. Every left or right ideal in $P$ or a corner has a finitely generated associated graded ideal, so lifting its generators proves Noetherianity. Each graded algebra here is also finitely presented. Take central variables, a finite homogeneous $S$-module presentation, an expression for the unit and a multiplication table on the module generators. These relations suffice by reduction to $S$-linear combinations. For the filtered algebra lift homogeneous generators and correct each lifted relation by lower-weight terms. Any relation reduces by these corrected relations to one of lower weight, by first reducing its leading part. Induction proves finite presentation.

We prove equality of the supports over $S$. Put $B=e_0Pe_0=A_g(V)$ with the induced filtration. This is the weight filtration on $A_g(V)$. Indeed \cref{lem:pathwords}\textup{(1)} puts every zero mode of weight $h$ in filtration $h$. Conversely ordered paths from zero to zero use only zero modes, and the twisted Zhu product of invariant states preserves the filtration.

Suppose a homogeneous $x\in S$ of weight $d$ kills $\operatorname{gr} B$. We show by induction on $tN$ that $x$ is nilpotent in $G$. This is clear for $N=0$. Otherwise lift the image of $x$ to $u\in F_dP$. Since $x$ is central in $G$ and $x e_0=0$, it annihilates $G e_0$. Multiplication by $u$ on $Pe_0$ therefore raises the filtration degree by at most $d-1$, so
\[
              u^n F_q(Pe_0)\subset F_{q+nd-n}(Pe_0).
\]
By \eqref{eq:bottomstep} and induction some $x^m$ vanishes in $\operatorname{gr}(P/I)$, so
\[
                u^m\equiv\sum_i a_i e_0 b_i\pmod{F_{md-1}P}.
\]
Fix this one expression and bound the sums of the filtration degrees of $a_i,b_i$ by $D$. Multiplying on the left by $u^n$ puts the sum in $F_{D+nd-n}P$. For $n>D-md$ we get $x^{m+n}=0$ in $G$.

Conversely shifting level zero up to $k$ gives a strict surjection $e_kPe_k\to B$, since all zero modes are available there with their weight bounds. Hence
\begin{equation}\label{eq:pathsupp}
 \operatorname{Supp}_S(e_k G e_k)=\operatorname{Supp}_S G
                  =\operatorname{Supp}_S(\operatorname{gr} B) .
\end{equation}
The power of growth of a nonzero finite graded $S$-module, using cumulative dimensions, is the dimension of its support by homogeneous Noether normalization. On a corner the filtration agrees up to linear rescaling with a generating filtration, since homogeneous generators of its graded algebra lift to generators with the indicated weight bounds. Hence all the Gelfand--Kirillov dimensions agree. The zero algebra causes no exception, since if $B=0$ all corners vanish by the same induction.

For the geometric bound we record the map needed also at positive levels. Put
\[
          R_g=R_V/\langle g b-b:b\in R_V\rangle .
\]
There is a graded homomorphism
\begin{equation}\label{eq:pathsymb}
            R_g\longrightarrow G/J,\qquad
            \bar a\longmapsto z_a\bmod J .
\end{equation}
The symbols of $a_{-2}b$ vanish by \compref{eq:modeweightdrop}{37}{(I.5.3)} with $s=2$. For $a_{-1}b$ we need only consider opposite eigenindices. In \compref{eq:logborch}{36}{(I.5.1)} take $n=-1$ and allowed $p,q$ with $p+q=\wt a+\wt b-1$. For invariant inputs take $p=\wt a$, $q=\wt b-1$. The only term using two zero modes is then $a_{p-1}b_q$, with coefficient one. For noninvariant inputs there is no such term. The other two-mode terms have a change of level. Even for composite states, expanding the factor of nonzero degree into letters requires at least one letter of nonzero degree in each word. Ordering these words in the assigned weight therefore gives zero modulo $J$ by the argument for \eqref{eq:pathnil}. The terms with $j>0$ on the iterate side have lower weight. The vacuum maps to the unit. This proves \eqref{eq:pathsymb}. At $N=0$ the map is onto, giving the usual bound from the fixed locus (compare \cite[Lemma 3.1]{LevQ}). Thus the common support in \eqref{eq:pathsupp} is a closed subset of $X_V^g$, which proves (2).
\end{proof}

In particular the finite presentation in \cref{thm:noethzhu} does not require a decision procedure for testing relations.

\subsection{Centers and symplectic leaves}\label{sec:qcenter}

Recall that $V$ is quasi-lisse if it is strongly finitely generated and $X_V$ has finitely many symplectic leaves \cite[Definition 2.1]{AKquasi}. Finiteness of simple ordinary modules is due to Arakawa and Kawasetsu \cite[Theorem 4.1]{AKquasi} and in the twisted case to H.~Li \cite[Theorem 3.2]{LevQ}. Here we need a polynomial identity on arbitrary top spaces, including infinite-dimensional ones.

\begin{theorem}\label{thm:qcenter}
Let $V$ be a strongly finitely generated VOA of CFT type and $g$ an automorphism of order $t<\infty$. Suppose $\operatorname{Specm}\operatorname{gr} A_g(V)$ in the weight filtration has finitely many symplectic leaves. This holds in particular if $V$ is quasi-lisse. For every $N\in t^{-1}\Z_{\ge0}$ each of $P_{g,N}$ and $A_{g,N}(V)$ has finite-dimensional center and cocenter, and only finitely many prime ideals, all primitive. In particular $[\omega]$ is algebraic in $A_g(V)$.
\end{theorem}

\begin{proof}
\emph{The Poisson center in the presence of nilpotents.}
Let $R$ be an affine Poisson algebra over $\C$ with finitely many symplectic leaves. We show directly that its Poisson center is finite dimensional. Start with any nonzero subspace $U$ of that center and put $I=RU$. We will impose finitely many linear conditions on $U$ that decrease the generic lengths of $I$.

Every Hamiltonian derivation $D$ preserves $I$, hence also $\operatorname{Ann} I$ and its radical. For the radical, differentiate $b^s\in\operatorname{Ann} I$ $s$ times and reduce modulo the radical to get $s!(D b)^s=0$. Thus the support of $I$ is a union of leaves. Each irreducible component is the closure of a leaf, since the leaves are smooth locally closed algebraic subvarieties and there are only finitely many of them \cite[discussion after Definition 2.1]{AKquasi}.

For the generic point $\mathfrak p$ of each component of maximal dimension consider
\[
             U\longrightarrow I_{\mathfrak p}/\mathfrak p I_{\mathfrak p}.
\]
The target is a finite-dimensional vector space over the function field $K$ of that component. The Hamiltonian derivations act on it by the quotient rule and the Leibniz rule, since they preserve $\mathfrak p$. Their common constants in $K$ are $\C$, as they span the tangent spaces on the dense leaf. Consequently images independent over $\C$ are independent over $K$. Indeed, in a dependence with the fewest nonzero terms, normalize one coefficient to one. Differentiating kills the images, so minimality forces every coefficient to be constant. The displayed map therefore has finite rank over $\C$.

Replace $U$ by the common kernel of these maps. This costs only finite codimension. At each chosen point the new ideal localizes inside $\mathfrak p I_{\mathfrak p}$, a proper submodule by Nakayama's lemma. The old $I_{\mathfrak p}$ has finite length since its support there is just the closed point. After finitely many repetitions the dimension of the support drops. Continuing to empty support proves the assertion.

\emph{The fixed locus and level zero.}
The algebra $R_g$ in \eqref{eq:pathsymb} has the bracket given by invariant lifts. Indeed averaging gives such lifts and invariant Hamiltonians preserve the ideal of differences defining $R_g$. At level zero \eqref{eq:pathsymb} is a Poisson surjection, by the zero-mode commutator formula. Suppose $V$ is quasi-lisse. A leaf meeting $X_V^g$ is $g$-stable. Its fixed locus is smooth with tangent space the fixed subspace of the tangent space, by averaging local coordinates for the finite group. This subspace is symplectic, since the averaging projection is self-adjoint for the symplectic form. Invariant Hamiltonians span the fixed tangent space by averaging the Hamiltonians spanning the original tangent space. Their flows preserve the original leaf and its fixed locus. Hence the connected components of these fixed loci are the symplectic leaves for $R_g$. There are only finitely many of them and the closed Poisson subvariety for $\operatorname{gr} A_g(V)$ is a union of such leaves.

\emph{Passing to higher levels.}
Let $A=P_{g,N}$ or one of its corners $e_k P_{g,N} e_k$ and put $Z=Z(\operatorname{gr}A)$. It is a finite module over $S$, as a submodule of $G$, and $\operatorname{gr} A$ is finite over $Z$. Commutators of lifts of central symbols lose at least one in filtration degree. Their symbols with this loss of one give $Z$ a Poisson bracket, by the Jacobi identity. Thus the filtered-algebra hypotheses of \cite[Theorem 1.4 and Appendix, Theorem A.1]{ESpoisson} hold with $d=1$ and any linear lift respecting weights. It remains to check finiteness of leaves for $Z$.

For each vertex $k$ of $A$, restriction to that vertex and the graded map from shifting level zero up to $k$ give a Poisson surjection
\[
                Z\longrightarrow \operatorname{gr} B .
\]
Indeed central elements are diagonal. Compute their brackets using diagonal lifts and the filtered maps from the corners to $B$. Surjectivity follows from the symbols of invariant letters.

To see that the joint kernel consists of nilpotents, write each diagonal entry as $s e_k+y$ with $s\in S$ and $y\in e_k J e_k$. Every closed path that changes level vanishes under the graded map to level zero. Indeed, in its assigned filtration degree it can be ordered without commutator terms. Its first step then lowers the level and acts by zero when the starting vertex is shifted down to zero. Thus in the kernel $s$ kills $\operatorname{gr} B$, so is nilpotent in $G$ by \eqref{eq:pathsupp}. Since $y$ is nilpotent by \eqref{eq:pathnil} and commutes with $s e_k$, each entry is nilpotent. The spectrum of $Z$ is therefore covered by finitely many closed Poisson subvarieties with finitely many leaves, as desired.

The cited results of Etingof--Schedler and Losev now give the assertions on the cocenter $A/[A,A]$ and prime ideals. The associated graded of the center of $A$ lies in the Poisson center of $Z$, which is finite dimensional by the first argument. Finally $[\omega]$ is central at level zero.
\end{proof}

\subsection{How many levels determine a module?}\label{sec:qequiv}

For $C_2$-cofinite VOAs Matsuo, Nagatomo and Tsuchiya \cite[Theorem 3.3.4 and Corollary 9.2.2]{Mnt} obtain an equivalence for exhaustive modules by using the Hamiltonian of a quasi-finite algebra. Here the algebra controlling the category can be infinite dimensional. Only a polynomial relation at level zero is needed.

\begin{theorem}\label{thm:qequiv}
Let $V$ be a strongly finitely generated VOA of CFT type and $g$ an automorphism of order $t<\infty$. Suppose $f([\omega])=0$ in $A_g(V)$ for a nonconstant polynomial $f$ of degree $d$. In particular such a polynomial exists for quasi-lisse $V$. Take the category of weak $g$-twisted modules which admit a $\Gamma=t^{-1}\Z_{\ge0}$ grading by levels, with all twisted module maps. Then the following hold.
\begin{enumerate}
\item The weak $g$-twisted modules admitting such a grading are precisely those $W$ with $W=\bigcup_{j\in\Gamma}\Omega_j(W)$, where $\Omega_j$ consists of vectors killed by all modes of degree $<-j$. On such modules $L(0)$ is locally finite, with Jordan blocks of size at most $d$ and spectrum in the union of $\mu+\Gamma$ over the roots $\mu$ of $f$.
\item Group the roots of $f$ modulo $t^{-1}\Z$. In each group write $\lambda$ and $\lambda+N_\lambda$ for the least and greatest roots in the order given by $\Gamma$. Let $d_\lambda$ be the total multiplicity of the roots in this group. Restriction to generalized weights $\lambda+j$ for $0\le j\le N_\lambda$, $j\in\Gamma$, gives an equivalence with left modules over
\begin{equation}\label{eq:qalg}
 \prod_\lambda
 \frac{P_{g,N_\lambda}}{\big((H-\lambda)^{d_\lambda}\big)},\qquad
 H=H_{N_\lambda}\quad\text{as in \eqref{eq:bottomstep}}.
\end{equation}
This algebra is left and right Noetherian and finitely presented. One may keep only the generalized weights that are roots of $f$. The corresponding algebra is then the corner of \eqref{eq:qalg} cut out in each factor by
\[
        e=\sum_{\substack{0\le j\le N_\lambda,\ j\in\Gamma\\ f(\lambda+j)=0}} e_j .
\]
The corner includes paths through the omitted levels.
\item Finitely generated modules in this category are Noetherian. Grading-restricted generalized modules correspond exactly to finite-dimensional modules over \eqref{eq:qalg}. In particular they have finite length.
\end{enumerate}
\end{theorem}

\begin{proof}
In any module graded by levels,
\begin{equation}\label{eq:shiftpoly}
          \prod_{\substack{s\in\Gamma\\ s\le j}} f(L(0)-s)
                 \quad\text{kills level }j .
\end{equation}
In fact $\prod_{r=0}^{tN} f(H_N+r\delta)=0$ in $P_{g,N}$. The central factor $f(H_N)$ kills $e_0$ and hence $I$. The remaining product belongs to $I$ by \eqref{eq:bottomstep} and induction, starting with the given relation at level zero. Take $N=j$ and restrict to its last level to get \eqref{eq:shiftpoly}. Each linear factor in the group of $\lambda$ has multiplicity at most $d_\lambda\le d$. Only roots in this group contribute, each for at most one shift.

Every vector in a graded module belongs to some $\Omega_j$. Conversely a vector in $\Omega_j$ of a weak module is the image of $u_j$ in the induced module $M_j$ of \cref{lem:pathwords}, by \cite[Theorems 2.5(3) and 5.12]{DJrat}. Hence \eqref{eq:shiftpoly} kills the vector. Decomposing into generalized eigenspaces gives a grading by levels, assigning $\lambda+j$ to level $j$ in each group. This proves (1) and the decomposition into the indicated groups is functorial.

Within one group, any nonzero module has a least generalized weight, necessarily a root of $f$ by the action of $A_g(V)$ there. This applies also to every subquotient because the locally finite weight decomposition is exact. Thus restriction is exact and detects nonzero modules. The selected weight spaces generate the module, since the quotient by the submodule they generate restricts to zero. On the restriction, $(H-\lambda)^{d_\lambda}=0$ by the Jordan block bound, so the action factors through \eqref{eq:qalg}. To prove fullness, consider two modules in this group. Given a map of the restrictions, generate a twisted submodule from its graph in the direct sum. Its truncation is the graph by \cref{lem:pathwords}\textup{(3)}. Projection to the source is an isomorphism on the truncation, hence an isomorphism because its kernel and cokernel vanish there. Projection to the target now gives the required map, unique by generation.

Conversely realize a module for the factor of \eqref{eq:qalg} by \cref{lem:pathwords}\textup{(3)}, taking the module generated by the truncation. The identity $(L(0)-j-\lambda)^{d_\lambda}=0$ on level $j$ propagates from the truncation to all levels by the mode degrees. This proves essential surjectivity. The algebra assertions follow from the filtration proof of \cref{thm:noethzhu} and the finite list of central relations.

Write $A$ for this factor. The preceding argument works unchanged if $N_\lambda$ is enlarged. In either case every nonzero $A$-module has nonzero restriction to $e$, since its corresponding twisted module has a least weight and this weight is a root. Thus $AeA=A$, by applying this to $A/AeA$. The functor $X\mapsto eX$ is an equivalence with inverse $Y\mapsto Ae\otimes_{eAe}Y$. Indeed multiplication $Ae\otimes_{eAe}eX\to X$ becomes an isomorphism after applying $e$, so its kernel and cokernel vanish. The same filtration proof applies to the corner, or one may take the corresponding corner of $P_{g,N_\lambda}$ before imposing the central relation.

For the last part, submodules correspond under restriction. Any finitely generated twisted module is generated by finitely many vectors of its truncation, by expressing the original generators in terms of that truncation. Its restriction is therefore finitely generated by \cref{lem:pathwords}\textup{(3)}. Finally a finite-dimensional restriction gives finite-dimensional spaces in every weight. Indeed the ordered paths of \cref{lem:pathwords}\textup{(1)} to a given output use only boundedly many lowering and raising letters. The intervening zero modes act in the truncation. This remains true for the smaller corner since an expression of $1$ as a finite sum $\sum_i a_i e b_i$ gives $X=\sum_i a_i(eX)$. This proves (3).
\end{proof}

For comparison, Dong and Jiang \cite[Theorem 6.7]{DJrat} state a criterion for simple $V$ using semisimplicity at level zero and ordinariness of the irreducible admissible modules. Here we give a direct proof with a specified higher level, using the path algebra and a common weight in each pair of simples. We use their induction theorem but do not invoke that criterion. For a nontrivial twist the argument also makes the eventual nonvanishing of the levels in \cite[Lemma 6.2]{DJrat} quantitative.

\begin{corollary}\label[corollary]{cor:singletest}
Suppose $V$ is a strongly finitely generated VOA of CFT type, $g$ has finite order $t$ and $A_g(V)$ is finite dimensional. Let $R$ be the largest difference in $t^{-1}\Z_{\ge0}$ of two eigenvalues of $[\omega]$ on $A_g(V)$, taking $R=0$ for the zero algebra.
\begin{enumerate}
\item $V$ is $g$-rational if and only if $P_{g,R}$ is semisimple.
\item If $V$ is simple and $g=1$, put $j=R$ except that we take $j=2$ if $R=1$, $V_1=0$ and $1$ occurs as a lowest weight. Then $V$ is rational if and only if $A_j(V)$ is semisimple.
\item If $V$ is simple and $g\ne1$, let $E$ consist of the nonzero fractional parts $\eta$ of all differences in $\Gamma$ between the eigenvalues used to define $R$. For each $\eta\in E$ take homogeneous states $a,b$ with
\[
 ga=e^{2\pi i\eta}a,\qquad gb=e^{-2\pi i\eta}b,\qquad
 b_{n_\eta}a=\vac,\qquad n_\eta=\wt a+\wt b-1 .
\]
Such pairs always exist. With
\[
              j=\max\big(\{R\}\cup\{n_\eta+\eta:\eta\in E\}\big),
\]
$V$ is $g$-rational if and only if $A_{g,j}(V)$ is semisimple. In particular $j=R$ suffices when all the differences in question are integral.
\end{enumerate}
\end{corollary}

\begin{proof}
All $P_{g,N}$ are finite dimensional by \eqref{eq:pathsupp}. If $V$ is $g$-rational, realize a $P_{g,N}$-module by \cref{lem:pathwords}\textup{(3)}. For any submodule in the truncation take a twisted module projection onto the submodule it generates. The component preserving levels is still a projection onto that graded submodule. Restricting splits the original inclusion. Hence every $P_{g,N}$ and every corner is semisimple.

Conversely take for $f$ the minimal polynomial on $A_g(V)$, assuming $A_g(V)\ne0$. If $A_g(V)=0$, a nonzero graded module is impossible since its first nonzero level would be a unital $A_g(V)$-module. In \cref{thm:qequiv} one may enlarge all the $N_\lambda$ to $R$, since the restriction still detects every nonzero subquotient. Thus semisimplicity of $P_{g,R}$ suffices.

For (2) and (3) it suffices to split extensions of two simples, since the category is equivalent to modules over a finite-dimensional algebra. Such simples are ordinary by \cref{thm:qequiv}, since their restrictions are finite dimensional and the nilpotent part of $L(0)$ commutes with the modes. Their lowest weights are eigenvalues of $[\omega]$. Different cosets modulo $t^{-1}\Z$ split by weights. Otherwise write the two lowest weights as $h,h+r$, $0\le r\le R$. We need a level $l\le j$ at which both simples have weight $h+l$.

For $g=1$ take $l=r$, with the sole possible exception that the lower simple is $V$, $r=1$ and $V_1=0$. Indeed translation is injective off the vacuum line by the first argument of \cref{lem:polarbound}, and for nontrivial $V$ the translates of $\omega$ give nonzero spaces in every weight at least two. In the exceptional case take $l=2$. The upper simple then has lowest weight one and is not $V$.

For $g\ne1$ translation is injective on every simple twisted module. In fact $Y^g(a,z)w$ is nonzero for nonzero $a,w$, by the locality argument in the finite-order part of the proof of \cref{thm:twregular}, which uses only simplicity of $V$. If $L(-1)w=0$, this series satisfies $\partial_z Y^g(a,z)w=L(-1)Y^g(a,z)w$. For a noninvariant eigenstate its first power is nonintegral, which is impossible by comparing first powers. This already gives $l=r$ for integral $r$.

Let $r$ have nonzero fractional part $\eta$. All $t$-th roots occur as eigenvalues on $V$. Indeed the set of eigenvalues is closed under multiplication by the same nonvanishing applied to $V$ itself, so it is a subgroup of exponent $t$. Choose $a\ne0$ as in (3). Since $a$ generates $V$, \compref{eq:singlemode}{36}{(I.5.2)} gives $b$ as required by projecting to weight zero and the invariant eigenspace and rescaling.

Put $n=n_\eta$, $p=\wt b-1+\eta$, $q=-1-p$. These indices lie in $\eta+\Z$ for $b$ and $-\eta+\Z$ for $a$, respectively. On a nonzero lowest vector $w$ of the lower simple, \compref{eq:logborch}{36}{(I.5.1)} gives
\[
        w=\sum_{i=0}^{n}(-1)^i\binom ni b_{p+n-i}a_{q+i}w .
\]
Indeed $b_{p+i}$ lowers the level by $\eta+i$, and on the iterate side only $(b_n a)_{-1}=\id$ survives by weight. Some $a_{q+i}w$ is therefore nonzero, at level $n+\eta-i$. By translation the lower simple occurs at all levels $n+\eta+m$ with $m\in\Z_{\ge0}$. Take $l=\max(r,n+\eta)\le j$. Both $l-(n+\eta)$ and $l-r$ are nonnegative integers, so translation gives the desired weight in both simples. In particular, choosing pairs for every $0<\eta<1$ in $\Gamma$, we see that every simple has nonzero spaces at all levels from $\max_\eta n_\eta$ onwards, measured from its own lowest weight.

Grade the extension from $h$. Since $A_{g,j}(V)$ surjects onto $A_{g,l}(V)$ by shifting the starting level up by $j-l$, the latter acts semisimply at level $l$ if the former is semisimple. A complement there generates a splitting. Indeed its generated submodule returns to level $l$ in exactly the complement by the corner identity of \cref{lem:pathwords}. It maps onto the simple quotient. An intersection with the simple submodule, if nonzero, would contain its entire nonzero space at level $l$, contrary to the choice of complement. This proves both assertions.
\end{proof}

\section*{Declarations}
\addcontentsline{toc}{section}{Declarations}

\noindent\textbf{Funding.} This research received no funding.

\medskip
\noindent\textbf{Competing interests.} The author declares no competing interests.

\medskip
\noindent\textbf{Use of generative AI.} The author used ChatGPT Astra6.3 to assist with mathematical arguments, computations, literature searches, and the preparation and revision of the manuscript. For the second version of the original preprint, OpenAI Codex assisted with new arguments, source checks, computations and editing. OpenAI Codex also assisted in dividing that preprint into articles, revising arguments and exposition, and preparing the present manuscript. The author has not yet been able to understand this paper.

\renewcommand{\bibpreamble}{%
\noindent For works listed with an arXiv identifier, references to numbered statements, equations and pages use the version indicated here.\par\smallskip}

\end{document}